\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[titles]{tocloft}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=linkred,
    urlcolor=urlgreen,
    pdftitle={Commuting families of Hadamard matrices 8: unbiased bases},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}

\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Commuting families of Hadamard matrices\\8: unbiased bases}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}
\postdisplaypenalty=10000

\maketitle

\begin{abstract}
How many mutually unbiased bases can we obtain from commuting Hadamard matrices? We count the coordinate basis as well. In dimension $m^2$, a common eigenvector with $m$ nonzero coordinates bounds the number of bases by $m+1$. If we can also diagonalize the matrices by a Hadamard matrix, the bound drops to $m$. Both bounds are sharp for every prime power $m$. At the unrestricted maximum of $N+1$ bases in dimension $N$, the eigenvalue lists extend to a Hadamard matrix of order $N+1$. We recover the column phases, up to a scalar per matrix, from the ordered lines of the bases. In odd dimension $N>1$, some change of basis matrix must have $2$ entries whose ratio is not a root of unity of odd order. We also exclude all complete sets consisting of the coordinate basis and quadratic Fourier bases in odd characteristic, even with arbitrary phases and orderings. In dimensions $3,5,7$ the maximum number of bases is the dimension.
\end{abstract}

\begingroup
\color{linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\addtolength{\abovedisplayskip}{2pt}
\addtolength{\belowdisplayskip}{2pt}

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take $2$ complex Hadamard matrices $H,K$ of order $N$. After dividing their columns by $\sqrt N$ we obtain $2$ orthonormal bases, both unbiased with respect to the coordinate basis. When are they unbiased with respect to each other? The change of basis matrix is $H^*K/N$, so we want
$$|(H^*K)_{ij}|=\sqrt N$$
for all $i,j$. We ask how many matrices we can put together in this way, requiring in addition that they commute pairwise.

We use the unitary normalization throughout. Thus a flat unitary is a Hadamard matrix divided by $\sqrt N$. For instance take
$$A=\frac1{\sqrt2}\begin{pmatrix}
1&1\\
i&-i
\end{pmatrix}.$$
Both $A$ and $A^2$ are flat, and $A^3$ is scalar. Thus $I,A,A^2$ commute and their columns give $3$ mutually unbiased bases of $\mathbb C^2$. Now let $U=A\otimes\overline A$. Again $I,U,U^2$ have this property. This time there is a vector fixed by all $3$ matrices, given by
$$v=\frac{e_1\otimes e_1+e_2\otimes e_2}{\sqrt2}.$$
In order $4$ there is room for $5$ mutually unbiased bases. Can we add even one more if we insist on keeping this vector as an eigenvector?

In general let $U_0=I,U_1,\ldots,U_{k-1}$ be commuting unitaries. We ask that $U_s^*U_t$ be flat for every $s\ne t$. Thus $k$ counts the coordinate basis as well. Even a large torus of commuting flat unitaries may fail to supply $2$ members with flat relative product. Indeed, varying the phases in a fixed Di\c t\u a product leaves whole blocks of zeros in that product, as we will see in Section 2.

There is a choice involved here. Permuting or rephasing the columns of one matrix preserves all the absolute values in the change of basis matrices. Either operation can destroy commutation. We will call the chosen matrices the representatives of the bases.

\begin{samepage}
\begin{theoremA}
In order $N=m^2$, with $m>1$, suppose that a common eigenvector has exactly $m$ nonzero coordinates. Then $k\le m+1$, with equality attainable by consecutive powers for every prime power $m$. If the matrices also admit an orthonormal basis of common eigenvectors with all coordinates of modulus $1/m$, then $k\le m$, with equality attainable for every prime power $m$.
\end{theoremA}
\end{samepage}

For our matrix of order $4$ the answer is therefore no. Here is the reason for the bound in general. Make the common eigenvector a fixed vector by multiplying the matrices by scalars. On its support, each relative product with $s\ne t$ has an $m$ by $m$ submatrix with entries of modulus $1/m$. Its Hilbert-Schmidt norm is $1$, and the fixed vector alone accounts for this norm. Consequently the remaining $m-1$ directions on this support have mutually orthogonal images under our $k$ matrices. This gives $k(m-1)\le m^2-1$.

To attain the bound at powers of $2$ we use a theorem of Gow \cite{gow}. At arbitrary prime powers we construct a unitary whose first $m+1$ powers, starting with the identity, do the job. The next power need not bring us back to the identity. In the second assertion of Theorem A the small support vector is a linear combination of several flat eigenvectors with the same eigenvalues.

When $m$ has several prime factors the choice of the Fourier basis matters. For instance at $m=12$ we obtain $4$ bases by a cyclic construction and $6$ by using $\mathbb Z_2\times\mathbb Z_6$. There is already a difference at $m=4$. If we prescribe a constant line of eigenvalues in Fourier coordinates, the cyclic group allows exactly $2$ bases and the Klein group allows $4$.

\begin{samepage}
\begin{theoremB}
In dimension $N>1$, a common flat eigenbasis gives $k\le N$. This is attained in every prime power dimension by matrices diagonal in a Fourier basis.
\end{theoremB}
\end{samepage}

Indeed, if $V$ is a flat unitary diagonalizing the $U_s$, then $U_s^*V$ is obtained from $V$ by multiplying columns by phases. Thus $V$ supplies one more unbiased basis. This uses up one of the $N+1$ places allowed by the general bound.

What happens if the $U_s$ themselves give all $N+1$ bases? We call such a system complete. Write $U_s=V\operatorname{diag}(L_{s1},\ldots,L_{sN})V^*$ and form the matrix $P$ of squared moduli of the entries of $V$. We obtain $2$ Gram matrix identities.

\begin{samepage}
\begin{theoremC}
Suppose $k=N+1$. Each common eigenvector is determined up to a scalar by its list of eigenvalues. The matrices $P=(|V_{ia}|^2)$ and $L=(L_{sa})$ satisfy
$$P^tP=\frac{I+\mathbb I}{N+1},\qquad L^*L=(N+1)I,$$
where $\mathbb I$ is the all-ones matrix. One column can be added to $L$ to obtain a complex Hadamard matrix. Every relative product of distinct representatives has trace of modulus $1$.
\end{theoremC}
\end{samepage}

In particular, a complete commuting system in dimension $3$ would yield a complex Hadamard matrix of order $4$. The elementary structure of its rows leads to a contradiction. Thus the Fourier construction is optimal in dimension $3$ even when the common eigenbasis is arbitrary.

\begin{samepage}
\begin{theoremD}
Suppose $p$ is an odd prime. Among any $3$ bases of a complete commuting system in dimension $p$, at least one of the $3$ change of basis matrices cannot be obtained from $F_p/\sqrt p$ by permuting and rephasing rows and columns. In dimensions $5$ and $7$ the maximum number of bases with commuting representatives equals the dimension.
\end{theoremD}
\end{samepage}

Call $2$ bases a Fourier pair when their change of basis matrix is equivalent in this sense to $F_p/\sqrt p$. Thus the graph joining Fourier pairs has no triangles. The key step is a Fourier calculation. A vector supported on $p$ points of $\mathbb F_p^r$ whose Fourier transform has constant modulus must, when its nonzero entries have modulus $1$, be supported on a line. The numerical maxima also use the classifications in \cite{bwb,yangseven}.

There is another way to approach completeness. Take a transition $W=U_s^*U_t$ for $s\ne t$, and ask whether all the entries of $\sqrt N W$ are roots of unity up to one common scalar. We call this a transition of level $h$ if the roots can be taken among the $h$th roots of unity. The scalar can depend on the pair of bases.

For the second part of the next result, start with the normalized Fourier matrix of $\mathbb F_p^r$. Multiply row $x$ by $e^{2\pi i Q(x)/p}$, with $Q$ a polynomial of degree at most $2$. Its columns give what we call a quadratic Fourier basis. For instance in prime dimension we obtain the familiar matrices with entries $p^{-1/2}e^{2\pi i(ax^2+xy)/p}$.

\begin{samepage}
\begin{theoremE}
In odd dimension $N>1$ a complete commuting system cannot have all its transitions of odd level. Moreover, for every odd prime $p$ and every $r\ge1$, no complete set consisting of the coordinate basis and quadratic Fourier bases over $\mathbb F_p^r$ admits commuting representatives, whatever the orderings and phases.
\end{theoremE}
\end{samepage}

The first assertion concerns the transitions of the commuting matrices themselves. The second requires an extra argument. Indeed changing the column phases to make the matrices commute could destroy the level condition. We reconstruct these phases, up to a scalar per matrix, from the ordered lines of a complete set. By a lift of level $h$ of a noninitial basis we mean a choice of unit vectors on its lines whose coordinates are $h$th roots of unity divided by $\sqrt N$. We impose no commutation condition on these choices. In dimension $p^r$ with $p$ an odd prime, if a given choice of lifts has all transitions of level $p^a$, then the commuting representatives would also have this property. In prime dimension it suffices to impose this condition on the lifts from the initial basis.

The resulting exclusion covers the standard complete sets in every odd prime power dimension. We also obtain restrictions on partial collections. For instance, in dimension $p^2$, suppose all the noninitial bases of a complete commuting system have lifts of level $p$. At most $p$ of these bases, viewed as sets of lines, can be obtained from a fixed Fourier matrix of $\mathbb F_p^2$ by multiplying its rows by arbitrary $p$th roots.

The paper is organized as follows. In Sections 1-4 we study common eigenvectors of small support, give constructions by consecutive powers and examine the group case. Sections 5-6 deal with flat common eigenbases and Fourier examples. In Section 7 we analyze complete systems and reconstruct the phases from the lines. Sections 8-9 treat odd levels and quadratic Fourier bases. In Section 10 we discuss powers of a single unitary and Fourier pairs. Section 11 discusses the bounds and the cyclic group of order $4$. Section 12 gives the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Relative products and common eigenvectors}

The ordinary Hadamard condition can be read as a relation between $2$ bases. In an orthonormal basis the change of coordinates to a second orthonormal basis has entries of constant modulus precisely when all the transition probabilities are equal. The natural question for several bases is whether this is true for every pair. For the usual constructions and bounds see \cite{kr,wfi}. We impose commutation on the change of basis matrices from one fixed basis.

\begin{samepage}
\begin{definition}
In dimension $N>1$, a system of size $k$ consists of unitary matrices $U_0=I,U_1,\ldots,U_{k-1}$ satisfying
$$U_sU_t=U_tU_s,\qquad |(U_s^*U_t)_{ij}|=\frac1{\sqrt N}\quad(s\ne t).$$
The second condition means that their column bases are mutually unbiased. A unitary matrix all of whose entries have modulus $1/\sqrt N$ is called flat.
\end{definition}
\end{samepage}

One can start with pairwise commuting unitary representatives of arbitrary mutually unbiased bases and multiply all of them on the left by the adjoint of the first one. This preserves commutation and all relative products and puts the first matrix at $I$. If one starts with commuting flat matrices one can instead adjoin $I$, which adds one basis. A system is called complete if $k=N+1$.

Let $D$ be the orthogonal projection onto the diagonal matrices for the Hilbert-Schmidt scalar product $\langle X,Y\rangle=\operatorname{Tr}(XY^*)$.

\begin{samepage}
\begin{proposition}\label{orthogonality}
For $k$ mutually unbiased bases we have $k\le N+1$. At equality
$$\sum_s U_s D(U_s^*XU_s)U_s^*=X+\operatorname{Tr}(X)I$$
for every matrix $X$ and any choice of unitary representatives.
\end{proposition}
\end{samepage}

\begin{proof}
The rank-one projections onto the columns of $U_s$ form an orthonormal basis of the algebra of matrices diagonal in this basis. The scalar product of $2$ such projections from different bases is $1/N$. On subtracting $I/N$ from each projection, the corresponding scalar products become zero. Thus in the traceless matrices we have $k$ mutually orthogonal subspaces of dimension $N-1$. In Lie algebra terms these are orthogonal Cartan subalgebras of $\mathfrak{sl}_N(\mathbb C)$, as in \cite{cartan}. This gives $k(N-1)\le N^2-1$. In the equality case their orthogonal projections sum to the identity on the traceless matrices. In the full matrix space each of the $k$ diagonal projections also fixes the scalar matrices. Separating the scalar part gives the formula.
\end{proof}

This $2$nd moment identity \cite{design} holds without commutation. When the representatives commute, the conjugations inside $D$ fix every joint spectral projection.

\subsection*{Common eigenvectors}

Choose a unitary $V$ which diagonalizes the whole family, and write $w_a$ for its columns. Thus $U_s w_a=L_{sa}w_a$ with $|L_{sa}|=1$, and $L_{0a}=1$. Put $P_{ia}=|V_{ia}|^2$. The point of this doubly stochastic matrix is that it takes the list of eigenvalues to the list of diagonal entries. Indeed
$$(V\operatorname{diag}(x)V^*)_{ii}=\sum_a P_{ia}x_a.$$
For a traceless matrix the list $x$ has sum zero. We can then estimate the norm of $Px$ by summing over our $k$ bases.

\begin{samepage}
\begin{proposition}\label{mass}
For any traceless matrix $X$ commuting with every $U_s$ we have
$$k\|D(X)\|_2^2\le\|X\|_2^2,$$
with the Hilbert-Schmidt norm. In particular for every unit common eigenvector $w$,
$$k\left(\sum_i|w_i|^4-\frac1N\right)\le 1-\frac1N.$$
For a vector $x$ with $\sum_a x_a=0$, one has $k\|Px\|^2\le\|x\|^2$.
\end{proposition}
\end{samepage}

\begin{proof}
Project $X$ onto the matrices diagonal in basis $U_s$. By commutation this gives
$$U_s D(U_s^*XU_s)U_s^*=U_sD(X)U_s^*.$$
 These $k$ projections of $X$ are mutually orthogonal by the proof of Proposition~\ref{orthogonality}, and each has norm $\|D(X)\|_2$. This gives the first estimate. For $X=ww^*-I/N$ the diagonal entries are $|w_i|^2-1/N$ and the squared norm is $1-1/N$. Finally take $X=V\operatorname{diag}(x)V^*$.
\end{proof}

If $w$ has support size $h<N$, then Cauchy-Schwarz gives
$$k\le\frac{h(N-1)}{N-h}.$$
There is a second estimate which uses just one flat matrix. Indeed, if $Uw=zw$, with $|z|=1$, then $|w_i|\le\|w\|_1/\sqrt N\le\sqrt{h/N}$. On summing the squares over the support we obtain $h\ge\sqrt N$. Equality forces constant modulus on the support. Such a vector, used as a column of a common eigenbasis, is called a minimal column in \cite{comm2}. Thus at $N=m^2$ a common eigenvector of support $m$ implies $k\le m+1$. We will need the geometry behind this count.

\subsection*{Compression to a minimal support}

Suppose $N=m^2$, $m>1$, and $v$ is a common unit eigenvector with support $B$ of size $m$. Let $P_B$ project onto the corresponding coordinate space and put $W=\mathbb C^B\ominus\mathbb Cv$. After multiplying the representatives by scalars, suppose that $U_sv=v$ for every $s$. This normalization will be in force throughout the section.

\begin{samepage}
\begin{theorem}\label{compression}
For distinct indices $s,t$ we have
$$P_BU_s^*U_tP_B=vv^*.$$
The subspaces $U_sW$ are mutually orthogonal in $v^\perp$. In particular $k\le m+1$. For every common unit eigenvector $w$ orthogonal to $v$ we have
$$k\sum_{i\in B}|w_i|^2\le1.$$
If $k=m+1$ this last inequality is an equality for every such $w$.
\end{theorem}
\end{samepage}

\begin{proof}
The squared Hilbert-Schmidt norm of the compressed matrix is $m^2/N=1$, and it already acts as the identity on $v$. It must vanish on the orthogonal complement of $v$ in $\mathbb C^B$. Thus the compression is precisely $vv^*$. For $x,y\in W$ we get $\langle U_tx,U_sy\rangle=\langle vv^*x,y\rangle=0$, giving the orthogonality. Counting dimensions gives $k(m-1)\le m^2-1$. The orthogonal projection of $w$ onto $U_s W$ has norm $\|P_Bw\|$, since $U_s^*w$ is a scalar multiple of $w$ and $w\perp v$. Sum the squares of these norms. At equality the subspaces exhaust $v^\perp$.
\end{proof}

\begin{samepage}
\begin{corollary}\label{two}
$2$ orthogonal common eigenvectors of support $m$ imply $k\le m$. If $k=m+1$, $2$ linearly independent common eigenvectors of support $m$ must have supports meeting in precisely one site.
\end{corollary}
\end{samepage}

\begin{proof}
Assume $k\ge2$ and let $w$ be a second common unit eigenvector with support $C$ of size $m$. Put $b=|B\cap C|$. When $b>0$, compare the $2$ compressions of $U_s$ on the intersection. Their diagonal entries there are $1/m$ and $\lambda_s/m$, where $U_sw=\lambda_s w$. Thus $\lambda_s=1$ for every $s$. Comparing one column of the $2$ rank-one matrices shows that, after multiplication of $w$ by a scalar, $v$ and $w$ coincide on the intersection. Hence $|\langle w,v\rangle|=b/m$, which holds for $b=0$ as well.

For orthogonal vectors the supports are disjoint, and the equality condition in Theorem~\ref{compression} is impossible. More generally, if $b<m$, the unit vector proportional to $w-\langle w,v\rangle v$ is still a common eigenvector. The mass of this vector on $B$ is
$$\frac{bm-b^2}{m^2-b^2}=\frac b{m+b}.$$
When $k=m+1$ it must equal $1/(m+1)$, giving $b=1$. If $b=m$ the vectors are proportional.
\end{proof}

The distinction between $2$ eigenvectors and $2$ columns of the same eigenbasis matters here. In particular any one simultaneous eigenbasis contains at most one minimal column at equality.

\section{Tensor products and consecutive powers}

We begin by trying the commuting Fourier products of \cite{comm1}. Let $G$ be a finite abelian group of order $m>1$ and choose a symmetric Fourier matrix $F=(\beta(i,j))_{i,j\in G}$. Thus the rows are all the characters of $G$, and by symmetry so are the columns. For $G=\mathbb Z_m$ we can take $\beta(j,k)=w^{jk}$ with $w=e^{2\pi i/m}$. For a fixed sign $\varepsilon$ take column $(\varepsilon b,j)$ of $F\otimes_Q F$ as column $(j,b)$ and normalize, giving
$$(U_Q)_{ia,jb}=m^{-1}\beta(i,b)^\varepsilon\beta(a,j)Q_{ij}.$$
For any $2$ phase tables $Q,R$, summation over $a$ gives
$$(U_Q^*U_R)_{jb,kc}=\frac{\delta_{jk}}m\sum_i\beta(i,c-b)^\varepsilon\overline{Q_{ij}}R_{ij}.$$
Thus no $2$ members at this fixed sign are mutually unbiased, even if we drop the commutation restriction on their phase tables. Indeed, for any $2$ complex Hadamard matrices $A,B$ of orders $m,n>1$, the entries of $(A\otimes_Q B)^*(A\otimes_R B)$ at $(jb,kc)$ vanish for $b\ne c$, by orthogonality of the columns of $B$. Here $(A\otimes_Q B)_{ia,jb}=A_{ij}B_{ab}Q_{ib}$. A common permutation of columns conjugates the product and preserves its zeros.

There is a tensor product which works particularly well in this problem. Identify $e_j\otimes e_l$ with the matrix unit $E_{jl}$. In these coordinates $A\otimes\bar A$ acts by $X\to AXA^*$, and the identity matrix gives exactly the common eigenvector we want.

\begin{samepage}
\begin{proposition}\label{square}
Any system $A_s$ of size $k$ in dimension $m$ gives a system of the same size in dimension $m^2$ with a common eigenvector supported on $m$ coordinates.
\end{proposition}
\end{samepage}

\begin{proof}
Take $U_s=A_s\otimes\overline{A_s}$. Then $U_s^*U_t$ is the tensor product of $A_s^*A_t$ with its conjugate, so its entries for $s\ne t$ have modulus $1/m$. Commutation is immediate. The vector
$$v=\frac1{\sqrt m}\sum_i e_i\otimes e_i$$
is fixed, since the coefficient of $e_j\otimes e_l$ in $U_sv$ is $(A_sA_s^*)_{jl}/\sqrt m$.
\end{proof}

In fact one only needs the original representatives to commute up to scalar factors. Such factors cancel upon tensoring with the conjugate.

\begin{samepage}
\begin{theorem}\label{gow}
For every power of $2$ $m>1$ the maximum with a common eigenvector of support $m$ in dimension $m^2$ is $m+1$. The maximum can be realized by powers of a single unitary of order $m+1$.
\end{theorem}
\end{samepage}

\begin{proof}
Gow \cite{gow} gives a unitary $A$ of order $m+1$ in dimension $m$ whose powers from $0$ through $m$ represent mutually unbiased bases. Apply Proposition~\ref{square}. The tensor generator has order dividing $m+1$, and no earlier positive power is the identity since each is flat. The upper bound follows from Theorem~\ref{compression}.
\end{proof}

For instance, take
$$A=\frac{1}{\sqrt2}\begin{pmatrix}1&1\\i&-i\end{pmatrix},\qquad U=A\otimes\overline A.$$
Both $A$ and $A^2$ are flat, and $A^3=(1+i)I/\sqrt2$. Tensoring removes this scalar, so $U$ has order $3$. The program \texttt{check.py} runs \texttt{tensor.py} to verify the $2$ nontrivial powers and the $3$ compression spaces in order $4$ by exact arithmetic.

\subsection*{Consecutive powers and transverse partitions}

The incidence condition below is related to the construction of mutually unbiased bases from nets and generalized Hadamard matrices in \cite{wob}. Here we require commuting representatives and keep track of a common eigenvector of minimal support.

For general prime powers we allow the order of the generator to exceed the number of bases. To see the idea, arrange $m^2$ sites in an $m\times m$ square. On each row replace the coordinate vectors by the normalized Fourier basis of that row. A permutation of these new vectors can give a flat matrix in the original coordinates. It suffices that each row send exactly one of its vectors to each row. This is the following calculation, with an arbitrary flat basis on each row.

Partition the $m^2$ coordinates into $m$ blocks of size $m$. On each block choose an arbitrary flat orthonormal basis, extended by zero elsewhere. In this construction $e_x$ denotes one of the resulting vectors, with $x$ in a set $X$ of size $m^2$. Write $\mathcal P$ for the partition of $X$ given by the blocks. Thus each $e_x$ has support $m$. Let $U_0=I,U_1,\ldots,U_{k-1}$ be commuting unitaries of the form
$$U_s e_x=z_s(x)e_{\sigma_s(x)},\qquad |z_s(x)|=1,$$
with $\sigma_s$ permutations of $X$. For commuting permutations we can always take all phases equal to $1$.

\begin{samepage}
\begin{lemma}\label{transverse}
These matrices form a system if and only if every part of $\sigma_s\mathcal P$ meets every part of $\sigma_t\mathcal P$ in one point for $s\ne t$. A common fixed point of the permutations gives a minimal common eigenvector.
\end{lemma}
\end{samepage}

\begin{proof}
For $C,D\in\mathcal P$, the block of $U_s^*U_t$ with output in $C$ and input in $D$ has squared Hilbert-Schmidt norm $|\sigma_s C\cap\sigma_t D|$. Indeed in the local bases this counts the nonzero entries of the block. Flatness forces this number to be one. Conversely, when it is one the block in the original coordinates is a phase times the outer product of $2$ local basis vectors. Each of its entries has modulus $1/m$. The last assertion follows from the formula for $U_s e_x$.
\end{proof}

\begin{samepage}
\begin{theorem}\label{consecutive}
For every prime power $m$ there is a flat unitary $U$ in dimension $m^2$ whose first scalar power has positive exponent $m^2-1$ such that $I,U,\ldots,U^m$ form a system with a minimal common eigenvector. This attains the bound of Theorem~\ref{compression}.
\end{theorem}
\end{samepage}

\begin{proof}
Take $X=\mathbb F_{m^2}$, viewed as a plane over $\mathbb F_m$, and take for $\mathcal P$ the cosets of a line $V$ through zero. Choose a generator $g$ of $\mathbb F_{m^2}^\times$ and set $Ue_x=e_{gx}$. Writing $V=a\mathbb F_m$ with $a\ne0$, we have $g^jV=V$ precisely when $g^j\in\mathbb F_m^\times$, that is, when $m+1$ divides $j$. Thus the $m+1$ lines $g^s V$, with $0\le s\le m$, are distinct. Cosets of distinct lines meet in one point, so Lemma~\ref{transverse} applies. The vector $e_0$ is fixed, and the nonzero labels form one cycle of length $m^2-1$. This proves the order assertion as well.
\end{proof}

The program \texttt{transverse.py} checks the cycle and all block incidences for the first $m$ positive powers at $m=3,5,7,9,11,13,25,27$. For $m>2$ the powers in Theorem~\ref{consecutive} do not form a group, even modulo scalars.

What if we insist on labeling the square by $A\times A$ for a prescribed finite abelian group $A$, and only use group automorphisms followed by translations? Here even the choice between $\mathbb Z_4$ and $\mathbb Z_2^2$ matters. The first gives at most $3$ bases by this construction, and the second gives $5$. In general write
$$A=\bigoplus_{p,d}(\mathbb Z/p^d\mathbb Z)^{r_{p,d}},\qquad
m=|A|>1,\qquad q=\min_{r_{p,d}>0}p^{r_{p,d}},$$
where $p$ runs through primes and $d$ through positive integers.

\begin{samepage}
\begin{theorem}\label{layers}
Take $X=A\times A$ and let $\mathcal P$ consist of the cosets of $V=\{0\}\times A$. For affine permutations of $X$ the largest size of a system in Lemma~\ref{transverse} is $q+1$. It is attained by consecutive powers of a group automorphism acting on the labels, with a common fixed label.
\end{theorem}
\end{samepage}

\begin{proof}
Translations do not affect the image partitions. For linear parts $S_s,S_t$ the condition in Lemma~\ref{transverse} is precisely
$$X=S_s V\oplus S_t V.$$
Indeed the cosets through zero must meet only at zero, and both subgroups have order $m$. Conversely the direct sum gives a unique intersection for every pair of cosets.

For any finite abelian group $H$ put $H[p]=\{h\in H:ph=0\}$ and
$$E_{p,d}(H)=\frac{H[p]\cap p^{d-1}H}{H[p]\cap p^d H}.$$
This quotient picks out the cyclic factors of order $p^d$. Indeed in $\mathbb Z_{p^j}$ the subgroup killed by $p$ is generated by $p^{j-1}$. It belongs to the numerator for $j\ge d$ and to the denominator for $j>d$. The other primes contribute zero. Both operations in the quotient are performed coordinate by coordinate on direct sums, and any homomorphism sends the numerator and denominator into the corresponding subgroups of the target. Thus for $r=r_{p,d}>0$ the spaces $E_{p,d}(S_s V)$ give pairwise complementary $r$-dimensional subspaces of $E_{p,d}(X)$ of dimension $2r$. Counting their nonzero vectors gives
$$k(p^r-1)\le p^{2r}-1.$$
This proves the upper bound.

For the converse, on the $2$ copies of each summand $(\mathbb Z/p^d\mathbb Z)^r$ use the $2r$ by $2r$ matrix of multiplication by $g$ in Theorem~\ref{consecutive}, written over $\mathbb F_p$ with the second copy as the chosen line. Take integer representatives of its entries and read them modulo $p^d$. The lift is invertible since its determinant is nonzero modulo $p$. For each $1\le j\le q$, the block from the second copy to the first in its $j$th power is invertible modulo $p$ by the distinct line property. It is therefore invertible modulo $p^d$ as well. Taking the direct sum of these lifts gives an automorphism $S$ with $X=V\oplus S^j V$ for $1\le j\le q$. Applying $S^s$ gives all the required pairs. The corresponding permutation unitary and its powers fix $e_0$.
\end{proof}

\begin{samepage}
\begin{corollary}\label{additivelayers}
The maximum number of endomorphisms of $A$ with pairwise invertible differences is $q$. One of them can be taken to be zero.
\end{corollary}
\end{samepage}

\begin{proof}
On $E_{p,d}(A)$ with $r_{p,d}>0$ the induced maps still have invertible differences. Their values at any fixed nonzero vector are distinct, giving the bound. Conversely, on each summand $(\mathbb Z/p^d\mathbb Z)^r$ lift the multiplication matrices of $q$ distinct elements of $\mathbb F_{p^r}$, taking the first matrix to be zero. The differences are invertible modulo $p$ and hence modulo $p^d$. The direct sums in the same order give the required endomorphisms.
\end{proof}

\section{Groups and minimal columns}

In the construction by powers we can multiply $2$ matrices and obtain a matrix outside the list, even after allowing scalar factors. Can we arrange for the product always to stay in the list up to a scalar? We call this forming a group modulo scalars. If all the matrices fix the same vector, every scalar factor in the multiplication table must be $1$, as we see by applying the product to this vector.

\begin{samepage}
\begin{proposition}\label{partitiongroup}
For odd $m>1$ a system of size $m+1$ as in Lemma~\ref{transverse} cannot form a group modulo scalars.
\end{proposition}
\end{samepage}

\begin{proof}
$2$ distinct labels lie in a common part of at most one of the image partitions, by Lemma~\ref{transverse}. They do so in exactly one since
$$(m+1)m\binom m2=\binom{m^2}2.$$
If the representatives form a group modulo scalars, their permutations act on these partitions by left multiplication on the indices. All the partitions are distinct, so no nonidentity element fixes any of them. The group has even order. Pairing elements with their inverses leaves, besides the identity, an element of order $2$, called an involution. Its permutation is nontrivial and interchanges $2$ labels. The unique partition in which these labels lie together is fixed, a contradiction.
\end{proof}

\begin{samepage}
\begin{proposition}\label{ninegroup}
In dimension $9$ no system of size $4$ with a common eigenvector of support $3$ forms a group modulo scalars.
\end{proposition}
\end{samepage}

\begin{proof}
Normalize the representatives to fix the common unit vector $v$. They now form a group, since scalar factors disappear on evaluating at $v$. By diagonal conjugation we can take $v$ constant on its support $B$. Write $w_+,w_-$ for the $2$ nonconstant normalized Fourier columns on $B$, extended by zero. By Theorem~\ref{compression} the $6$ vectors $U_gw_+,U_gw_-$ for $g\ne e$ form an orthonormal basis on $B^c$.

For each $g\ne e$, every row outside $B$ restricted to $B$ consists of $3$ entries of modulus $1/3$ summing to zero. Such a triple is a scalar multiple of $(1,w,w^2)$ or $(1,w^2,w)$, where $w$ is a primitive cube root of unity. Indeed $3$ unit vectors summing to zero make pairwise angles $2\pi/3$. Thus exactly one of $U_gw_+,U_gw_-$ is nonzero at that row, with modulus $1/\sqrt3$. Their supports partition $B^c$ into $2$ triples. $2$ distinct partitions of $6$ sites into triples would have $2$ parts meeting in a single site, contradicting orthogonality. Hence all $3$ partitions are the same, say $\{C,D\}$.

Choose an involution $j$ and write $t,u$ for the $2$ elements other than $e,j$. Left multiplication by $j$ interchanges $t,u$. Take the $2$ orthogonal vectors $U_tw_a,U_uw_b$ supported on $C$, with $a,b\in\{+,-\}$. Their images under $U_j$ are $U_uw_a,U_tw_b$. Both are supported on $C$ if $a=b$, and both on $D$ otherwise. The corresponding block of $U_j$ from $C$ to one triple has squared Hilbert-Schmidt norm at least $2$. Flatness gives $9/9=1$, a contradiction.
\end{proof}

\subsection*{An obstruction involving only the minimal columns}

What did we use about the large matrices in this argument? On each row outside $B$ we looked at just $m$ entries, those in the columns indexed by $B$. After conjugating these entries and multiplying by $\sqrt m$ we have a unit vector $r_t(y)$. If a member $J$ with $J^2=I$, $J\ne I$, permutes the system by left multiplication, we can recover the entries of $J$ outside $B$ by comparing such vectors for $U_t$ and $JU_t$. Flatness forces many of the comparisons to give a scalar product of intermediate modulus.

\begin{samepage}
\begin{theorem}\label{crosscolumns}
Suppose $N=m^2$, $k=m+1$ and $v$ is a common unit eigenvector of support $B$ of size $m$. Normalize all representatives to fix $v$. Suppose a nonidentity involution $J$ among them permutes the system by left multiplication, with $JU_t=U_{\sigma(t)}$, $U_0=I$ and $U_j=J$. For $t\ne0$ and $y\notin B$ put
$$r_t(y)=\sqrt m\,P_B U_t^* e_y.$$
Among the numbers
$$\left|\left\langle r_{\sigma(t)}(y),r_t(z)\right\rangle\right|,
\qquad t\ne0,j,\qquad y,z\notin B,$$
at least $m(m-1)$ lie strictly between zero and one. More precisely the sum of $1-a^2$ over the positive numbers $a$ on this list is at least $m(m-1)$.
\end{theorem}
\end{samepage}
\begin{proof}
Put $Y=B^c$ and $d=|Y|=m(m-1)$. The vectors $r_t(y)$ are unit vectors in $W=\mathbb C^B\ominus\mathbb Cv$ by flatness and the equation $U_t v=v$. For each $t\ne0$,
$$\sum_{y\in Y}r_t(y)r_t(y)^*=mP_W$$
by Theorem~\ref{compression}. The subspaces $U_t W$ for these $m$ indices decompose $\mathbb C^Y$ orthogonally. Apply $J$ to this resolution of the identity and compress back to $Y$. The $j$th summand disappears and we get
$$mJ_{yz}=\sum_{t\ne0,j}r_{\sigma(t)}(y)^* r_t(z).$$
For each ordered pair $y,z$ at least one summand is nonzero. On the diagonal there must be at least $2$, since $\sigma$ is a fixed-point-free involution and the terms there occur in conjugate pairs. Hence the list has at least $d^2+d$ positive entries. On the other hand the sum of the squared moduli for each $t$ is $m^2(m-1)$ by the frame identity. Summing over $m-1$ indices gives $d^2$. Subtraction proves both bounds.
\end{proof}

In particular no group at odd $m>1$ can have the following property for even one involution. For each pair $t,\sigma(t)$ outside $0,j$, all the rows on the minimal columns, restricted to $Y$ and normalized as above, belong up to phases to a common orthonormal basis of $W$ for that pair. Indeed left multiplication acts after normalization since the projective scalar disappears on $v$. The overlap list would contain only zeros and ones. This recovers Proposition~\ref{ninegroup} directly from the $2$ Fourier directions in dimension $3$. No partition of the outside sites is needed, and no restriction is imposed on the entries in $Y\times Y$ beyond the system axioms.

\subsection*{An exact reduction for the group question}

In fact, for a group the same columns determine every matrix. To see why, put $W=\mathbb C^B\ominus\mathbb Cv$. Once we know $U_t$ on $W$ for all $t$, we know $U_g$ on $U_tW$ by the rule $U_g(U_t w)=U_{gt}w$. These spaces fill $v^\perp$. We now write out this reconstruction in blocks, so that one can test the phases using rectangular matrices only.

\begin{samepage}
\begin{theorem}\label{framegroup}
Fix an abelian group $G$ of order $m+1$, a set $B$ of $m$ sites and its complement $Y$ of $m(m-1)$ sites. Let $v$ be the normalized constant vector on $B$, extended by zero. The systems with projective group $G$ fixing the line of $v$ are parametrized after normalization by $m$ matrices $H_t$ of size $m(m-1)$ by $m$, indexed by $t\in G-\{e\}$, with phase entries. The exact conditions are
$$H_t^*H_r=\delta_{tr}(m^2 I-m\mathbb I),\qquad
S_g=\sum_{t\ne e,g^{-1}}H_{gt}H_t^*,\qquad
|(S_g)_{yz}|=m\quad(g\ne e,\ y,z\in Y),$$
where $\mathbb I$ denotes the all-ones matrix. In the last test it suffices to require $|(S_g)_{yz}|\le m$. The reconstruction is
$$U_g=\begin{pmatrix}
\frac{\mathbb I}{m}&\frac{H_{g^{-1}}^*}{m}\\[4pt]
\frac{H_g}{m}&\frac{S_g}{m^2}
\end{pmatrix}\quad(g\ne e),\qquad U_e=I,$$
with the sites ordered as $B,Y$.
\end{theorem}
\end{samepage}
\begin{proof}
Normalization on $v$ removes the projective factors. For a system take $H_t=m(U_t)_{Y,B}$. The orthogonal decomposition in Theorem~\ref{compression} gives the Gram conditions. Conversely these conditions make the maps $A_t=H_t/m$ isometries from $W=\mathbb C^B\ominus\mathbb Cv$ onto mutually orthogonal subspaces spanning $\mathbb C^Y$, and they annihilate $v$. Add the natural inclusion $A_e$ of $W$ in $\mathbb C^B$. The unitary representation fixing $v$ and taking $A_t w$ to $A_{gt}w$ is forced. Its block form gives precisely the displayed formula. Each row on $Y$ has squared norm $1/m$ on $B$, leaving $1-1/m=|Y|/m^2$ on $Y$. Thus the $1$-sided bound forces equality throughout. This proves the parametrization and the test.
\end{proof}

\begin{samepage}
\begin{corollary}\label{crossalphabet}
Suppose $m>1$ is odd and $j$ is an involution in the group of Theorem~\ref{framegroup}. For every $y\in Y$ the list
$$H_{jt}(y,x)\overline{H_t(y,x)}\qquad(t\ne e,j,\ x\in B)$$
cannot consist entirely of roots of unity of order a power of $2$. If for a fixed odd prime $p$ every one of these lists consists of roots of $p$-power order, then $p$ divides $m$.
\end{corollary}
\end{samepage}
\begin{proof}
The list is paired under conjugation, so it sums to $\pm m$ by the diagonal test. Here is an elementary way to reduce this sum. For roots of $p$-power order choose one primitive root $w$ of sufficiently large $p$-power order and write the sum as a polynomial in $w$ with integer coefficients. We can replace $w$ by $1$ in any such equality provided we read the result modulo $p$, since the minimal polynomial of $w$ takes the value $p$ at $1$. Take $p=2$ first. There are $m(m-1)$ terms, contradicting oddness of $m$. For the second assertion both signs occur equally often. Indeed the representation is a fixed line plus copies of the regular representation, so the trace of $U_j$ on the full space is one and its block on $B$ already contributes one. Putting $w=1$ in the $2$ sums modulo $p$ gives $m(m-1)\equiv m\equiv-m$ modulo $p$, as asserted.
\end{proof}

Write $w_h=e^{2\pi i/h}$ and let $\mu_h$ denote the group of all $h$th roots of unity.

\begin{samepage}
\begin{theorem}\label{alphabetclosure}
In Theorem~\ref{framegroup} suppose the $H_t$ have entries in $\mu_h$ for odd $h$ and for each prime $p$ dividing $m$ some positive power of $p$ equals $-1$ modulo the largest divisor of $h$ prime to $p$. This is the self-conjugacy condition of Section 8. Then $m U_g$ has entries in $\mu_{2h}$ for every $g\ne e$. If $h=p^a$ with $p$ odd and $p\nmid m$, no such system exists for odd $m$. For $h=p$ and $m=p^b$ with $b$ a positive integer, the multiplicities among the $m(m-1)$ summands computing any entry of $S_g$ for $g\ne e$ have one of the following $2$ patterns.
$$\begin{array}{c|cc}
 &\text{one distinguished root}&\text{each other root}\\ \hline
 +&\frac{m(m-2)}p+m&\frac{m(m-2)}p\\[5pt]
 -&\frac{m^2}p-m&\frac{m^2}p
\end{array}$$
In particular at $m=p$ the distinguished root in a negative entry never appears. In the positive case it appears $2(p-1)$ times.
\end{theorem}
\end{samepage}
\begin{proof}
For $g\ne e$ each entry $s$ of $S_g$ lies in $\mathbb Z[w_h]$ and satisfies $s\bar s=m^2$. The argument of Theorem~\ref{squarelists} on primes fixed by conjugation shows that $s/m$ is an algebraic unit with all conjugates on the unit circle, hence a root of unity in $\mathbb Q(w_h)$. The second assertion follows from Corollary~\ref{crossalphabet}. For $h=p$, write $s=\pm mw_p^j$. Subtracting the signed term on the right from the phase sum gives a relation among $p$th roots with all coefficients equal by the minimal polynomial. The total coefficient sum is $m(m-1)\mp m$. This gives the $2$ rows.
\end{proof}

\begin{samepage}
\begin{proposition}\label{crossfive}
For $m=5$ there is no group in Theorem~\ref{framegroup} such that for each $y$ all $H_t(y,x)$, as $t,x$ vary, belong to one scalar multiple of $\mu_5$ depending on $y$.
\end{proposition}
\end{samepage}
\begin{proof}
We give a finite proof with the exact counts reproduced by \texttt{cross5.cpp}. Diagonal conjugation on $Y$ removes the scalars. The group is cyclic of order $6$, written additively. For each $y$ we have $5$ permutations $a_t$ of $0,1,2,3,4$, giving the exponents of $H_t(y,x)$ in the order of $x\in B$. Indeed the entries sum to zero by the Gram identity, so each root occurs once.

For $2$ such lists $a,b$ define $D_g(a,b)$ by counting the $5$ residues of
$$a_{t+g}(x)-b_t(x)\pmod5,\qquad t\ne0,-g,\qquad x\in B.$$
For $g\ne0$, even for the same site, the sorted list must be $(3,3,3,3,8)$ or $(0,5,5,5,5)$ by Theorem~\ref{alphabetclosure}. For $g=0$ and distinct sites it is $(5,5,5,5,5)$ since $\sum_t H_tH_t^*=25I_Y$ with $t$ running over the nonzero elements.

Choose a site $y$ with the negative sign at $g=3$, possible by the trace calculation above. Permute $B$ to set $a_1$ equal to the identity. Of the $120^4$ lists, $4056$ pass the diagonal tests for $g=1,2,3$ and $2696$ also have the required negative sign. The other diagonal tests are conjugates. For a second site we may add the same residue to all its exponents to put $b_1(0)=0$. Its candidates are obtained from the $4056$ lists by the $24$ reorderings fixing zero. Of the ordered pairs of candidates, the successive numbers passing the tests $g=0,1,2,3,4,5$ are
$$4606936,\quad525448,\quad14880,\quad3380,\quad3240,\quad2960.$$
For any fixed first list at most $3$ second lists survive. The other $19$ sites must give distinct lists by the test at zero. This contradiction proves the claim.
\end{proof}

The same obstruction works for a larger class of roots. The point is that it is enough to pass from a larger alphabet to $5$th roots for $2$ sites at a time.

We next allow any order $h$ prime to $6$. The difficulty is that even the rows of length $5$ can now have arbitrary rotations by $h$th roots. The proof removes these rotations from the scalar product tests. It suffices to do this for pairs of sites, always keeping the same first site.

\begin{samepage}
\begin{theorem}\label{crossrough}
For $m=5$ there is no group in Theorem~\ref{framegroup} such that for each $y$ all $H_t(y,x)$ belong to one scalar multiple of $\mu_h$ depending on $y$, with $(h,6)=1$.
\end{theorem}
\end{samepage}
\begin{proof}
Remove the scalar at each site and write the group additively as above. We can include a factor $5$ in $h$. Recall that for a prime power $q^b$ exactly dividing $h$, any fewer than $q$ distinct $q^b$th roots are linearly independent over $\mathbb Q(w_{h/q^b})$. Indeed the minimal polynomial is
$$1+X^{q^{b-1}}+\ldots+X^{(q-1)q^{b-1}}$$
by the cyclotomic degree formula. In a relation of degree below $q^b$ the coefficients are thus constant on residue classes modulo $q^{b-1}$.

Each row $H_t(y,\cdot)$ is a rotated regular pentagon. In fact in a vanishing sum of at most $5$ $h$th roots, grouping by each prime power component above $5$ gives vanishing sums separately. For a power of $5$ the polynomial just displayed requires at least $5$ terms and gives a regular pentagon in case of equality. Consequently we can write each row as a phase in $\mu_h$ times a permutation of the $5$th roots. A term in a shift test will now mean the inner product of $2$ such rows, thus a scalar in $\mu_h$ times an element of $\mathbb Z[w_5]$. We retain the tests
$$s=\sum_{t\ne0,-g}\sum_{x\in B}H_{t+g}(y,x)\overline{H_t(z,x)},\qquad
s\bar s=25\quad(g\ne0),\qquad s=0\quad(g=0,\ y\ne z).$$
Deleting a prime power component from the phases preserves the zero test at once, since there are only $5$ terms in our convention.

First let $q^b$ be the exact power of a prime $q\ge11$ dividing $h$. In each phase split off its $q^b$th root factor. We wish to replace all these factors by $1$. To preserve $|s|$ it suffices to prove that after collecting terms with the same factor, only one nonzero coefficient remains. Write $s=\sum_i c_iw_{q^b}^i$ with $c_i\in\mathbb Z[w_{h/q^b}]$. For $g\ne0$ there are at most $4$ nonzero coefficients. What prevents cancellation between these $4$ terms? We use $s\bar s=25$ to obtain a permutation of their exponents. Let $\sigma$ fix the $5$-power roots and raise the other prime power roots to the $5$th power. This automorphism fixes each prime above $5$. Indeed on the part of conductor prime to $5$ it acts by Frobenius, and adjoining the $5$-power roots is totally ramified there, by the Eisenstein polynomial for $w_{5^a}-1$ over an unramified extension of $\mathbb Q_5$. Since $s\bar s=25$, the ideals of $s$ and $\sigma(s)$ agree. Their quotient is a unit with all conjugates of modulus $1$, hence a root of unity by Kronecker's theorem. Thus
$$\sigma(s)=\eta w_{q^b}^j s,\qquad \eta\in\mu_{2h/q^b}.$$
Comparing at most $8$ powers by independence shows that the support of the $c_i$ is invariant under $i\to 5i-j$ modulo $q^b$. Translate the unique fixed point to zero. Every nonzero orbit has length divisible by the order of $5$ modulo $q$. Among primes $q\ge11$ only $13$ and $31$ can give order at most $4$, by factoring $5^r-1$ for $1\le r\le4$. For $31$ a nontrivial orbit must have length $3$. Since $31$ divides $5^3-1$ only once, the translated support is $\{u,5u,25u\}$, possibly with zero adjoined, where $31u=0$ and $u\ne0$. Its differences occupy at most $13$ residues including zero, and $4u$ occurs just once. The coefficient at $4u$ in $s\bar s$ cannot vanish, contradicting independence in $s\bar s=25$. For $13$ the only alternative to singleton support is an orbit of length $4$. Since $13$ divides $5^4-1$ just once, this orbit has the form
$$\{u,-u,5u,-5u\},\qquad 13u=0,\quad u\ne0.$$
Its differences occupy at most $9$ residues including zero, and $2u$ occurs just once. The coefficient at $2u$ in $s\bar s$ cannot vanish, contradicting independence in $s\bar s=25$. Thus the support is a singleton. Deleting the component from all phases multiplies $s$ by a root and preserves the test.

After these deletions $h=5^a7^b$. Here $5$ is self-conjugate modulo $7^b$ if $b>0$, since its order modulo $7$ is $6$ and the only element of order $2$ modulo $7^b$ is $-1$. The argument of Theorem~\ref{alphabetclosure} gives $s=\pm5w_h^j$ for $g\ne0$. Comparing the $4$ terms with this one term permits deletion of $7^b$ by independence. We now have only $5$-power roots and the same signed formula for $s$.

It remains to remove powers of $5$ beyond the first. Each row is a regular pentagon, so its rotation is determined modulo a $5$th root. Write $L=\mu_{5^a}/\mu_5$ additively, and let $u_t(y)$ be the class of the row phase. Grouping by $L$ in an equality of phase sums is valid by independence of the representatives $1,w_{5^a},\ldots,w_{5^a}^{5^{a-1}-1}$ over $\mathbb Q(w_5)$. In the diagonal test at $g=3$ the sum is real, hence $\pm5$. The $2$ conjugate pairs of terms come from $(1,4)$ and $(2,5)$. Both pairs must have class zero. Indeed a single pair of class zero would have to give $\pm5$ alone. Its $10$ $5$th roots would have multiplicities $(6,1,1,1,1)$ or $(-2,3,3,3,3)$, with the first entry at one. The first case requires exactly $3$ agreements of $2$ permutations, leaving a transposition whose $2$ opposite differences each occur twice after conjugation. Neither case is possible. Thus $u_t(y)$ depends only on $t$ modulo $3$. Normalize each site separately so that $u_1(y)=0$.

In the diagonal test at $3$ the sign survives every prime deletion since the real sum is multiplied by a root of odd order. Fix a first site $y$ with negative sign at $3$. For the $3$ indices modulo $3$ consider the successive differences
$$d_i(y)=u_{i+1}(y)-u_i(y).$$
Choose lifts of these differences to $\mu_{5^a}$, written additively for this step, equal for equal differences and summing to zero. This is possible since the $3$ differences sum to zero and multiplication by $2$ and $3$ is invertible. For any second site $z$ we can make the same choice respecting all equalities with the fixed lifts for $y$. To see this, a triple with all entries equal is zero, and we take zero as the lift of zero. A triple with $2$ distinct values has the form $(d,d,-2d)$ up to order. Either prescribed value determines the other uniquely. If both occur in the first triple, its third entry must be $d$, so the prescriptions agree. For $3$ distinct values the last lift can be chosen by subtraction, since if all $3$ occur in the first triple the sums already agree. In making the first choice, a pair $d,-d$ occurring with zero is lifted to opposite values. These choices for the second site can be made once for each ordered triple of classes, independently of the permutations of the $5$th roots.

Adding the successive differences, starting at index $1$ with value zero, gives lifts of $u_i(y),u_i(z)$ on the $3$ indices. Divide each row by its lifted phase, returning to multiplicative notation. For each $g$, equal classes
$$u_{t+g}(y)-u_t(z)=u_{r+g}(y)-u_r(z)$$
give equal quotients of lifts. Indeed for distinct residues $t,r$ modulo $3$ the equality compares $2$ successive differences, possibly with both signs reversed. The same holds for each diagonal test. By independence over $\mathbb Q(w_5)$, all class sums are zero except for the class carrying the signed term when $g\ne0$. Division therefore preserves all tests for this pair and the negative sign at $3$ for the first site.

Finally the second lists, now over $5$th roots and normalized as in Proposition~\ref{crossfive}, are distinct. If $2$ coincided, their original rows after the prime deletions would differ for each $t$ only by a scalar. The zero shift test between them would give a vanishing sum of $5$ $5$-power roots after division by $5$. These must be a rotated regular pentagon, so the scalar classes agree for all $t$. The normalization at one makes that common class zero. The chosen lifts for the $2$ sites are then identical, making the $5$ scalars equal, a contradiction. Thus the same fixed first list would admit $19$ distinct second lists, contrary to the bound of $3$ in the proof of Proposition~\ref{crossfive}.
\end{proof}

\section{Rank-one blocks and minimal eigenvectors}

Suppose we cut each matrix into $m$ by $m$ blocks as in Section 2. A rank-one block carries one input direction to one output direction. For a single matrix these $2$ sets of directions can differ. The ranks of the blocks of $U_s^*U_t$ tell us when we can use the same local bases on both sides of all our matrices.

\begin{samepage}
\begin{theorem}\label{rankrecognition}
Let $k\ge3$ and fix a partition of the $m^2$ coordinates into $m$ blocks of size $m$. A system of size $k$ has the form of Lemma~\ref{transverse} in some flat local bases if and only if every block of every $U_s^*U_t$ with $s\ne t$ has rank $1$. The local bases are then unique up to phases and permutations.
\end{theorem}
\end{samepage}

\begin{proof}
Necessity follows from the proof of the lemma. Conversely write the $(i,j)$ block of $U_s$, for $s\ne0$, as $a^s_{ij}(b^s_{ij})^*$ with unit vectors, since its Hilbert-Schmidt norm is one. Both vectors are flat on their blocks. Summing their rank-one projections and using unitarity shows that the $a^s_{ij}$ for fixed $i$ and the $b^s_{ij}$ for fixed $j$ form orthonormal bases.

For distinct nonzero $s,t$ the $(i,j)$ block of $U_s^*U_t$ is
$$\sum_l b^s_{li}\big((a^s_{li})^*a^t_{lj}\big)(b^t_{lj})^*.$$
The $2$ outer families indexed by $l$ are orthonormal bases. Thus in these bases the displayed block is diagonal, with entries $(a^s_{li})^*a^t_{lj}$. This block has rank $1$ and Hilbert-Schmidt norm $1$, so exactly one coefficient is nonzero and it has modulus $1$. Thus for fixed $l$ all overlaps between the $2$ local output bases have modulus $0$ or $1$. These bases agree up to phases and permutations. The same argument applied to the adjoints identifies all the input bases, since $U_sU_t^*=U_t^*U_s$.

Write $U_s=A M_s B^*$ for $s\ne0$, with $A,B$ the $2$ block diagonal basis matrices and $M_s$ a permutation matrix with phases on its nonzero entries. For distinct nonzero $s,t$ we have
$$U_s^*U_t=B M_s^*M_t B^*=A M_t M_s^* A^*.$$
In either description the blocks have just one nonzero entry in local coordinates, since they have rank $1$. Their ranges in each output block recover all the local basis lines. Thus $A,B$ also agree up to phases and permutations, proving both assertions.
\end{proof}

\begin{samepage}
\begin{corollary}\label{rankblocks}
For odd $m>1$ a system of size $m+1$ forming a group modulo scalars admits no such partition with rank-one blocks for every nonidentity representative.
\end{corollary}
\end{samepage}

\begin{proof}
All relative products with distinct indices are scalar multiples of nonidentity representatives. Apply Theorem~\ref{rankrecognition} and Proposition~\ref{partitiongroup}.
\end{proof}

Even without a group law on the representatives, the orbits of the permutations impose a restriction.

\begin{samepage}
\begin{theorem}\label{labelorbits}
Let $m>1$ and $k=m+1$ in Lemma~\ref{transverse}. The group generated by the permutations has exactly one fixed label. Every other orbit has size divisible by $m+1$, and even by $2(m+1)$ when $m$ is odd.
\end{theorem}
\end{samepage}

\begin{proof}
The group is abelian by commutation of the monomial matrices. Its induced permutation group on each orbit $O$ acts regularly. Indeed any element fixing a point of $O$ fixes every point of $O$ by commutation and transitivity.

Take $|O|>1$ and choose a group element $g$ acting nontrivially on $O$. For every $x\in O$ exactly one partition $\sigma_s\mathcal P$ puts $x,gx$ in the same part, by the pair count in Proposition~\ref{partitiongroup}. For each $s$ the number of such $x$ is the same, since $\sigma_s^{-1}$ permutes $O$ and commutes with $g$. Consequently
$$|O|=(m+1)|\{x\in O:x,gx\text{ lie in the same part of }\mathcal P\}|.$$
When $m$ is odd the induced group on $O$ has even order $|O|$. Choose $g$ inducing an involution. The set on the right is then a union of pairs, proving the stronger divisibility.

Since $m^2\equiv1$ modulo $m+1$, at least one fixed label remains. $2$ fixed labels would be together in every partition or in none, which is impossible.
\end{proof}

In particular a common eigenvector of support $m$ is automatic at $k=m+1$ under the rank hypothesis of Theorem~\ref{rankrecognition}. For consecutive powers we can say more about the cycle lengths.

\begin{samepage}
\begin{corollary}\label{cyclelengths}
Suppose $\sigma_s=\sigma^s$ for $0\le s\le m$ in Theorem~\ref{labelorbits}. All nontrivial cycles of $\sigma$ have the same length $(m+1)d$, with $d$ dividing $m-1$. For odd $m$ the integer $d$ is even.
\end{corollary}
\end{samepage}

\begin{proof}
The lists of partitions with exponents $0,\ldots,m$ and $1,\ldots,m+1$ have $m$ partitions in common. The uncovered pairs determine the last partition uniquely, so $\sigma^{m+1}\mathcal P=\mathcal P$. Thus $\sigma$ cycles the $m+1$ partitions. Call their parts lines and the partitions directions. $2$ distinct points determine one line, and lines of different directions meet in one point.

If a power of $\sigma$ fixes a point other than the fixed label, it preserves the direction of the line through these $2$ points. It therefore preserves every direction. The lines through either fixed point are now invariant. Every point off their common line is the intersection of $2$ such lines and is fixed. Using a third fixed point off the common line shows that all its points are fixed as well. Hence each nontrivial cycle has length equal to the order of $\sigma$. Apply Theorem~\ref{labelorbits} and count the $m^2-1$ remaining points.
\end{proof}

\subsection*{The minimal common eigenvectors}

A fixed label gives one minimal common eigenvector. There can be others, even when the fixed label is unique. We first return to arbitrary systems and count the lines spanned by such vectors, with no choice of a simultaneous eigenbasis.

\begin{samepage}
\begin{theorem}\label{minimalsimplex}
Suppose $m>1$, $N=m^2$ and $k=m+1$. Let $n>0$ be the number of common eigenlines of support $m$. Their supports meet pairwise in one site, with no $3$ through a site. These lines belong to a single joint eigenspace $E$, with $\dim E\le m$. Unit vectors on the lines can be chosen with Gram matrix
$$\left(1+\frac1m\right)I_n-\frac1m\mathbb I.$$
In particular $n\le m+1$, and $n=m$ is impossible. At $n=m+1$ the vectors form a regular simplex spanning $E$.
\end{theorem}
\end{samepage}

\begin{proof}
Fix one unit vector $v$ with support $B$. By Corollary~\ref{two} and its proof all pairwise intersections have size $1$ and all eigenvalue lists agree. On their joint eigenspace $E$ we have
$$\langle x,y\rangle=(m+1)\langle P_B x,P_B y\rangle
-m\langle x,v\rangle\langle v,y\rangle.$$
Indeed this follows on $E\ominus\mathbb Cv$ by polarization of Theorem~\ref{compression}, and the terms involving $v$ follow from $P_Bv=v$. Thus $P_B$ is injective on $E$, giving the dimension bound. $2$ other lines meeting $B$ at the same site would have proportional restrictions and would coincide. This proves finiteness and the intersection assertions, since $B$ was arbitrary.

Choose the other unit vectors to agree with $v$ at their intersections with $B$. Their scalar products with $v$ are $1/m$, and their restrictions to $B$ are mutually orthogonal. The displayed formula gives $-1/m$ for every pair of these other vectors. Replacing $v$ by $-v$ gives the asserted Gram matrix. It has eigenvalue $1+1/m$ on vectors with sum zero, and $1-(n-1)/m$ on the constant vector. Its positivity gives $n\le m+1$, and its rank is $n$ for $n\le m$ and $m$ for $n=m+1$.

If $n=m$, each support has exactly one site on no other support. At each pairwise intersection the $2$ entries are opposite by the Gram matrix. Hence the sum of the $m$ unit vectors is supported on the $m$ private sites and has norm $1$. It gives a new common eigenline of support $m$, a contradiction.
\end{proof}

\begin{samepage}
\begin{corollary}\label{oddminimal}
For odd $m>1$ in Theorem~\ref{labelorbits} the number of common eigenlines of support $m$ is at most $(m+1)/2$. For arbitrary systems of size $m+1$ it is at most $2$ at $m=3$ and at most $4$ at $m=5$.
\end{corollary}
\end{samepage}

\begin{proof}
In the monomial case a joint eigenvector for prescribed eigenvalues is determined by one coordinate per orbit in the local bases. The phase factors merely prescribe the ratios along the arrows. Hence
$$\dim E\le 1+\frac{m^2-1}{2(m+1)}=\frac{m+1}2<m.$$
The rank assertion of Theorem~\ref{minimalsimplex} proves the first bound.

For the other bounds assume at least $3$ lines and choose the vectors of Theorem~\ref{minimalsimplex}, denoted by $v_A$ on support $A$. Multiply one noninitial representative $U$ by a scalar so it fixes them all. For $2$ supports $A,B$ write $i$ for their common site. On every further support $C$ consider the sum
$$0=(Uv_C)_i=\sum_{j\in C} U_{ij} v_C(j).$$
At $j\in A\cap C$ the summand equals $-v_A(i)/m$, by compression to $A$ and the opposite entries at $j$. The summand at $B\cap C$ is $-v_B(i)/m$, cancelling the first. Thus $m-2$ terms of equal positive modulus must sum to zero. This excludes $m=3$.

At $m=5$ each remaining triple is a scalar multiple of the cube roots of unity. For $2$ further supports $C,D$ the terms at $C\cap D$ occur in the remaining triples by the absence of triple intersections. They are opposite. Thus the ratio of the $2$ scalar factors belongs to $-\mu_3$, where $\mu_3$ is the group of cube roots of unity. $3$ further supports are impossible since multiplying the $3$ ratios cyclically would put $1$ in $-\mu_3$. This proves the last assertion.
\end{proof}

\begin{samepage}
\begin{proposition}\label{minimalexamples}
With local Fourier bases the system of Theorem~\ref{consecutive} has exactly $2$ common eigenlines of support $m$ for $m>2$. For every power of $2$ $m>1$ there is a cyclic system of size $m+1$ with exactly $m+1$ such lines.
\end{proposition}
\end{samepage}

\begin{proof}
For the first assertion the fixed space of the generator has dimension $2$, since the label permutation has $2$ cycles. Besides $e_0$, the unit vector $m^{-1}\sum_{x\in X}e_x$ is fixed and has exactly one nonzero coordinate in each block by Fourier orthogonality. These $2$ lines exhaust the possibilities by Theorem~\ref{minimalsimplex} when $m>2$.

For the second assertion take $X=\mathbb F_{m^2}$ as before and use the cyclic group of norm $1$ elements acting by multiplication. It has order $m+1$ and meets $\mathbb F_m^\times$ only in $1$, since the norm of a scalar $a$ is $a^2$ and the characteristic is $2$. Its images of a line through zero therefore have all $m+1$ directions. Lemma~\ref{transverse} gives a system.

Choose $\alpha\in X\setminus\mathbb F_m$ and write the labels as $x+\alpha y$ with $x,y\in\mathbb F_m$. Take the blocks at fixed $x$ and the local Fourier vectors
$$e_{x+\alpha y}(x',t)=\delta_{xx'}m^{-1/2}\psi(ty),$$
where $\psi$ is a nontrivial additive character of $\mathbb F_m$. Besides $e_0$ there are the fixed unit vectors
$$w_c=\frac1m\sum_{x,y\in\mathbb F_m}\psi\big(c\,\operatorname{Norm}(x+\alpha y)\big)e_{x+\alpha y},
\qquad c\in\mathbb F_m.$$
Indeed the coefficient is constant on each orbit. We have
$$\operatorname{Norm}(x+\alpha y)=x^2+\operatorname{Tr}(\alpha)xy+
\operatorname{Norm}(\alpha)y^2,$$
using trace and norm to $\mathbb F_m$. For fixed $x$ the phase is a constant times an additive character of $y$, since squaring is additive. Each such character has the form $y\to \psi(ty)$, so Fourier orthogonality leaves one site per block. The $w_c$ span distinct lines. Their coefficients at label zero coincide, and equality of all coefficients forces equality of $c$ by surjectivity of the norm and nontriviality of $\psi$. None is proportional to $e_0$. Theorem~\ref{minimalsimplex} now gives the exact count.
\end{proof}

\subsection*{Mixed orders and the scope of the affine model}

Write $\lambda(m)=\min_{p\mid m}p^{v_p(m)}$. Theorem~\ref{layers} gives $1+\lambda(m)$ as the largest size over all abelian label groups of order $m$ in that construction. Indeed $p^{r_{p,d}}\le p^{v_p(m)}$, and taking each primary component elementary gives equality. The following shows how far this model can be enlarged while retaining exactly the same bound.

\begin{samepage}
\begin{theorem}\label{normalblocks}
On a group $X$ of order $m^2$ let the partition consist of the cosets of a normal subgroup $V$ of order $m$. Allow label permutations which are translations composed with automorphisms. If a system of Lemma~\ref{transverse} has size at least $3$, then $X$ is abelian and isomorphic to $V\times V$. The best size over all these groups and normal subgroups is exactly $1+\lambda(m)$.
\end{theorem}
\end{samepage}
\begin{proof}
Translations leave each normal coset partition invariant. The images $V_i$ under the automorphisms are normal, with pairwise trivial intersection by considering the parts through the identity. Thus $[V_1,V_2]\subset V_1\cap V_2=1$ and $X=V_1\times V_2$ by the orders. A third subgroup projects isomorphically onto both factors. It is the graph of an isomorphism $f$. Conjugating $(x,f(x))$ by $(y,1)$ gives $(yxy^{-1},f(x))$ in the same graph. Injectivity gives $yxy^{-1}=x$. This proves commutativity. Now apply Theorem~\ref{layers} and its construction.
\end{proof}

There is also a restriction without any group on the labels. It applies even when no minimal vector is assumed.

\begin{samepage}
\begin{proposition}\label{netbound}
Fix a partition into $m$ coordinate blocks of size $m$. Suppose all blocks of all relative products of different members have rank $1$, and $k\ge3$. If $d=m+1-k\ge1$ and
$$m>f(d-1),\qquad f(x)=\frac{x^4}2+x^3+x^2+\frac{3x}2,$$
there exists a projective plane of order $m$. The same is true when $d=0$. If also the label permutations are consecutive powers of $\sigma$ and $m>d^2$, the resulting affine plane can be chosen so that $\sigma$ is a collineation cycling at least $k$ directions.
\end{proposition}
\end{samepage}
\begin{proof}
Use $2$ of the partitions of Theorem~\ref{rankrecognition} as rows and columns of a square array. Each further partition cuts the array into $m$ sets meeting each row and column once. Taking all these sets, rows and columns as lines gives $k$ directions, with one intersection for each pair of lines of different directions. This is a net of order $m$ and deficiency $d=m+1-k$. At deficiency zero it is an affine plane. Otherwise Bruck's completion theorem \cite{brucknet} applies. Adding the line at infinity gives the projective plane. In the power case, the completed affine plane and its image share at least the $k-1$ prescribed directions of exponents $1,\ldots,k-1$. For $k\ge4$ Bruck's uniqueness theorem \cite{brucknet} for this subnet of deficiency $d+1$ makes the $2$ planes identical as sets of lines. For $k=3$ and $m>(m-2)^2$ we have $m=2,3$. The $2$ shared directions give a grid. For $m=2$ the other direction is forced. For $m=3$ the $6$ possible transversals of the grid are all needed to complete it. Thus $\sigma$ preserves the plane and its orbit of the original direction has length at least $k$.
\end{proof}

For example if $m\equiv1,2$ modulo $4$ and $m$ is not a sum of $2$ squares, the Bruck-Ryser theorem \cite{brplane} excludes such a plane. At $m=10$ the exclusion follows from \cite{lamplane}. Thus in all these orders greater than $4$ the rank-one block model has $k\le m-2$, since $f(1)=4$. At $m=6$ the exact maximum in that model is $3$, with or without a minimal vector. Indeed $4$ directions would give $2$ orthogonal Latin squares of side $6$ by using the first $2$ directions as grid coordinates, contrary to Tarry's theorem \cite{tarry}. The lower bound is attained by Theorem~\ref{layers}. These upper bounds concern the rank hypothesis only.

\section{Flat eigenbases and difference matrices}

Suppose there is a simultaneous eigenbasis $V$ which is itself flat. Since $U_s^*V$ is obtained from $V$ by multiplying columns by phases, the columns of $V$ give one additional unbiased basis. This argument uses no choice of an ordering for those columns.

\begin{samepage}
\begin{theorem}\label{flat}
A system with a flat simultaneous eigenbasis satisfies $k\le N$. If $N=m^2$ and the system has a common eigenvector of support $m$, then $k\le m$.
\end{theorem}
\end{samepage}

\begin{proof}
The first bound follows from the preceding observation and Proposition~\ref{orthogonality}. For the second, take $k\ge2$ and let $v$ be the given unit vector. Since $U_1$ is flat it is nonscalar. At least one column $w$ of $V$ has $U_1$-eigenvalue different from the one on $v$, so $w\perp v$. The mass of $w$ on the support of $v$ is $m/N=1/m$. Theorem~\ref{compression} gives $k/m\le1$.
\end{proof}

For $k=N$ the extra basis has an intrinsic description. Weiner \cite{weiner} proved that any $N$ mutually unbiased bases in dimension $N>1$ extend to $N+1$. The last basis is unique up to phases and order. Indeed its traceless diagonal space must be the orthogonal complement of the first $N$ such spaces among the traceless matrices, by the dimension count
$$N^2-1-N(N-1)=N-1$$
and adding the scalars recovers the full diagonal algebra. Its minimal projections give precisely the missing lines. Thus in Theorem~\ref{flat} the columns of $V$ realize this completion when $k=N$. In general the completion need not preserve commutation of representatives.

A common flat eigenbasis does not require simple joint spectrum. In the support problem the opposite must happen. If $E$ is the joint eigenspace containing $v$, and $d=\dim E$, then every diagonal entry of its orthogonal projection is $d/N$, by flatness of $V$. On the support of $v$ this is at least $|v_i|^2=1/m$. Hence $d\ge m$.

We specialize to a finite abelian group $G$ of order $N$. Take the normalized Fourier matrix $V$. Its columns are the characters of $G$ divided by $\sqrt N$. Thus $V_{x,\chi}=\chi(x)/\sqrt N$, where $\widehat G$ denotes the set of characters. For $G=\mathbb Z_N$ these are the usual columns $(w^{jx})_x$ before normalization, with $w=e^{2\pi i/N}$. A matrix $U_f=V\operatorname{diag}(f)V^*$ is unitary exactly when $|f|=1$, and then
$$(U_f^*U_g)_{xy}=\frac1N\sum_{\chi\in\widehat G}\overline{f(\chi)}g(\chi)\chi(x-y).$$
In particular $U_f^*U_g$ only depends on the difference of the $2$ indices, as for a circulant matrix. For each distinct pair the relative function $\bar f g$ must therefore be biunimodular, meaning that both the function and its normalized Fourier transform take values of modulus $1$. See \cite{fr}. Equivalently all its nonzero translation correlations vanish. Indeed the squared modulus of its Fourier sum is the Fourier sum of these correlations, and the correlation at zero is $N$.

When $G=\mathbb Z_p$ with $p$ prime, Haagerup \cite{haag} proves finiteness of the circulant complex Hadamard matrices with diagonal one. For a flat $U_f$ we can impose this normalization on $\sqrt p U_f$ by a single scalar. Dephasing by arbitrary independent row and column factors can destroy the circulant form. The question here is how many of the normalized choices can be taken simultaneously. For the construction of mutually unbiased bases by circulant and block-circulant matrices see Combescure \cite{comb1,comb2}.

\subsection*{A line in the Fourier spectrum}

Let $A$ be a finite abelian group of order $m>1$. Arrange the eigenvalues on an $m\times m$ square, with rows indexed by $t\in A$ and columns by $\chi\in\widehat A$. In other words the group of frequencies is $A\times\widehat A$. We will call the rows of this square lines. Suppose each $f_s$ is constant along the line $t=0$. Every vector supported on this line in Fourier coordinates is then a common eigenvector. What can we say about its support in the original coordinates?

For example take the vector with entries $\overline{\chi(y)}/\sqrt m$ on this line and zero elsewhere, with $y\in A$. In the original coordinates its value at $(\gamma,x)\in\widehat A\times A$ is
$$\frac{1}{m\sqrt m}\sum_{\chi\in\widehat A}\chi(x-y)=\frac{1}{\sqrt m}\delta_{xy}.$$
This gives $m$ orthogonal common eigenvectors on disjoint supports of size $m$. We can also see exactly what happens on each of the other lines.

\begin{samepage}
\begin{proposition}\label{lines}
Let $f_0=1,f_1,\ldots,f_{k-1}$ represent a system in this Fourier basis, each function being constant on the line $t=0$. On every other line the $k$ restrictions are pairwise orthogonal. In particular $k\le m$ and at equality these restrictions are the rows of a complex Hadamard matrix of order $m$.
\end{proposition}
\end{samepage}

\begin{proof}
For $s\ne r$ take $h=\overline{f_s}f_r$ and put $a_t=m^{-1}\sum_\chi h(t,\chi)$. At the physical characters trivial on the second factor the flatness condition reads
$$\left|\sum_t a_t\gamma(t)\right|=1\qquad(\gamma\in\widehat A).$$
Parseval gives $\sum_t|a_t|^2=1$. The initial term already has $|a_0|=1$, so $a_t=0$ on every other line. This is the required orthogonality.
\end{proof}

Here is a simple way to put a Hadamard matrix on each of the other lines. For each $t$, assign to row $s$ the row of the Fourier matrix with label $\alpha_s(t)$ and multiply it by a phase $z_s(t)$. In formulas, for maps $\alpha_s:A\to A$ vanishing at zero, put
$$f_s(t,\chi)=z_s(t)\chi(\alpha_s(t)).$$
We take $\alpha_0=0$ and $z_0=1$, so that $f_0=1$.

\begin{samepage}
\begin{theorem}\label{maps}
These functions give a system if and only if every difference $\alpha_r-\alpha_s$ with $r\ne s$ is a permutation of $A$.
\end{theorem}
\end{samepage}

\begin{proof}
At $(\gamma,y)\in\widehat A\times A$ the normalized Fourier sum of $\overline{f_s}f_r$ is
$$\sum_{\alpha_r(t)-\alpha_s(t)=-y}\overline{z_s(t)}z_r(t)\gamma(t).$$
Indeed the inner sum over $\chi$ is $m$ or zero. A permutation makes the displayed sum a single phase, and any omitted value gives a zero. Surjectivity suffices for bijectivity.
\end{proof}

For additive maps the exact maximum in Theorem~\ref{maps} is $q$ from Corollary~\ref{additivelayers}. For $m$ a prime power take the additive group of $\mathbb F_m$ and $\alpha_s(t)=st$ for $s\in\mathbb F_m$. Equivalently, writing $\chi_u(t)=\psi(ut)$ for a nontrivial additive character $\psi$, we get
$$f_s(t,u)=z_s(t)\psi(stu).$$
This attains the upper bound $m$ of Theorem~\ref{flat} in the presence of a minimal common eigenvector. With $z_s=1$ the representatives form an additive group. Varying the $m$ phases for each $s\ne0$ gives a torus of dimension $m(m-1)$ of ordered systems in the same Fourier basis, or $(m-1)^2$ after removing one scalar per representative other than $I$. Indeed the values at $u=0$ recover the parameters. This counts representatives modulo scalars alone.

For $A=\mathbb Z_m$ use the same maps with $0\le s<p$, where $p$ is the smallest prime divisor of $m$. The differences are units. Among maps given by multiplication modulo $m$ this number of choices is optimal by reduction modulo $p$. The program \texttt{lines.py} checks the character sums, including a change of the parameters $z_s$.

\subsection*{Varying the line phases}

Conversely, suppose we can rotate the rows of the square at different speeds, keeping all the required moduli constant. Must each row be a Fourier row up to phase? It suffices to make the experiment with one real parameter, changing the phases for one matrix at a time. We allow a general spectral group $\Gamma$ of order $m^2$ with a subgroup $H$ of order $m$. Choose representatives $c_t$ for its cosets, with $c_0=0$, and write $T=\Gamma/H$.

\begin{samepage}
\begin{theorem}\label{cosettest}
Suppose $k\ge2$ in the Fourier basis with spectral group $\Gamma$, with each $f_s$ constant on $H$. For each $s\ne0$ separately, suppose one can multiply $f_s$ on $c_t+H$ by $e^{iu l_t}$ with distinct real $l_t$, retaining a system for $u$ in an interval of positive length. Then
$$f_s(c_t+h)=z_s(t)\alpha_s(t)(h),\qquad \alpha_s:T\to\widehat H,$$
where $\alpha_0=0$, $\alpha_s(0)=0$ and $\alpha_s-\alpha_r$ is bijective for every $s\ne r$. Conversely these data give systems for arbitrary phases $z_s(t)$ with $z_0=1$.
\end{theorem}
\end{samepage}
\begin{proof}
An exponential sum $\sum_t b_te^{iu l_t}$ of constant absolute value on an interval has at most one nonzero coefficient. Otherwise the largest positive frequency in the squared modulus from the nonzero terms occurs only once, contradicting linear independence of distinct exponentials. Apply this to every normalized Fourier sum for $f_s$. Each coset contributes zero or a phase. For each coset at least one contribution is nonzero by Fourier inversion. Its unnormalized sum has modulus $m$, so the $m$ terms coincide. This gives the displayed character form, with the trivial character at zero.

At $\gamma\in\widehat\Gamma$ the coset $t$ contributes to the relative sum for $\bar f_r f_s$ exactly when $\alpha_s(t)-\alpha_r(t)=-\gamma|_H$, and then contributes a phase. Since every character of $H$ extends to $\Gamma$, a missed value violates flatness. This proves bijectivity. Conversely bijectivity leaves a single phase in every sum.
\end{proof}

Thus the largest size under this variation is exactly the largest number of rows in a difference matrix over $\widehat H$ of index $1$. Indeed the definition requires each difference of distinct rows to list all group elements once. Subtracting the first row and then making the initial column zero gives the indicated normalization. No splitting of $\Gamma$ is needed.

\begin{samepage}
\begin{corollary}\label{diffbound}
If $\widehat H$ has exactly one involution, the maximum in Theorem~\ref{cosettest} is $2$. For the support maximum of Section 11 we have
$$b_0(m)\ge5\qquad(m>3\text{ odd})$$
and if $3\mid m$ and $9\nmid m$ this improves the affine bound $1+\lambda(m)=4$. In this last case Theorem~\ref{maps} gives at least $5$ bases over every abelian group of order $m$.
\end{corollary}
\end{samepage}
\begin{proof}
The sum of all elements of a finite abelian group with a unique involution equals that involution by cancellation. The difference of $2$ permutation rows has sum zero, excluding a third row besides zero and one permutation. Taking zero and the identity always gives $2$ rows.

Suppose $m>3$ is odd. If $3\mid m$ and $9\nmid m$, apply the $5$-row theorem of Pan and collaborators \cite{panfive} to $A$. None of their exceptional or undecided cases has this odd order. Normalize the rows as above and apply Theorem~\ref{maps}. In all other cases each full prime power factor of $m$ is at least $5$. Take the product of the additive groups of the corresponding fields and use $5$ distinct multipliers in each field. Pair them in any fixed order, pairing the zeros together. Every difference is invertible on each factor. This argument allows us to choose the group, for instance $\mathbb Z_3^2$ at $m=9$.
\end{proof}

\subsection*{Filling a hole in a difference matrix}

The upper bound $2$ in the case of a unique involution concerns the variation of the phases. To see how to get past it, leave out the rows indexed by a subgroup $B$ of $A$ in the preceding construction. We arrange for the remaining rows to account for every Fourier sum with $y\notin B$, and to contribute zero for $y\in B$. We can then fill in the missing rows by using a smaller system.

\begin{samepage}
\begin{theorem}\label{holefill}
Let $B$ be a proper subgroup of $A$, of order $r>1$. Suppose there are $k$ rows $\alpha_s:A-B\to A$, with $\alpha_0=0$, such that every difference of distinct rows lists $A-B$ once. If $B\times\widehat B$ admits a Fourier system of size $k$, then $A\times\widehat A$ admits one of size $k$ with constant phases on the initial line.
\end{theorem}
\end{samepage}
\begin{proof}
Let $g_s$ be the smaller system of phases with $g_0=1$. Take
$$f_s(t,\chi)=\begin{cases}
\chi(\alpha_s(t))&t\notin B,\\
g_s(t,\chi|_B)&t\in B.
\end{cases}$$
In the relative Fourier sum at $(\gamma,y)$ the terms outside $B$ give one phase for $y\notin B$ and zero otherwise, as in Theorem~\ref{maps}. For $t\in B$ the functions in the second line only depend on the restriction of $\chi$ to $B$. The characters with a given restriction are obtained from any one extension by multiplying it by the characters of $A/B$. Their sum at $y\notin B$ is therefore zero. For $y\in B$ it gives a factor $m/r$, leaving precisely the normalized relative transform for the smaller system at $(\gamma|_B,y)$. Choose $t_0\notin B$ and replace $f_s(t,\chi)$ by $f_s(t+t_0,\chi)\overline{\chi(\alpha_s(t_0))}$. Translation and multiplication by characters preserve the required moduli and the new functions are one on the initial line.
\end{proof}

The array on $A-B$ is called a holey difference matrix, the hole being $B$. The construction allows arbitrary row phases on each outside line, apart from the normalization, and requires no distinguished line in the smaller problem. For the displayed form the inside system is also necessary, by the same computation. Thus $k\le r^2$ in this construction by Theorem~\ref{flat}. We give $2$ cases attaining this number.

\begin{samepage}
\begin{theorem}\label{holefour}
Let $A=\mathbb Z_2\oplus C$, where $C$ is nontrivial of odd order and every nonzero summand $(\mathbb Z/p^d\mathbb Z)^u$ in its decomposition as in Theorem~\ref{layers} has $p^u\ge5$. There is a system of size $4$ in the Fourier basis of $A\times\widehat A$ with constant phases on the initial line. The maximum with the variation of Theorem~\ref{cosettest} is $2$.
\end{theorem}
\end{samepage}
\begin{proof}
Use the first summand as $B$. Label $4$ rows by $s=(e,f)\in\mathbb F_2^2$. On each summand of $C$ identify the reduction modulo $p$ with the additive group of $K=\mathbb F_{p^u}$. Write $L:K^\times\to\mathbb F_2$ for the character in additive notation distinguishing squares from nonsquares. Choose distinct $a_s\in K^\times$ with
$$L(a_s)=f+e(1+L(-1)).$$
Both classes have size at least $2$. For $i=0,1$ let $D_{s,i}$ act on each summand by a lift of multiplication by $a_s,a_s^{-1}$ respectively. Each difference $D_{s,i}-D_{s',i}$ for $s\ne s'$ is invertible as in Corollary~\ref{additivelayers}.

For nonzero $x\in C$ use its first nonzero summand in a fixed ordering, divide its coordinates by the highest common power of $p$ in that summand and apply $L$ to the resulting nonzero reduction. Denote the answer by $l(x)$. Take the $4$ rows
$$ (i,x)\to (e l(x)+if,D_{s,i}x),\qquad i\in\mathbb F_2,\quad x\ne0.$$
Fix $2$ distinct rows $s=(e,f),s'=(e',f')$ and prescribe a nonzero second output difference $y$. For each $i$ there is one input $x_i$. In the first nonzero summand the leading reductions of $x_1,x_0$ differ by the factor
$$\frac{a_s-a_{s'}}{a_s^{-1}-a_{s'}^{-1}}=-a_sa_{s'}.$$
Thus the $2$ first output differences differ by
$$(e+e')\big(L(-1)+L(a_s)+L(a_{s'})\big)+f+f'=1.$$
Indeed for $e=e'$ we have $f\ne f'$, and otherwise the prescribed classes give the assertion. Subtracting the first row normalizes the array. Theorem~\ref{fouriermax} below supplies the smaller system on $\mathbb Z_2^2$. Apply Theorem~\ref{holefill} and Corollary~\ref{diffbound}.
\end{proof}

In particular this applies to every cyclic group of order $2n$ for $n>1$ prime to $6$. It gives $b_0(2n)\ge4$ also for all odd $n>1$ with $3\nmid n$ or $9\mid n$, by choosing the additive group of a field on each primary component of $C$.

For cyclic groups, established existence results for holey difference matrices give a uniform conclusion, including the orders with exactly one factor of $3$.

\begin{samepage}
\begin{corollary}\label{evenline}
For $A=\mathbb Z_m$ with $m\ge8$ even, the maximum in the Fourier basis with constant phases on the initial line is at least $4$. It is exactly $2$ if we also impose the variation of Theorem~\ref{cosettest}. In particular $b_0(m)\ge4$.
\end{corollary}
\end{samepage}
\begin{proof}
Write $m=2n$ and let $\alpha,\beta$ be the valuations of $n$ at $2$ and $3$. Use the theorem of Yin \cite{yinholes}, in the formulation of \cite{cheehole}. There is a cyclic holey difference matrix with $4$ rows and hole of order $w$, where we take $w=4$ for $(\alpha,\beta)=(1,0)$, $w=6$ for $(0,1)$ and $w=2$ otherwise. The hole is proper since $n\ge4$. Subtract the first row and apply Theorem~\ref{holefill}.

For $w=2$ the smaller system is supplied by Theorem~\ref{fouriermax}. For $w=6$ take tensor products of the $4$ functions for $2$ with $4$ of the $9$ functions for $3$, pairing the initial functions. At $w=4$ we need the square of the cyclic group of order $4$. For $a,b\in\{0,1\}$ take
$$D_{ab}=\begin{pmatrix}a&b\\ b&a+b\end{pmatrix},\qquad g_{ab}(x)=e^{2\pi i x^t D_{ab} x/8}.$$
These functions are well defined modulo $4$. Every difference of distinct matrices is invertible modulo $2$, hence modulo $4$. Therefore each relative function has zero correlation at every nonzero shift $h$, by summation of a constant times the character with frequency $(D_{ab}-D_{cd})h$. Fourier inversion gives the required flatness. Finally the cyclic group has exactly one involution, so Corollary~\ref{diffbound} applies.
\end{proof}

\begin{samepage}
\begin{theorem}\label{holelarge}
For every prime power $r$ and every sufficiently large prime power $q\equiv1$ modulo $r$, take $A=\mathbb F_r\oplus\mathbb F_q$ additively. There is a Fourier system of size $r^2$ with constant phases on the initial line. In particular $b_0(rq)\ge r^2$.
\end{theorem}
\end{samepage}
\begin{proof}
Let $L:\mathbb F_q^\times\to\mathbb Z_r$ be a surjective homomorphism and let $l:\mathbb F_q^\times\to\mathbb F_r$ be its composition with any bijection of the target sets. Fix an ordering of the $r^2$ rows $s=(e,f)\in\mathbb F_r^2$. For each $i\in\mathbb F_r$ choose distinct $a_{s,i}\in\mathbb F_q$ so that for $s<s'$,
$$L(a_{s,i}-a_{s',i})=\begin{cases}
0&f\ne f',\\
j(i)&f=f',
\end{cases}$$
where $j:\mathbb F_r\to\mathbb Z_r$ is a bijection. We justify this choice below. The rows are
$$(i,x)\to (e l(x)+if,a_{s,i}x),\qquad x\in\mathbb F_q^\times.$$
For a prescribed nonzero second difference $y$ put $x_i=y/(a_{s,i}-a_{s',i})$. If $f\ne f'$ then $l(x_i)$ is constant, so the first difference runs through $\mathbb F_r$ once. For $f=f'$ the values $l(x_i)$ run through the field once and $e\ne e'$. Normalize by subtraction as before. Apply Theorem~\ref{holefill} with $B=\mathbb F_r$ and Theorem~\ref{fouriermax} on its additive square.

For completeness any prescription of the indicated classes on a fixed number of ordered pairs $s<s'$ is possible for large $q$. For a class $D$ put $\rho=|D|/q=(q-1)/(rq)$. Every nontrivial additive character sum on $D$ has modulus at most $\sqrt q$. Indeed expand the indicator on the multiplicative characters of the quotient. The principal character contributes a sum of modulus $1$ and each other sum has modulus $\sqrt q$, as is seen by squaring the modulus and grouping by the ratio of the $2$ variables. For a candidate set $S$ the counts $|(a-D)\cap S|$ therefore have total squared deviation from $\rho|S|$, summed over $a$, at most $q|S|$ by Parseval. At most $4q/(\rho^2|S|)$ choices give less than $\rho|S|/2$. Choose the points in order, initially allowing the full field for each. At each step preserve at least the fraction $\rho/2$ of every later candidate set with its prescribed difference class. All sets have size at least $q/(4r)^{r^2}$ throughout, so only boundedly many choices are forbidden for fixed $r$. This proves existence.
\end{proof}

The comparison with $2$ in Theorem~\ref{holefour} uses the unique involution. Theorem~\ref{holelarge} exceeds the additive maximum $r$ but does not require an upper bound on nonlinear difference matrices.

\subsection*{Examples at mixed orders}

At $m=12$ we have just obtained $4$ bases by using the cyclic group. Let us change the group to $\mathbb Z_2\times\mathbb Z_6$. Write $6a+b$ for $(a,b)$, so that for instance $5+1$ in this notation means $(0,5)+(0,1)=(0,0)$. Here is an array over this group.
$$\left(\begin{array}{rrrrrrrrrrrr}
0&0&0&0&0&0&0&0&0&0&0&0\\
0&1&2&3&4&5&6&7&8&9&10&11\\
0&2&1&6&8&7&10&9&11&4&3&5\\
0&3&8&10&1&9&2&6&5&7&11&4\\
0&4&10&9&7&1&11&5&3&2&8&6\\
0&8&6&4&3&10&9&11&2&5&1&7
\end{array}\right)$$
Subtract any $2$ distinct rows. The difference lists all $12$ labels once. Each row $\alpha_s$ therefore gives a diagonal of eigenvalues $f_s(t,\chi)=\chi(\alpha_s(t))$. This gives $6$ commuting representatives in dimension $144$, with a common eigenvector of support $12$. A difference matrix with these parameters was already constructed by Hanani \cite{hanani}, see also \cite{sage}. The displayed example was found independently by Claude. The program \texttt{twelve.py} checks the $15$ differences and the relative Fourier sums.

The same procedure works at many other orders. We include the size $1+\lambda(m)$ from Section 4 in the comparison. It is the exact maximum for the affine construction with a normal subgroup.

\begin{samepage}
\begin{proposition}\label{mixedrows}
Suppose $A$ is an abelian group of order $m$ admitting a difference matrix with $k$ rows and index $1$. Then $b_0(m)\ge k$, with a flat common eigenbasis and constant phases on the initial line. In particular we have
$$\begin{array}{|c|rrrrrrrrr|}\hline
m&12&21&24&28&33&36&48&51&55\\ \hline
1+\lambda(m)&4&4&4&5&4&5&4&4&6\\
k&6&6&8&6&6&9&9&6&7\\ \hline
\end{array}$$
from the classical arrays, and the following further bounds
$$\begin{array}{|c|rrrrrrrr|}\hline
m&45&75&80&96&144&192&288&324\\ \hline
1+\lambda(m)&6&4&6&4&10&4&10&5\\
k&8&8&11&12&15&10&18&12\\ \hline
\end{array}$$
where $k$ includes the identity in dimension $m^2$.
\end{proposition}
\end{samepage}
\begin{proof}
Index the columns by $A$, subtract the first row from all rows and then subtract the entry of each row at zero from the whole row. The first operation preserves every difference and the second translates it. Thus the maps $\alpha_s$ given by the new rows satisfy
$$\alpha_0=0,\qquad \alpha_s(0)=0,\qquad
\{\alpha_s(t)-\alpha_r(t):t\in A\}=A\quad(s\ne r)$$
and Theorem~\ref{maps} applies. The vector preceding Proposition~\ref{lines} gives the required support.

For the first table and $m=75$ use the difference matrices of \cite{handbook,sage}, transposing the arrays with $m$ rows. Besides the example above, the groups are cyclic at $21,33,51,55$. At $24,28,36,48,75$ they are respectively
$$\mathbb Z_2^2\times\mathbb Z_6,\quad \mathbb Z_2^2\times\mathbb Z_7,\quad
\mathbb Z_6^2,\quad \mathbb Z_3\times\mathbb Z_2^4,\quad\mathbb Z_3\times\mathbb Z_5^2$$
and \texttt{handbook.py} gives the normalized arrays and checks the differences in all $9$ cases.

For the remaining $7$ orders use the difference matrices of Rosin \cite{rosin}. The groups at $45,80,96$ are $\mathbb Z_5\times\mathbb Z_3^2$, $\mathbb Z_5\times\mathbb Z_2^4$, $\mathbb Z_3\times\mathbb Z_2^5$. Those at $144,192,288,324$ are respectively
$$\mathbb Z_3^2\times\mathbb Z_2^4,\quad \mathbb Z_3\times\mathbb Z_2^6,\quad
\mathbb Z_3^2\times\mathbb Z_2^5,\quad \mathbb Z_2^2\times\mathbb Z_3^4$$
and the program \texttt{rosin.py} reconstructs the arrays and verifies all their row differences. Here we use the difference matrices themselves, since a count of mutually orthogonal Latin squares alone would not give the required maps.
\end{proof}

Taking products gives infinitely many more examples. For instance let $p\ge7$ be prime. In the array for $12$ replace $\alpha_s(t)$ by $(\alpha_s(t),sx)$ with $x\in\mathbb Z_p$ and $0\le s\le5$. Every row difference permutes the product group, so $b_0(12p)\ge6$ while $1+\lambda(12p)=4$.

\section{Varying the phases in a flat eigenbasis}

We now allow an arbitrary flat common eigenbasis $V$ in dimension $m^2$. Split its columns into $l$ nonempty parts and let $P_t$ be the orthogonal projection onto the span of part $t$. We assume $k\ge2$. For each $s\ne0$ separately we multiply the eigenvalues on part $t$ by $e^{iu l_t}$, with the $l_t$ distinct and real, retaining a system on an interval of positive length.

Fix $s\ne r$ with $s\ne0$. At position $(i,j)$ the varying relative product has entry
$$\sum_t e^{iu l_t}(U_r^*U_sP_t)_{ij}.$$
Its modulus stays equal to $1/m$. By the argument of Theorem~\ref{cosettest} exactly one summand is nonzero. Thus these matrices have disjoint supports, also when the order of the pair is reversed by taking adjoints. Conversely this property allows arbitrary independent phases on the parts.

Each entry of $U_r^*U_sP_t$ is a sum of $\operatorname{rank}(P_t)$ terms of modulus $1/m^2$, by expanding in the columns of $V$. To reach $1/m$ we need at least $m$ terms. Thus $l\le m$, and for $l=m$ we have equality in the triangle inequality at every nonzero entry.

Recall that a Latin square of side $m$ lists the $m$ symbols once in each row and column. $2$ such squares are orthogonal when superimposing them gives every ordered pair of symbols exactly once. We will obtain these squares directly from the supports.

\begin{samepage}
\begin{theorem}\label{partsquares}
Suppose $l=m$, $k>m/2$ and each $U_s$ acts as a scalar on the range of $P_0$. Then there is a common partition into $m$ blocks of size $m$ with flat local bases $e_{x,t}$, where $x$ indexes the blocks and $t$ the spectral parts. In these bases
$$U_s e_{x,t}\in\mathbb C e_{M_{t,s}(x),t},\qquad M_{0,s}=M_{t,0}=\mathrm{id}.$$
For fixed $t$ the permutations $M_{t,s}$ commute. For $s\ne0$ the $k-1$ tables $(M_{t,s}(x))_{t,x}$ are mutually orthogonal Latin squares. Conversely any such permutations yield a system with the stated variation and a common flat eigenbasis.
\end{theorem}
\end{samepage}
\begin{proof}
Each projection has rank $m$. For fixed $t$ write $w_i=\sqrt m P_t e_i$ for the normalized projections of the coordinate vectors. For $s\ne0$ each $|\langle w_i,U_s w_j\rangle|$ is zero or one. For each $j$ it is one exactly $m$ times. Indeed $\sum_i w_iw_i^*=mP_t$ and $U_sw_j$ is a unit vector in the range of $P_t$. Thus $U_s w_j$ lies on one of the finitely many lines of the $w_i$, and unitarity permutes these lines. Since every such line occurs as an image, any $2$ distinct lines are orthogonal. They occur $m$ times each and span the range of $P_t$. Their unit vectors are flat on the corresponding blocks of $m$ sites, by taking inner products with the coordinate vectors.

For now these partitions can depend on $t$. On the parts of the partition belonging to $t$, write $M_{t,s}$ for the induced permutations. They commute by hypothesis. For each $r\ne s$ the support of $U_r^*U_sP_t$ consists of the rectangles from each block $C$ to $M_{t,r}^{-1}M_{t,s}C$. At $t=0$ these are all block squares. Thus for $t\ne0$ the $k$ blocks $M_{t,s}C$ are distinct since a repetition would give overlapping diagonal entries. For $C\ne D$ the $2$ sets of $k$ images meet by $2k>m$, say $M_{t,s}C=M_{t,r}D$, with $s\ne r$. The rectangle from $C$ to $D$ must avoid the squares for $t=0$. No block for $t=0$ can meet $2$ different blocks for $t$. The partitions therefore agree.

For any $s\ne r$ and $x$, the values $M_{t,r}^{-1}M_{t,s}(x)$ as $t$ varies exhaust the blocks once. Taking $r=0$ gives the Latin property. For distinct nonzero $s,r$ solve $M_{t,r}(x)=a$, $M_{t,s}(x)=b$ by using commutation to obtain $M_{t,r}^{-1}M_{t,s}(a)=b$. This gives a unique $t$ and then a unique $x$, proving orthogonality.

Conversely choose arbitrary flat local bases and take the displayed action with phase one. The same argument in reverse gives one rectangle per ordered pair of blocks in every relative product, hence flatness and the stated variation. For $t\ne0$ the permutations generate a transitive abelian group, since the sets of $k$ images meet as above. Its action is regular and the character basis on these $m$ labels gives flat common eigenvectors on all $m^2$ sites. For $t=0$ take any flat basis in the local labels. This proves the converse.
\end{proof}

In particular the systems of Theorem~\ref{partsquares} give nets with $k+1$ directions by taking rows, columns and the level sets of the Latin squares. The plane test of Proposition~\ref{netbound} applies to these nets with deficiency $m-k$. At $k=m$ there is also a dual description. The $m-1$ squares $(M_{t,s}(x))_{s,x}$ for $t\ne0$ are obtained from abelian group tables by permuting rows, columns and symbols independently, since the $m$ permutations for a fixed $t$ form the full regular group. They are mutually orthogonal. Indeed a repeated ordered pair in the tables for $t,u$ at $(s,x),(r,y)$ would give
$$M_{t,r}^{-1}M_{t,s}(x)=y=M_{u,r}^{-1}M_{u,s}(x),$$
forcing $s=r$ and $x=y$. Conversely, given $m-1$ mutually orthogonal such relabeled tables, relabel the symbols of each to make the first row the identity permutation. Each row then acts by a translation in a labeling depending on the square, so the rows of one table commute. Adjoin the identity permutations for $t=0$. Orthogonality gives distinct images $M_{t,r}^{-1}M_{t,s}(x)$ for $t\ne0$ and $s\ne r$, all different from $x$ by the Latin property. The converse construction now applies.

The largest numbers of parts also give a plane obstruction without a distinguished scalar part or a prescribed common eigenvector.

\begin{samepage}
\begin{theorem}\label{partplane}
Suppose $l=m$ and $k\ge2$ in the variation above. Then $k\le m$. If $k\ge m-1$, all the partitions obtained from the $P_t$ agree and there exists a projective plane of order $m$.
\end{theorem}
\end{samepage}
\begin{proof}
The first paragraph of the proof of Theorem~\ref{partsquares} uses no scalar part. Denote by $C_t(i)$ the block of the $t$th partition containing site $i$. In a real space with coordinates $(t,C)$, one for each spectral part and each block of its partition, form
$$a_i=\sum_t e_{t,C_t(i)},\qquad b_i=a_i-\frac1m\mathbb I_{m^2},$$
where $\mathbb I_{m^2}$ is the vector of ones. Let $T_s$ permute coordinates by $M_{t,s}$ on each part. The support rectangles in that proof say exactly that
$$\langle T_s a_i,T_r a_j\rangle=1\qquad(s\ne r)$$
for every $i,j$. Indeed the scalar product counts the parts $t$ for which $M_{t,s}C_t(i)=M_{t,r}C_t(j)$, and the $(j,i)$ entry of $U_r^*U_s$ comes from exactly one part. Subtracting $1/m$ in each coordinate changes this scalar product from $1$ to $0$. Thus the $k$ images of the span of the $b_i$ are mutually orthogonal in the space of vectors with sum zero on each part, of dimension $m(m-1)$.

Let $d$ be the dimension of the span of all physical block indicators. By row and column rank the $a_i$ span a space of dimension $d$ containing $\mathbb I_{m^2}$ by summation. Hence
$$k(d-1)\le m(m-1),\qquad d\ge m.$$
This gives $k\le m$. When $d=m$ all partitions agree, since any one already spans the indicator space. For $k\ge m-1$ the only remaining case is $k=m-1$, $d=m+1$, with equality in the dimension count and $m\ge3$.

Take $2$ different partitions. Their indicator spaces meet in dimension $m-1$, the number of connected components of the bipartite graph joining intersecting blocks, since a common function is constant on each component. Each component has equally many blocks on both sides. Thus $m-2$ blocks coincide and the other $2$ on each side split the same $2m$ sites with all $4$ intersections nonempty. These are the only $2$ possible partitions in the family. Indeed every block indicator lies in the sum of the $2$ spaces. If it meets a common block it equals it by cardinality. On the remaining sites its $4$ values have the form $u_i+v_j$ for $i,j=1,2$. A binary table of this form depends only on a row or only on a column, since nonzero differences in both directions would give at least $3$ values. This proves the assertion.

Label the blocks of both partitions so that only the last $2$ differ. Let $D$ be the $m$ by $m$ matrix averaging the last $2$ coordinates and fixing the others. The span of the $a_i$ consists of a common vector in the range of $D$ repeated on all parts, plus independent multiples of the last coordinate difference repeated on the parts of each of the $2$ types. Indeed the $a_i$ lie in this space and it has dimension $m+1$. These $3$ summands are orthogonal. Hence the projection $Q$ onto the span of the $b_i$ has block
$$Q_{tu}=\frac1m\left(D-\frac{\mathbb I}{m}\right)$$
for any $2$ parts $t,u$ of different types. Equality in the dimension count makes $\sum_s T_s Q T_s^*$ the projection onto the space of vectors of sum zero on each part. Its $(t,u)$ block vanishes. Thus $m-1$ row and column permutations of $D$ must sum to $(m-1)\mathbb I/m$. The entries on the left are half integers, impossible for $m\ge3$.

With the common partition now established, the sets represented by $T_s a_i$ for fixed $s$ form a partition into $m$ blocks after repetitions are removed. These $k$ partitions are pairwise transverse, and the partition by $t$ gives one more direction. This gives an affine plane for $k=m$ and a net of deficiency one for $k=m-1$, which completes by the theorem of Bruck used in Proposition~\ref{netbound}. Adding the line at infinity proves the result.
\end{proof}

Consequently if $m>4$ admits no projective plane, a variation on $m$ parts forces $k\le m-2$. With a scalar part the bound improves to $k\le m-3$, since $k=m-2$ would give a net of deficiency $2$ by Theorem~\ref{partsquares} and $m>f(1)=4$ in Proposition~\ref{netbound}. These restrictions apply also to the difference matrices above through their Fourier systems.

\subsection*{The maximum in a Fourier basis}

We now drop the requirement of a minimal vector and retain the Fourier eigenbasis. The constructions below use the quadratic phases familiar from the finite field constructions of unbiased bases \cite{kr}. Keeping the same Fourier matrix on both sides of each diagonal phase matrix makes the representing unitaries commute.

\begin{samepage}
\begin{theorem}\label{fouriermax}
For every prime power $N$ there exists a system of size $N$ diagonal in the Fourier basis of the additive group of $\mathbb F_N$. Thus the bound in Theorem~\ref{flat} is sharp at these orders.
\end{theorem}
\end{samepage}

\begin{proof}
It suffices to find phases $f_s$ indexed by $s\in\mathbb F_N$, with $f_0=1$, such that the nonzero translation correlations of $\overline{f_s}f_r$ vanish for $s\ne r$. For odd characteristic take a nontrivial additive character $\psi$ and set $f_s(x)=\psi(sx^2)$. With $h=\overline{f_s}f_r$ we have
$$h(x+y)\overline{h(x)}=\psi((r-s)y^2)\psi(2(r-s)xy).$$
For $y\ne0$ this sums to zero over $x$.

In characteristic $2$ the factor $2$ in the preceding calculation kills the very character we need. We use $4$th roots of unity to retain the mixed term in the square. Suppose $N=2^n$. Fix a nonzero $\mathbb F_2$-linear functional $l:\mathbb F_N\to\mathbb F_2$ and an $\mathbb F_2$-basis. Let $A_s$ be the symmetric binary matrix of the form $(x,y)\to l(sxy)$. For $s\ne0$ this form is nondegenerate, since multiplication by $sy$ is onto for $y\ne0$. Let $B_s$ denote the integer matrix obtained by taking representatives $0,1$ of its entries. For a binary vector $x$ use the same representatives and set
$$f_s(x)=i^{x^tB_sx}.$$
Writing $x+y$ in binary changes the integer sum by twice an integer vector, so it leaves its quadratic expression unchanged modulo $4$. Thus
$$f_s(x+y)=f_s(x)f_s(y)(-1)^{l(sxy)}.$$
The relative function $h$ now satisfies $h(x+y)\overline{h(x)}=h(y)(-1)^{l((r-s)xy)}$. As above, summing over $x$ gives zero whenever $y\ne0$.
\end{proof}

Together with the additional basis $V$ these constructions give complete sets of mutually unbiased bases. The additional representative need not commute with the first $N$. The joint eigenspaces of the commuting part behave differently in the $2$ cases. In odd characteristic the list $(f_s(x))_s$ determines $x^2$ and hence determines $x$ up to sign. There is one simple joint eigenvalue and $(N-1)/2$ of multiplicity $2$. In characteristic $2$ the squared list is $((-1)^{l(sx^2)})_s$, which determines $x^2$ and hence $x$. All joint eigenspaces are lines. In particular a flat eigenbasis alone imposes no multiplicity requirement. The program \texttt{quadratic.py} checks both cases using exact correlation counts.

\section{Complete systems and their phases}

We return to the unrestricted problem. If all $N+1$ bases are present, knowing the diagonal of a matrix commuting with every representative determines the whole matrix. Indeed a matrix with zero diagonal then has zero diagonal in all $N+1$ bases. The argument with orthogonal projections in Section 1 shows that these diagonal entries already test every matrix direction. For any system write $\mathcal A$ for the algebra of matrices commuting with all its members. If the joint multiplicities are $d_1,\ldots,d_h$, this algebra is the direct sum of full matrix algebras of sizes $d_j$.

\begin{samepage}
\begin{lemma}\label{multiplicities}
For a system of size $k$ one has
$$\sum_j d_j^2\le N+(N+1-k)(N-1).$$
In a complete system the joint spectrum is simple and the restriction of $D$ to $\mathcal A$ is a linear isomorphism onto the diagonal matrices.
\end{lemma}
\end{samepage}

\begin{proof}
If $X\in\mathcal A$ satisfies $D(X)=0$, then it is traceless and $D(U_s^*XU_s)=0$ for every $s$. Thus it belongs to the orthogonal complement of the $k$ traceless diagonal spaces within the traceless matrices. This gives
$$\dim\ker(D|_{\mathcal A})\le N^2-1-k(N-1).$$
Adding the rank, at most $N$, proves the inequality. When $k=N+1$ the kernel is zero and $\sum_j d_j^2\le N=\sum_j d_j$. Thus every $d_j$ is one, proving both assertions.
\end{proof}

\begin{samepage}
\begin{theorem}\label{full}
For a complete system $(U_s)$ let $w_a$ be the columns of a common unitary eigenbasis $V$. Put $P_{ia}=|V_{ia}|^2$ and $U_sw_a=L_{sa}w_a$. Then
$$P^tP=\frac{I+\mathbb I}{N+1},\qquad L^*L=(N+1)I,$$
where $\mathbb I$ is the all-ones matrix. After multiplying the $U_s$ by suitable scalars one has
$$\sum_s U_s=0,\qquad \operatorname{Tr}(U_s^*U_t)=-1\quad(s\ne t).$$
We can leave $U_0$ unchanged.
\end{theorem}
\end{samepage}

\begin{proof}
In Proposition~\ref{orthogonality} take $X=w_aw_a^*$ and compare the $2$ sides on the vector $w_b$. Every term on the left gives $\sum_i P_{ia}P_{ib}$ in the quadratic form, and the right side gives $1+\delta_{ab}$. This proves the first formula.

To prove that $2$ columns of $L$ are orthogonal we will exhibit their scalar product as a factor in an off-diagonal entry which must vanish. Given any diagonal matrix $Y$ take $X\in\mathcal A$ with $D(X)=Y$, using the lemma. The same identity gives
$$\sum_s U_s Y U_s^*=X+\operatorname{Tr}(X)I\in\mathcal A.$$
In the common eigenbasis the right side is diagonal. For $a\ne b$ the entry on the left is
$$(V^*YV)_{ab}\sum_s L_{sa}\overline{L_{sb}}.$$
By the first formula there exists an $i$ with $P_{ia}P_{ib}>0$. Taking $Y=e_ie_i^*$ makes the first factor nonzero. This proves orthogonality of the columns of $L$.

The operator $LL^*/(N+1)$ is a rank $N$ projection with constant diagonal $N/(N+1)$. Its orthogonal complement is therefore spanned by a vector $c$ with all entries of modulus $1$, normalized by $c_0=1$. Appending $c$ gives a Hadamard matrix of order $N+1$. Multiply each $U_s$ by $\overline{c_s}$. In the resulting Hadamard matrix the last column consists of ones. Its orthogonality to each other column says that the sum of the unitaries is zero. Orthogonality of the rows gives the trace formula.
\end{proof}

In particular the absolute traces are fixed independently of the rephasing. The first formula also gives $PP^t=(I+\mathbb I)/(N+1)$, since $P$ is invertible and doubly stochastic. Any common eigenvector has $4$th moment $2/(N+1)$ when normalized. Its support therefore has size at least $(N+1)/2$. The computation in \texttt{tensor.py} includes the example of order $2$ and compares the $2$ Gram matrices after completion.

\subsection*{Recognizing commuting representatives from the lines}

Suppose the $N+1$ bases are given as lines. Choose one basis as coordinates and order the lines in each basis. Pick a unit vector on each line to form the columns of $B_s$, with $B_0=I$. We want to multiply the columns by phases so that the resulting matrices commute. A priori this means solving for $N^2$ phases, even when the orderings have been fixed.

The following sums allow us to do away with all these unknowns. Take column $i$ of each matrix and add the rank-one projections onto these $N+1$ columns. With $E_i=e_ie_i^*$ we obtain
$$S_i=\sum_{s=0}^N B_s E_i B_s^*.$$
These matrices depend only on the ordered lines. Their diagonal vectors are $\mathbb I_N+e_i$, where $\mathbb I_N$ denotes the vector of ones. Also $(B_s^*S_iB_s)_{xx}=1+\delta_{ix}$ for every $s$.

If the choices $U_s=B_sD_s$ work, we will see that $U_s$ commutes with every $S_i$. Thus $B_s^*S_iB_s=D_s S_iD_s^*$. At a fixed position $(x,y)$ we must have the same phase ratio $(D_s)_{xx}\overline{(D_s)_{yy}}$ for every $i$. Taking a scalar product over $i$ recovers this ratio without having to divide by a possibly zero entry.

\begin{samepage}
\begin{theorem}\label{recognition}
For each $s$ and $x\ne y$ form
$$c_s(x,y)=\sum_i (B_s^*S_iB_s)_{xy}\overline{(S_i)_{xy}},\qquad c_s(x,x)=1.$$
Commuting representatives in these orderings exist if and only if the following tests hold.
\begin{enumerate}
\item The $S_i$ commute.
\item For every $s,x,y$ the sums $c_s(x,y)$ have modulus $1$ and $c_s(x,y)c_s(y,z)=c_s(x,z)$ for all $z$.
\end{enumerate}
In that case the lifts with first member $I$ are unique up to separate scalars. They are given by $U_s=B_s\operatorname{diag}(c_s(x,1))_x$.
\end{theorem}
\end{samepage}
\begin{proof}
Suppose the lifts exist, with $U_s=B_s D_s$. The argument of Theorem~\ref{full} applied to $E_i$ shows that $S_i$ is diagonal in the common eigenbasis. More explicitly,
$$S_i=(N+1)V\operatorname{diag}(|V_{ia}|^2)_aV^*.$$
Consequently the sums commute. Conversely, whenever they commute, they span a maximal diagonal algebra in some basis $V$, since their physical diagonals are independent. We recover the same formula without assuming the lifts. Indeed $\operatorname{Tr}(S_iS_j)=(N+1)(1+\delta_{ij})$ by mutual unbiasedness. The difference $E_i-S_i/(N+1)$ is orthogonal to every $S_j$ by the diagonal formula, so $S_i/(N+1)$ is the projection of $E_i$ onto their span. Taking diagonal entries gives $PP^t=(I+\mathbb I)/(N+1)$ for $P_{ia}=|V_{ia}|^2$, and hence also the transposed identity.

For $x\ne y$ it follows that
$$\sum_i |(S_i)_{xy}|^2=(N+1)\sum_a |V_{xa}|^2|V_{ya}|^2=1,$$
using $P^tP$ and orthogonality of rows of $V$. The same proof in basis $B_s$ applies to the conjugated sums. When the lifts exist, $U_s^*S_iU_s=S_i$, so the $2$ unit vectors indexed by $i$ differ by the factor $(D_s)_{xx}\overline{(D_s)_{yy}}$, exactly $c_s(x,y)$. Conversely equality in Cauchy-Schwarz forces proportionality with precisely this factor under the second test. The multiplicative identity then gives the stated diagonal phases, which make each $U_s$ commute with all the $S_i$, including on the diagonal where the entries already agree. The commutant of their span is abelian. Uniqueness follows from the recovered phase ratios.
\end{proof}

Thus a given complete set, with no orderings specified, requires only finitely many tests of explicit scalar identities. The cancellation of the continuous choices is specific to completeness. In particular the conjugated sums give an arithmetic restriction as follows.

\begin{samepage}
\begin{corollary}\label{cyclolifts}
Suppose $N=p^r$ is odd, $a\ge1$, and in a common coordinate system each noninitial basis admits a lift with entries in $N^{-1/2}\mu_{p^a}$. If the bases admit commuting representatives, they admit them with entries in $N^{-1/2}\mu_{2p^a}$ for the noninitial representatives. For fixed orderings every solution has this property up to scalars.
\end{corollary}
\end{samepage}
\begin{proof}
Use these lifts in the test. All the $c_s(x,y)$ belong to the ring $\mathbb Z[w_{p^a},1/p]$, since factors of $1/\sqrt N$ occur in pairs. Each has absolute value one, and so do all its conjugates, since cyclotomic automorphisms commute with conjugation. At primes away from $p$ the number and its conjugate are integral and their product is one. The unique prime over $p$ is stable under conjugation, so its valuation also vanishes. Here one can use the usual total ramification of $p$ in the prime power cyclotomic field, obtained from the Eisenstein polynomial $\Phi_{p^a}(1+X)$. Thus our numbers are algebraic integers. They are roots of unity, since their positive powers have bounded degree and bounded conjugates, hence only finitely many possible monic minimal polynomials. The roots of unity in this field have orders dividing $2p^a$, by the degree formula for cyclotomic fields applied after adjoining such a root. The formula for $U_s$ proves the assertion.
\end{proof}

This includes the standard complete systems over odd finite fields. The test restricts possible commuting lifts even when no permutation of the lines has been chosen in advance. It does not require a classification of complete sets.

\section{Odd levels and squared eigenvalues}

Suppose we know that the diagonal entries of $W=U_s^*U_t$ for $s\ne t$ are proportional to $h$th roots of unity. By multiplying $W$ by a scalar we can normalize its trace to $-1$. Its diagonal is then $(-z_x/S)_x$ with $z_x^h=1$ and $S=\sum_x z_x$. Since $|W_{xx}|=1/\sqrt N$, we know $|S|^2=N$. We will use the sum of the squares of the diagonal entries to put a restriction on $N$. The eigenvalues of $W$ need not be roots of unity.

Let $h$ be odd and $K=\mathbb Q(w_h)$. We say that a prime $p$ is self-conjugate modulo $h$ if $p^j\equiv-1$ modulo the largest divisor of $h$ prime to $p$, for some $j\ge1$. This holds in particular for $h$ a power of $p$. For example at $h=5$ the prime $3$ works since $3^2\equiv-1$ modulo $5$. The role of the condition is to turn complex conjugation on the roots into a power map after reduction modulo $p$.

\begin{samepage}
\begin{theorem}\label{squarelists}
Let $N>1$ be odd and suppose that every prime dividing $N$ is self-conjugate modulo $h$. Suppose that in a complete commuting system each relative product $W$ of distinct members has all the entries $\sqrt N W_{xx}$ in a single scalar multiple of $\mu_h$, allowed to depend on $W$. Then $N$ is a square.
\end{theorem}
\end{samepage}

\begin{proof}
Normalize as in Theorem~\ref{full} and append the column of ones to $L$ to obtain a Hadamard matrix $H$ of order $n=N+1$. Write $W_{ij}=U_i^*U_j$. Form the Hermitian matrix $M$ with zero diagonal and
$$M_{ij}=\sum_x (W_{ij})_{xx}^2\qquad(i\ne j).$$
Let $R$ be the entrywise square of $H$. We have
$$\frac1n\overline R R^t=I+M\ge \frac1n\mathbb I,$$
where $\mathbb I$ is the all-ones matrix. Indeed the off-diagonal entry on the left is $(1+\operatorname{Tr}(W_{ij}^2))/n$. By $P^tP=(I+\mathbb I)/n$ this is $M_{ij}$, since $\operatorname{Tr}(W_{ij})=-1$. The inequality follows by retaining the last column alone.

For $i\ne j$ write $(W_{ij})_{xx}=-z_x/S$ with $z_x\in\mu_h$ and $S=\sum_x z_x$, using the trace normalization. Then $S\overline S=N$. We claim that
$$S=\varepsilon z\sqrt{\delta N},\qquad \varepsilon,\delta\in\{1,-1\},\quad z\in\mu_h,$$
with $\delta$ independent of the pair. In fact every prime ideal over a prime dividing $N$ is fixed by conjugation. To see this, write $h=p^a h'$ with $p\nmid h'$. At a prime over $p$ the reduction of the $p$-power part of a root of unity is one, and inversion on the $h'$-part is induced by the $p^j$th power map. Thus reduction of any element of $\mathbb Z[w_h]$ after conjugation is the $p^j$th power of its reduction. The claim about prime ideals follows. In the prime ideal factorization of $S\overline S=N$ the $2$ factors therefore have the same multiplicity at each prime, and no primes outside $N$ occur. Hence $S/\overline S$ is a unit, and all its conjugates have modulus $1$. It is a root of unity by the bounded polynomial argument of Corollary~\ref{cyclolifts}, so $S^2/N\in\mu_{2h}$. Since $h$ is odd every such element is $\delta z^2$ for some $z\in\mu_h$. Both choices of $\delta$ cannot occur since $i\notin K$.

Let $\tau$ be the automorphism squaring $h$th roots of unity. We obtain
$$M_{ij}=\frac{\tau(S)}{S^2}\in\left\{\frac{1}{\sqrt{\delta N}},-\frac{1}{\sqrt{\delta N}}\right\}.$$
In particular $\operatorname{Tr}(M^2)=n$. If $N$ is nonsquare there is a field automorphism of $K$ negating $\sqrt{\delta N}$. We must justify the positivity argument after this automorphism, since only the diagonal lists are known to have entries in $K$ after trace normalization.

For each $x$ let $B_x=((W_{ij})_{xx})_{ij}$ and $Q_a=(\overline{L_{ia}}L_{ja}/n)_{ij}$. Then $B_x=n\sum_a P_{xa}Q_a$ and the $Q_a$ are mutually orthogonal rank-one projections. The $2$ families have the same linear span by invertibility of $P$. A rational linear combination of the $B_x$ has simple spectrum for a suitable choice of coefficients. Indeed it suffices to avoid finitely many hyperplanes, since the columns of $P$ are distinct and nonzero, and the remaining eigenvalue is zero. If $B$ denotes this linear combination and $\lambda_a$ its eigenvalue on the range of $Q_a$, we can write $Q_a$ as the product of $(B-\lambda I)/(\lambda_a-\lambda)$ over all other eigenvalues $\lambda$, including zero. Hence the entries of $Q_a$ are algebraic. Extend the automorphism to the algebraic closure. The transformed matrices $B_x$ remain commuting Hermitian matrices since their entries lie in $K$ and conjugation commutes with the automorphism there. The transformed $Q_a$ are idempotents in their span, hence normal and therefore orthogonal projections. With $\circ$ denoting entrywise product we have
$$I+M-\frac1n\mathbb I=n\sum_a Q_a\circ Q_a.$$
This follows by separating the last column of $R$. The right side stays positive semidefinite under the automorphism, since each transformed summand is the compression of a tensor square to the equal-index coordinates. It follows that
$$I+M\ge\frac1n\mathbb I,\qquad I-M\ge\frac1n\mathbb I.$$
All eigenvalues of $M$ lie in $[-1,1]$, and the trace of $M^2$ forces every one to be $1$ or $-1$. Both eigenspaces are orthogonal to the vector of ones by the $2$ inequalities. This contradiction proves the result.
\end{proof}

In particular for $N=p^r$ with $p,r$ odd, no complete commuting system can have all its relative diagonal lists of $p$-power level up to scalars.

\subsection*{A parity obstruction for all odd levels}

Using all entries gives a stronger obstruction. Here we must distinguish $3$ squares of a matrix $W$. We have the ordinary product $W^2$, the entrywise square $W\circ W$ and the matrix obtained by applying the field automorphism $w_h\to w_h^2$ to each entry. The first is easy to compute in a common eigenbasis. The second occurs in the scalar products of tensor squares of the columns. For an odd level the last $2$ are proportional on each transition and agree after reduction in characteristic $2$.

We recall the convention for reduction. Choose a prime ideal over $2$ in the ring of integers of the number field. We can reduce fractions whose denominator lies outside that ideal. These are the elements integral at the chosen prime. Reduction then means taking the images in the residue field, where $1+1=0$. The lemma below is useful precisely because division by $2$ itself is not allowed in this field.

\begin{samepage}
\begin{lemma}\label{paritygram}
In a complete commuting system of odd dimension $N>1$, let $X,Y$ be diagonal in the common eigenbasis and have entries in a number field. At a fixed prime above $2$, assume that
$$\frac{X^2}{2},\qquad \frac{Y^2}{2},\qquad \frac{\operatorname{Tr}X}{2},\qquad \frac{\operatorname{Tr}Y}{2}$$
are integral, and that $X,Y$ themselves are integral there. Then $\operatorname{Tr}(XY/2)$ is integral there and has zero reduction.
\end{lemma}
\end{samepage}

\begin{proof}
Put $n=N+1$, $A=X^2/2$ and $B=Y^2/2$. The reduction of $X$ has square zero, so its second elementary symmetric coefficient $e_2(X)$ vanishes in the residue field. Thus
$$\operatorname{Tr}A=\frac{(\operatorname{Tr}X)^2}{2}-e_2(X)\equiv0,$$
and likewise for $B$. Applying the identity $P^tP=(I+\mathbb I)/n$ of Theorem~\ref{full} to the $2$ eigenvalue lists gives
$$\operatorname{Tr}(AB)=n\sum_i A_{ii}B_{ii}-\operatorname{Tr}A\operatorname{Tr}B\equiv0.$$
As $X,Y$ commute, $Z=XY/2$ satisfies $Z^2=AB$. Its entries need not be integral, but its eigenvalues are integral at any extended prime since their squares are roots of the monic characteristic polynomial of $AB$. Summing these eigenvalues and reducing in characteristic $2$ gives
$$(\operatorname{Tr}Z)^2\equiv\operatorname{Tr}(Z^2)\equiv0,$$
as claimed.
\end{proof}

For example, consider the trace normalization of Theorem~\ref{full}, with $N\equiv1$ modulo $4$. Suppose the $U_s$ and $U_s^*$ have entries in a number field and are integral at one fixed prime above $2$. If $v,w\in\mathbb Z^n$ belong to the kernel of $R^t$ from Theorem~\ref{squarelists}, then $v^tw$ is even. Indeed the last column of $R$ shows that both vectors sum to zero. The other columns give
$$\sum_s v_s U_s^2=\sum_s w_s(U_s^*)^2=0$$
by diagonalization and conjugation. Thus $X=\sum_s v_s U_s$ and $Y=\sum_s w_sU_s^*$ satisfy the hypotheses of the lemma. The cross terms occur twice, both $v_s^2-v_s$ and $w_s^2-w_s$ are even, and the traces are $nv_0,nw_0$. The conclusion follows from $\operatorname{Tr}(XY/2)=(n/2)v^tw$ since $n/2$ is odd.

We will need the same idea for vectors with coefficients in a cyclotomic field. This calls for $2$ changes. We work with $2$ different kernels, and we take square roots of the coefficients after reduction modulo $2$.

\begin{samepage}
\begin{theorem}\label{fulllevel}
Let $N>1$ and $h\ge1$ be odd integers. There is no complete commuting system in dimension $N$ for which, for every pair of distinct members $U_s,U_t$, all entries of $\sqrt N U_s^*U_t$ lie in a single scalar multiple of $\mu_h$. The scalar can depend on the pair.
\end{theorem}
\end{samepage}

\begin{proof}
Normalize the traces by Theorem~\ref{full}. Write $W_{st}=U_s^*U_t$, put $n=N+1$, and use $M,R$ from the proof of Theorem~\ref{squarelists}. In particular $M$ has zero diagonal and
$$B=I+M=\frac1n\overline R R^t\ge\frac1n\mathbb I.$$
For $s\ne t$ write $W_{st}=-Z/S$ where $Z$ is a matrix of $h$th roots of unity and $S=\operatorname{Tr}Z$. This is possible since $\operatorname{Tr}W_{st}=-1$, and $S\overline S=N$. Let $\tau$ be the automorphism of $K=\mathbb Q(w_h)$ squaring the $h$th roots. For the entrywise squares $T_{st}=W_{st}\circ W_{st}$ we have
$$M_{st}=\sum_x (W_{st})_{xx}^2=\frac{\tau(S)}{S^2},\qquad
|M_{st}|^2=\frac1N,\qquad T_{st}=-M_{st}\tau(W_{st})$$
when $s\ne t$, while $T_{ss}=I$.

Write $u_{kx}=U_k e_x$ and $P_{kx}=u_{kx}u_{kx}^*$. The $(s,t)$ block of the Gram matrix of the vectors $u_{kx}\otimes u_{kx}$ is exactly $T_{st}$. We claim that half this Gram matrix is a projection for any complete set of unbiased bases. In other words $T^2=2T$. Proposition~\ref{orthogonality} gives
$$\sum_{k,x} P_{kx}\operatorname{Tr}(P_{kx}D)=D+\operatorname{Tr}(D)I.$$
Take $D=u_{ty}u_{sz}^*$ and multiply on the left by $u_{sz}^*$ and on the right by $u_{ty}$. The left hand side becomes the $(z,y)$ entry of $\sum_k T_{sk}T_{kt}$ and the right hand side is twice the corresponding entry of $T_{st}$. For $s\ne t$ the terms with $k=s,t$ already give the right hand side. All other terms are $M_{sk}M_{kt}\tau(W_{st})$. Canceling the common invertible matrix gives $(M^2)_{st}=0$. On the diagonal the squared moduli sum to $1$ by Hermitian symmetry. Thus
$$M^2=I,\qquad B^2=2B.$$
In particular $B/2$ is a projection. The inequality for $B$ shows that its kernel is orthogonal to the vector of ones. Hence every row and column of $B$ sums to $2$.

We now have a matrix $B$ with eigenvalues $0,2$ and trace $n$, hence of rank $n/2$. We will show that reduction modulo $2$ gives the all-ones matrix of rank $1$. A drop of rank under reduction is possible. The point of the remaining argument is that the $2$ eigenspaces have too large a common image for this to happen here.

Work in the local ring $\mathcal O$ of $\mathbb Z[w_h]$ at a prime above $2$. Its maximal ideal is $2\mathcal O$. Indeed $X^h-1$ is squarefree in characteristic $2$, so reduction of the cyclotomic polynomial gives distinct irreducible factors and localization selects one residue field. The automorphism $\tau$ reduces to squaring on $\mathbb Z[w_h]$, so it preserves the chosen prime and the same rule holds on $\mathcal O$. Since $S\overline S=N$ is odd, $S$ is a unit there. In particular every $W_{st}$ is integral there, including $U_t=W_{0t}$ and $U_s^*=W_{s0}$.

We have $B\equiv\mathbb I$ modulo $2$ by the formula for $M_{st}$. Write $B=\mathbb I+2C$ with $C$ integral locally. All row and column sums of $C$ are $1-n/2$. Substituting in $B^2=2B$ gives
$$4(C^2-C)=(n-2)\mathbb I.$$
This excludes $4\mid n$, since then $(n-2)/2$ would be a unit in $\mathcal O$.

It remains to treat $n/2$ odd. Take $v,w\in\mathcal O^n$ satisfying $Bv=0$ and $B^tw=0$. Both vectors sum to zero. The $2$ Gram factorizations $nB=\overline R R^t$ and $nB^t=RR^*$ give $R^tv=0$ and $R^*w=0$ over $\mathbb C$. Reading the first $N$ columns of $R$ in the common eigenbasis yields
$$\sum_s v_s U_s^2=0,\qquad \sum_s w_s(U_s^*)^2=0.$$
Here it is important to use the transpose in the second kernel, since complex conjugation can move the chosen prime.

Put $\alpha=\tau^{-1}(v)$, $\beta=\tau^{-1}(w)$ and
$$X=\sum_s\alpha_s U_s,\qquad Y=\sum_s\beta_s U_s^*.$$
Since $\alpha_s^2\equiv v_s$ and $\beta_s^2\equiv w_s$ modulo $2$, both $X^2$ and $Y^2$ have entries divisible by $2$. Indeed the cross terms occur twice by commutativity and the remaining sums vanish after reduction by the $2$ equations above. The traces are $n\alpha_0,n\beta_0$, since $\alpha,\beta$ have zero sum. Lemma~\ref{paritygram} now gives
$$0\equiv\operatorname{Tr}\left(\frac{XY}2\right)=\frac n2\sum_s\alpha_s\beta_s=\frac n2\tau^{-1}(v^tw).$$
Thus $v^tw\equiv0$ in the residue field.

We now compare the reductions of the $2$ eigenspaces. Keep only the vectors with coordinates in $\mathcal O$, giving the lattices $K_\pm=\ker(M\mp I)\cap\mathcal O^n$ and the analogous lattices for $M^t$. Each has rank $n/2$ because $M^2=I$ and $\operatorname{Tr}M=0$. Each retains this dimension after reduction. Indeed the kernel of reduction on a lattice is exactly twice that lattice, by dividing the kernel equation by $2$, and submodules of a finite free module over the discrete valuation ring $\mathcal O$ are free.

If $Mv=v$ and $M^t w=-w$ then $v^tw=(Mv)^tw=-v^tw$. Thus the plus lattice of $M$ annihilates the minus lattice of $M^t$ under the bilinear pairing. After reduction it is still the full annihilator by dimension. The congruence just proved therefore puts the reduction of $K_-$ inside that of $K_+$. But if $v_+\in K_+$ and $v_-\in K_-$ have the same reduction, then
$$v_+=B\left(\frac{v_++v_-}{2}\right).$$
The vector in parentheses is integral locally. As $B$ reduces to $\mathbb I$, the $2$ images intersect in dimension at most one. But the inclusion just obtained makes the intersection have dimension $n/2>1$, a contradiction.
\end{proof}

Theorem~\ref{squarelists} uses only the diagonals and assumes self-conjugacy. Theorem~\ref{fulllevel} uses every entry and works for any odd level. It applies to the actual commuting representatives. If we are given just the lines of the bases, the column phases producing commutation could change the levels. We next address this issue at prime powers.

\subsection*{The diagonals at different initial bases}

There is a second test using $2$ labels at a time. Its use here is that the same phases must work at all initial bases. Put $W_{st}=U_s^*U_t$.

\begin{samepage}
\begin{proposition}\label{diagframe}
For any fixed $s$ the matrix
$$F_s=\big((W_{st})_{xx}\big)_{x,t\ne s},$$
where only the column index omits $s$, is a flat unitary. In the trace normalization of Theorem~\ref{full} its row and column sums equal $-1$. For any lifts $B_s$ as in Theorem~\ref{recognition} and any distinct $x,y$, form the Hermitian matrix of size $N+1$ with
$$C_{ss}=0,\qquad C_{st}=N(B_s^*B_t)_{xx}\overline{(B_s^*B_t)_{yy}}\quad(s\ne t).$$
If commuting representatives exist, its kernel contains a vector with all coordinates of modulus $1$. If all the off-diagonal entries belong to $\mu_{p^a}$ for some prime $p$ dividing $N$, this kernel has dimension $1$.
\end{proposition}
\end{samepage}
\begin{proof}
The diagonal vector of $W_{st}$ is $P$ applied to its eigenvalue list. Hence for $t,u\ne s$ the corresponding scalar product is
$$\frac{\operatorname{Tr}(W_{tu})+\overline{\operatorname{Tr}(W_{st})}\operatorname{Tr}(W_{su})}{N+1}=\delta_{tu}.$$
This uses Theorem~\ref{full}, which also gives both sums. Rephasing preserves unitarity. Writing $U_t=B_tD_t$, row orthogonality for every $s$ says that $C$ kills the vector with coordinates $(D_t)_{xx}\overline{(D_t)_{yy}}$. In the last case reduction modulo $1-w_{p^a}$ gives $\mathbb I-I$. Its kernel over $\mathbb F_p$ consists exactly of the constants, so a minor of size $N$ is nonzero already after reduction.
\end{proof}

Changing the phases of the lifts only conjugates $C$ by a diagonal unitary. The singularity test needs neither a finite alphabet nor a group of labels. We do not assert that the pair tests alone suffice.

A few missing transitions can be recovered even before asking for commutation.

\begin{samepage}
\begin{lemma}\label{forests}
Let $N=p^r$ with $p$ an odd prime. Suppose a complete unbiased set has a lift at level $p^a$ for each noninitial basis, $B_0=I$. Join $2$ noninitial indices when the entries of their normalized transition do not belong to one scalar multiple of $\mu_{p^a}$. If this graph is a forest, it has no edges.
\end{lemma}
\end{samepage}
\begin{proof}
Write $W_{st}=B_s^*B_t$ for this proof. Choose $G\in\mathbb Q(w_{p^a})$ of squared modulus $N$, for example the $r$th power of the quadratic Gauss sum at $p$. Its modulus follows by the difference and sum substitution. Every entry of $G W_{st}$ for $s\ne t$ both noninitial is a signed $p^a$th root, by the integrality argument of Corollary~\ref{cyclolifts}. Here $W_{st}$ has denominator $N$ and the numerator and $G$ are cyclotomic integers. Consequently the good noninitial transitions satisfy
$$T_{st}=c_{st}\tau(W_{st})$$
for a scalar $c_{st}$, with $T$ as in Theorem~\ref{fulllevel}. Conversely, such proportionality forces the signs to be constant since the entries of $T_{st}$ are squares while $\tau$ fixes signs.

Suppose there is a leaf $t$ with unique neighbor $j$. Use the identity $\sum_{k\ne0,t}T_{0k}T_{kt}=0$ from the proof of Theorem~\ref{fulllevel}, valid without commutation. Extend $\tau$ to a field containing $\sqrt N$. Each $T_{0k}$ is a nonzero scalar times $\tau(W_{0k})$ by the initial levels. For $k\ne j$ the products in the sum are scalar multiples of $\tau(W_{0t})$. Thus so is $T_{0j}T_{jt}$. Invertibility of $T_{0j}$ gives the forbidden proportionality for $T_{jt}$. A nonempty forest has a leaf, proving the result.
\end{proof}

In fact the number of vertices touched by exceptions must be large. The following estimate uses only completeness and the level assumptions on a prime power system of bases, without commutation.

\begin{samepage}
\begin{proposition}\label{exceptiondegree}
Consider the graph of Lemma~\ref{forests}. If it has at least one edge, let $b$ count its nonisolated vertices and $d$ be the degree of any one of them. In this case
$$N+1-b\le(d-1)(b-2),\qquad b\ge\frac{3+\sqrt{4N-3}}2.$$
If $N=p$, the graph has no edges.
\end{proposition}
\end{samepage}
\begin{proof}
Write $g=N+1-b$ and use the same notation as in the lemma, counting the initial vertex among the isolated ones. Form the Hermitian block matrix with zero diagonal blocks and remaining blocks
$$D_{st}=\sqrt N\,\tau(B_s) T_{st}\tau(B_t)^*.$$
We may use the cyclotomic field generated by the $p^a$th roots and $\sqrt N$, contained in a cyclotomic extension by the quadratic Gauss sum formula. Equivalently, extend $\tau$ to $\sqrt N$ by either compatible real image. It commutes with conjugation. Thus the transformed lifts are unitary. Since the block matrix $T$ satisfies $T^2=2T$, we have $D^2=NI$. Each off-diagonal block has squared Hilbert-Schmidt norm $N$, since $T_{st}$ has entries of modulus $1/N$. By the proportionality test of the lemma it is scalar exactly on a good pair, with scalar of modulus $1$.

Fix a vertex $t$ of degree $d>0$. For each isolated $i$ use $(D^2)_{it}=0$ modulo scalar matrices. Only the $d$ neighbors $j$ of $t$ contribute, each with the scalar coefficient of $D_{ij}$ multiplying the class of $D_{jt}$. These classes are nonzero. Thus the $g$ by $d$ matrix of scalar coefficients has dependent columns, as seen by applying a linear functional nonzero on one class. Its column Gram matrix has diagonal $g$. A scalar product of distinct columns has modulus at most $b-2$, by taking the normalized trace of the corresponding off-diagonal block of $D^2$. Indeed only $b-2$ other terms remain, each bounded by one by Cauchy-Schwarz. Applying the singular Gram matrix to a kernel vector at a coordinate of largest modulus gives the first bound. Since $d\le b-1$, this gives $N+1-b\le(b-2)^2$.

Solving this quadratic inequality gives the second bound. In particular at $N=m^2$ we have $b\ge m+2$.

Finally take $N=p$. For noninitial $s,t$ write $A_s=\sqrt p B_s$ and $C=G W_{st}$ as in the lemma. Both
$$A_s C=G A_t,\qquad C A_t^*=G A_s^*$$
reduce to zero modulo $1-w_{p^a}$ on the right, by total ramification and $G\overline G=p$. Both $A_s$ and $A_t^*$ reduce to all ones. Thus every row and column of the sign array obtained by reducing $C$ sums to zero modulo $p$. A list of $p$ signs with this property is constant. All signs coincide, so there is no exceptional pair.
\end{proof}

\begin{samepage}
\begin{theorem}\label{allsigns}
Let $N=p^r$ for an odd prime $p$. Suppose a complete set has initial lifts at level $p^a$. It admits no commuting representatives in any orderings or phases if the exception graph of Lemma~\ref{forests} is acyclic or touches fewer than $(3+\sqrt{4N-3})/2$ vertices. In prime dimension the initial level hypothesis alone suffices.
\end{theorem}
\end{samepage}
\begin{proof}
By Lemma~\ref{forests} and Proposition~\ref{exceptiondegree} all transitions have level $p^a$ up to scalars. The condition is unchanged by column orderings. Taking the prescribed initial basis as coordinates is legitimate, since left multiplication by the adjoint of one representative preserves commutation. A residual common monomial on the left can be removed by simultaneous conjugation, which only changes column phases and orderings on the right.

By Corollary~\ref{cyclolifts} we may take the column phases in $\mu_{2p^a}$. For fixed $x\ne y$ denote the vector in Proposition~\ref{diagframe} by $v$. Every off-diagonal entry of $C$ reduces to one modulo $1-w_{p^a}$. Thus $v$ reduces to a constant, necessarily one because $v_0=1$. Since $p$ is odd the negative of a $p^a$th root reduces to $-1$, so $v_t$ belongs to $\mu_{p^a}$ for every $t$. Holding $y$ fixed proves that the column phases belong to $\mu_{p^a}$ up to scalars. All relative products retain the assumed levels. Theorem~\ref{fulllevel} now gives a contradiction.
\end{proof}

Consequently any example with initial lifts at this level must have a cycle of exceptional transitions. For odd $r$ we can also work with fewer than $p$ exceptions among diagonal ratios in each fixed pair of labels, without assuming a forest.

\begin{samepage}
\begin{corollary}\label{fewexceptions}
Let $N=p^r$ with $p,r$ odd, $p$ prime, under the initial level hypothesis of Corollary~\ref{cyclolifts}. Suppose for every $x\ne y$ there are fewer than $p$ unordered pairs $\{s,t\}$ with $C_{st}\notin\mu_{p^a}$ in Proposition~\ref{diagframe}. Then the prescribed orderings admit no commuting representatives.
\end{corollary}
\end{samepage}
\begin{proof}
Each $C_{st}$ for $s\ne t$ belongs to $\mu_{2p^a}$ by the same integrality argument. For fixed labels form the graph of exceptional pairs. Reduction at $1-w_{p^a}$ gives $-1$ on these edges and $1$ on all other pairs. The initial vertex is isolated. Let $e_t=\pm1$ be the reduction of the phase vector $v$ as above. The initial row gives $\sum e_t=1$ in $\mathbb F_p$, so the number of negative vertices is divisible by $p$. At each vertex $s$ the kernel equation reads
$$\sum_{t\sim s} e_t=\frac{1-e_s}2\quad\hbox{in }\mathbb F_p.$$
If every negative vertex has a positive neighbor and some vertex is negative, at least $p$ edges are needed. Otherwise a negative vertex without a positive neighbor needs at least $p-1$ negative neighbors. This uses the whole edge allowance, leaving negative neighbors of degree $1$ adjacent only to a negative vertex, which violates their equations. Hence all signs are positive, and every degree is divisible by $p$. The graph is empty. Thus all relative diagonal lists of the commuting lifts have $p$-power level up to scalars. Theorem~\ref{squarelists} applies.
\end{proof}

\section{Quadratic Fourier bases}

Let $p$ be an odd prime. A quadratic Fourier basis over $\mathbb F_p^r$ is the column basis of the normalized Fourier matrix multiplied on the left by a diagonal matrix with entries $w_p^{Q(x)}$, where $Q$ is a polynomial of degree at most $2$. We start with the consequence of the preceding section for these bases.

\begin{samepage}
\begin{corollary}\label{spreads}
For every odd prime $p$ and every $r\ge1$, no complete set consisting of the coordinate basis and quadratic Fourier bases over $\mathbb F_p^r$ admits commuting representatives. This includes the usual symmetric matrix description of the sets from symplectic spreads \cite{spread} and the standard sets over $\mathbb F_{p^r}$.
\end{corollary}
\end{samepage}
\begin{proof}
Write the quadratic parts as $x^t A_a x$ with $A_a$ symmetric. The linear part merely shifts a Fourier column label, and the constant part multiplies the matrix by a scalar. Up to normalization the change of basis entries are the sums
$$\sum_{x\in\mathbb F_p^r} w_p^{x^t D x+\langle x,z\rangle},\qquad D=A_a-A_b,$$
where $z$ runs over all differences of column labels. If $Du=0$ for some nonzero $u$, choose $z$ with $\langle u,z\rangle\ne0$. Translation by $u$ multiplies the sum by a nontrivial phase, making it zero. Thus $D$ is invertible. Completing the square by translating by $\frac12 D^{-1}z$ leaves the sum at $z=0$ times $w_p^{-z^tD^{-1}z/4}$. All entries therefore have a common factor times a $p$th root, and Theorem~\ref{allsigns} applies.
\end{proof}

For the standard set put $q=p^r$ and $\psi(x)=w_p^{\operatorname{Tr}_{\mathbb F_q/\mathbb F_p}(x)}$. The bases are the coordinate basis, indexed by $\infty$, and
$$q^{-1/2}(\psi(ax^2+xy))_{x,y\in\mathbb F_q},\qquad a\in\mathbb F_q.$$
Square completion gives no exceptional transitions. We can take any basis as initial by the reduction in Theorem~\ref{allsigns}. With a finite basis $b$ initial, after removing the common row factors and relabeling the coordinates by its natural column labels, the new quadratic coefficients are $-1/(4(a-b))$ for finite $a\ne b$ and zero for the old coordinate basis. The new linear labels are nonzero multiples of the original labels.

\subsection*{Column signs}

To handle subsets in dimension $p^2$ we need to see what the column signs do under commutation. The product $U_aU_b^*$ sums over columns, so the signs are inside the sum. In $U_b^*U_a$ we sum over rows and the signs come outside. Comparing the $2$ expressions bounds the degree of the sign functions. Suppose in coordinates on $\mathbb F_p^r$ $2$ commuting members have the form
$$\sqrt q U_a(x,j)=s_a(j)\chi(A_a(x)+\langle x,\pi_a(j)\rangle+f_a(j)),$$
and similarly for $b$, where the $s$ are signs, the $\pi$ are permutations and $\chi$ is the standard additive character of $\mathbb F_p$. Suppose the Fourier sums of $A_a-A_b$ have the form $G\chi(K(z))$ with $G$ of squared modulus $q$ in $\mathbb Z[w_p]$. In $qU_aU_b^*=qU_b^*U_a$ remove the outer phase $\chi(A_a(x)-A_b(y))$. The left side is a sum of characters in $x,y$ with integral cyclotomic coefficients. The right side is $G s_b(x)s_a(y)$ times a $p$th root. The valuation of $G$ at $1-w_p$ is $d=r(p-1)/2$.

Use $\mathbb F_p$-coordinates on $x,y$. In the binomial polynomial basis on these $2r$ coordinates the coefficient of multi-index $\alpha$ on the left has valuation at least $|\alpha|$. Indeed a character factor in one coordinate $t\in\{0,\ldots,p-1\}$ expands as
$$w_p^{ct}=\sum_{j=0}^{p-1}\binom tj(w_p^c-1)^j.$$
All the coefficients also have valuation at least $d$, since the values do and the binomial evaluation matrix is unit triangular in each coordinate. Dividing by $G$ and reducing modulo $1-w_p$ gives a polynomial of total degree at most $d$ for $s_b(x)s_a(y)$ over $\mathbb F_p$. Here and below each variable has degree at most $p-1$, so the representing polynomial is unique.

Any nonconstant sign function on $\mathbb F_p^r$ has degree at least $p-1$. Restrict it to a line on which it is nonconstant. Its sum on the line is nonzero modulo $p$, whereas every polynomial of degree below $p-1$ has zero sum. Since $x,y$ are separate variables the degrees of the $2$ signs add. For $r\le3$ we have $d<2(p-1)$, so at most one of the finite signs can be nonconstant.

\subsection*{A plane forced by a negative Fourier transform}

We next look at a Fourier transform all of whose values are $-p$ times a $p$th root. The minus sign has a simple effect. Among the $p^2$ summands at a given frequency, one phase occurs just once, whereas every other phase occurs $p+1$ times. We will follow the exceptional summand as the frequency varies. Write $\chi(t)=w_p^t$, with $p$ an odd prime, and use ordinary linear duality over $\mathbb F_p$.

\begin{samepage}
\begin{lemma}\label{negplane}
Let $E$ consist of $p^2$ points of a vector space $X$ of dimension $n$. Suppose $f:E\to\mathbb F_p$ satisfies
$$\sum_{e\in E}\chi(f(e)+x(e))=-p\chi(g(x))\qquad(x\in X^*)$$
for some $g:X^*\to\mathbb F_p$. Then $E$ is an affine plane and $f$ on that plane is a quadratic polynomial with nonsingular quadratic part.
\end{lemma}
\end{samepage}
\begin{proof}
For each $x$ exactly one point has $f(e)+x(e)=g(x)$, and every other value occurs $p+1$ times, by the following count. Move $p\chi(g(x))$ to the left of the formula. In this vanishing sum of $p^2+p$ roots each phase occurs equally often, by the minimal polynomial of $w_p$. Removing the $p$ added terms gives the count. Fix $e$ and let $S_e$ consist of the $x$ for which this equality holds. By inversion,
$$\sum_x\chi(g(x)-x(e)-f(e))=-p^{n-1},$$
so $|S_e|=p^{n-2}$. For $x\in S_e$ and $l\ne0$ in the dual, put $H=\{z:l(z-e)=0\}$. Summing the original identity along $x+\mathbb F_p l$ gives
$$\sum_t\chi(g(x+tl)-(x+tl)(e)-f(e))+
\sum_{z\in E\cap H}\chi(f(z)-f(e)+x(z-e))=0.$$
The second sum has exactly one exponent zero. Comparing multiplicities gives
$$|S_e\cap(x+\mathbb F_p l)|=\frac{|E\cap H|}p.$$
Indeed the common multiplicity is $1+|E\cap H|/p$, of which one zero comes from the second sum. All occupied parallel lines in $S_e$ therefore have the same size. This size divides $p^{n-2}$ and is between one and $p$, so it is one or $p$. Every hyperplane meeting $E$ contains either $p$ or $p^2$ points of $E$. Thus each linear form nonconstant on $E$ is balanced on it. Fourier inversion in the affine span makes $E$ the entire span.

To examine an affine line on the plane, choose $e$ on that line and $l$ so that $E\cap H$ is precisely the line. The same sum identity, now with unrestricted $x$, gives $2$ sums of $p$ roots whose sum is zero. Each exponent occurs twice in total. Thus on every affine line each linear tilt of $f$ takes any given value at most twice.

We recall the slope argument for ovals, cf. \cite{oval}. For the restriction $h$ to a line, the slopes $m_{ab}=(h(b)-h(a))/(b-a)$ at $a$ are distinct and omit a single $D_a$. The product of $(m_{ac}-m_{ab})/(m_{bc}-m_{ab})$ over $c\ne a,b$ is $-1$, since each factor is $(c-b)/(c-a)$. Taking the products instead over the slopes gives $(D_b-m_{ab})/(D_a-m_{ab})$. Thus $2m_{ab}=D_a+D_b$. Taking $a=0,1$ and eliminating $D_b$ gives $h(b)=h(0)+D_0b+(D_1-D_0)b^2/2$ for $b\ne0,1$, and the formula holds at both endpoints by the slope identity.

In $2$ coordinates the reduced polynomial now has degree at most $2$ in each variable. For $p\ge5$ restriction to lines through zero kills degrees $3$ and $4$ by comparing coefficients in the slope. For $p=3$ the sum of all the values is zero in the field by the first count, so the coefficient of $x^2y^2$ vanishes. On horizontal lines the quadratic coefficient must always be nonzero, and is now affine in the other coordinate, hence constant. The same holds on vertical lines. This removes both cubic terms. Finally a radical direction would give an affine restriction.
\end{proof}

\begin{samepage}
\begin{lemma}\label{planesign}
If $A:\mathbb F_p^2\to\mathbb F_p$ has Fourier sums of modulus $p$, then
$$\sum_z\chi(A(z)+\langle u,z\rangle)=\varepsilon p\chi(K(u))$$
with one sign $\varepsilon$ for all $u$. When the sign is negative both $A$ and $K$ are quadratic with nonsingular quadratic parts.
\end{lemma}
\end{samepage}
\begin{proof}
Each sum divided by $p$ is an algebraic integer of modulus $1$ in every embedding by total ramification and conjugation, as in Corollary~\ref{cyclolifts}. Hence it is a signed $p$th root. Sum over any affine line of frequencies and divide by $p$. On the original side we get a sum of $p$ roots by orthogonality. Reducing modulo $1-w_p$ shows that the $p$ signs on the line sum to zero modulo $p$. They are constant since $p$ is odd. For the last assertion use Lemma~\ref{negplane} and inversion.
\end{proof}

\begin{samepage}
\begin{theorem}\label{masked}
Let $p$ be an odd prime. Suppose that in dimension $p^2$ a complete commuting system has, with one basis initial, lifts at level $p$ for every other basis, with no assumption of commutation on the lifts. In fixed coordinates at most $p$ noninitial bases can have the form
$$p^{-1}(\chi(A_a(x)+\langle x,y\rangle))_{x,y\in\mathbb F_p^2}$$
as sets of lines, with arbitrary functions $A_a$. In particular no complete set of this form admits commuting representatives.
\end{theorem}
\end{samepage}
\begin{proof}
We may assume at least $2$ bases are of the indicated form. Use Corollary~\ref{cyclolifts}. For each of the indicated bases we can write
$$pU_a(x,y)=s_a(y)\chi(A_a(x)+\langle x,\pi_a(y)\rangle+f_a(y))$$
up to scalar, where $s_a$ is a sign and $\pi_a$ is a permutation. Indeed replacing one level $p$ lift by another only uses a permutation and $p$th root factors. For distinct indicated indices $a,b$, mutual unbiasedness gives Lemma~\ref{planesign} for $A_a-A_b$. After removing the factor $\chi(A_a(x)-A_b(y))$ from the $(x,y)$ entry of $p^2U_aU_b^*$ we obtain
$$\sum_j s_a(j)s_b(j)\chi(f_a(j)-f_b(j)+\langle x,\pi_a(j)\rangle-\langle y,\pi_b(j)\rangle).$$
By commutation this equals the corresponding expression for $p^2U_b^*U_a$, namely
$$\varepsilon p s_b(x)s_a(y)\chi(f_a(y)-f_b(x)+K(\pi_a(y)-\pi_b(x))-A_a(x)+A_b(y)).$$
The preceding binomial coefficient argument with $d=p-1$ applies unchanged. Thus at most one of these sign functions is nonconstant.

In fact every sign is constant. Suppose $s_a$ is nonconstant and choose another indicated $b$, whose sign we absorb in a scalar. Take $a$ as initial basis, conjugate the new representatives by the diagonal with entries $s_a(x)\chi(-f_a(x))$, with the adjoint on the left, and simultaneously relabel by $\pi_a$. Up to a constant sign the representatives $V_\infty,V_b$ coming from $U_a^*,U_a^*U_b$ now have the form
$$pV_\infty(x,j)=s(j)\chi(-\langle x,\rho(j)\rangle+F(j)),\qquad
pV_b(y,j)=s(j)\chi(D(y,j)),$$
where $s=s_a\circ\pi_a^{-1}$, $\rho=\pi_a^{-1}$, and the second formula uses Lemma~\ref{planesign}. Here $D$ can be arbitrary for the argument. In
$$p^2 V_\infty V_b^*=p^2 V_b^* V_\infty$$
the right side at $(x,y)$ is $p s(x)s(y)$ times a $p$th root and a constant sign, since the product before conjugation is $U_b^*$ up to sign. On the left expand only in the binomial basis in $x$. After division by $p$ and reduction modulo $1-w_p$, degrees above $p-1$ vanish. Moreover all coefficients of degree $p-1$ are independent of $y$, since the character factors in $x$ already contribute valuation at least $p-1$ and the remaining phases reduce to one. This is impossible on the right, since a nonconstant sign has degree at least $p-1$ and multiplication by $s(y)$ makes every nonzero coefficient vary with $y$.

Absorb all constant signs in scalars. We show that the sign $\varepsilon$ must be positive for every indicated pair. Otherwise Lemma~\ref{negplane} applies to the graph $(\pi_a(j),-\pi_b(j))$ with weight exponent $f_a(j)-f_b(j)$. Thus $\pi_b=L\pi_a+c$ with $L$ invertible. On the left the phase after dividing by $-p$ is now
$$-\langle y,c\rangle+Q(x-L^t y)$$
with $Q$ nonsingular quadratic, by inversion on the plane or by Lemma~\ref{planesign}. On the right $K$ is also nonsingular quadratic. Take the mixed difference in $x,y$ based at zero. This gives
$$B_Q(x,L^ty)=B_K(\pi_b(x)-\pi_b(0),\pi_a(y)-\pi_a(0)),$$
where $B$ denotes polarization. Nondegeneracy and surjectivity force both permutations to be affine. Fixing $x$ in the phase identity shows that $f_a+A_b$ is quadratic. So is $f_a+A_a$ by Lemma~\ref{planesign}. Conjugating $U_a$ by the diagonal with entries $\chi(A_a(x))$, with the adjoint on the left, leaves a Fourier matrix with affine column permutation and quadratic column phases. This has finite projective order by the finite character and translation group argument in Theorem~\ref{affinelabels} below. Its diagonal has odd level up to scalar, contradicting Proposition~\ref{oddtrace}.

Now normalize traces as in Theorem~\ref{full}. For each indicated $a$, the scalar multiplying the displayed lift is a sign $\eta_a$ times a $p$th root, since its trace before normalization is a cyclotomic sum divided by $p$ of modulus $1$. Put $\eta_\infty=1$. All the relative diagonal entries among these indices including $\infty$ belong to $\eta_a\eta_b\mu_p/p$ for $a\ne b$, by positivity of the sign just proved. Their sum is $-1$. Applying the automorphism squaring the roots gives $M_{ab}=-\eta_a\eta_b/p$ in the squared-list identity of Theorem~\ref{squarelists}. On this principal block, positivity of $I+M$ gives a size at most $p+1$. Indeed on this block $I+M=(1+1/p)I-\eta\eta^t/p$. Removing the initial index proves the claim. At equality $\eta$ is a null vector on this block, so its entries must sum to zero by the stronger inequality $I+M\ge\mathbb I/(p^2+1)$ in the same proof. Thus exactly half of the $p+1$ signs, including the initial one in the count, are positive.
\end{proof}

\subsection*{Restrictions on every pair of labelings}

We now give a different obstruction which applies at every odd prime power, including squares. It concerns permutations of the lines alone and uses no assumptions on their phases. Write $q=p^r$ and label the standard bases by $\infty$ and $a\in\mathbb F_q$ as above. A choice of a common column index set gives bijections to the natural labels of the lines in the various bases. Composing one bijection with the inverse of another gives a permutation of the field. We call these the relative labelings. To test such a permutation, shift the input labels by a fixed $h$ and record each resulting displacement of the output. A displacement occurring just once will already exclude a third basis. The trace pairing on $\mathbb F_q$ is used for all additive Fourier transforms.

\begin{samepage}
\begin{theorem}\label{labeltest}
If $k\ge3$ members of the standard set in odd characteristic admit commuting representatives, then every relative labeling $\pi$ between distinct bases satisfies the following restriction. For $h\ne0$ each nonempty fiber
$$S=\{y:\pi(y+h)-\pi(y)=w\}$$
has size at least $1+(k-2)/(2\sqrt q+q+1-k)$. For the matrix assertion take the source basis as initial and use the actual linear coefficient $\pi(y)$ of the target in the standard quadratic presentation in that coordinate system. Write $a$ for the target index and $J$ for the $k-2$ values $b-a$ from the other finite indices present. Then the matrix
$$\left[\psi\left(2hyt+\frac{w\pi(y)}{2t}\right)\right]_{t\in J,\ y\in S}$$
has a kernel vector with every entry of modulus $1$. If the column phases of the target in these coordinates lie in a scalar multiple of $\mu_p$, each nonempty fiber has size divisible by $p$.
\end{theorem}
\end{samepage}
\begin{proof}
Take the source basis as initial, as explained at the beginning of this section. Completing the square changes the target labeling by a nonzero field scalar, which preserves all fiber sizes and affineness. For the matrix assertion use the new quadratic presentation throughout.

Write this chosen basis as $a$ and its linear coefficient as $\pi$. The initial basis is now indexed by $\infty$. With column phases $u_a$ we have
$$\sqrt q U_a(x,y)=u_a(y)\psi(ax^2+x\pi(y)).$$
For each $t\in J$ take $b=a+t$ and use $U_aU_b^*=U_b^*U_a$. Hold $x$ fixed and divide the entrywise equation by $\psi(ax^2-by^2)$. The left side as a function of $y$ has a normalized Fourier transform of constant modulus $1/\sqrt q$, since the field labels in the columns of $U_b$ are a permutation. On the right, completing the square in the summation variable gives up to a constant of modulus $1/\sqrt q$ the function
$$u_a(y)\psi\left[ay^2+ty^2+\frac{\pi(y)^2}{4t}+z\pi(y)\right],$$
where $z$ ranges over the field as $x$ varies. This unimodular function therefore has a unimodular normalized Fourier transform. Its correlation at $h$ vanishes. Extracting the coefficient of $\psi(zw)$ as a function of $z$ gives
$$\sum_{y\in S} u_a(y+h)\overline{u_a(y)}\psi(2ahy)
\psi\left[2hyt+\frac{w\pi(y)}{2t}\right]=0.$$
This gives the promised kernel in the indicated coordinates. Under the additional assumption the summands are $p$th roots. A vanishing sum of $p$th roots has length divisible by $p$, by the minimal polynomial of a primitive root.

The columns of the displayed matrix have squared norm $k-2$. For all $q-1$ rows of the full matrix, distinct columns have scalar product of modulus at most $2\sqrt q$ by the Weil bound for a Kloosterman sum \cite{weil,kl}, since both coefficients of $t$ and $1/t$ in the difference are nonzero. Deleting rows increases this bound by at most $q+1-k$. Taking a scalar product of the vanishing combination with one column proves the estimate. Rescaling the output of the relative labeling does not affect the fiber sizes.
\end{proof}

Here is a small illustration of the kernel condition, independent of the proof of Corollary~\ref{spreads}. For the full matrix at $q=25$, with the additional phase assumption, a fiber of size $5$ would give $5$ distinct $5$th roots in each vanishing sum. For $2$ different terms indexed by $y,z$ the trace of
$$2h(y-z)t+\frac{w(\pi(y)-\pi(z))}{2t}$$
must then miss a value, because the other factors in their ratio give a fixed $5$th root. In $\mathbb F_5[\theta]$ with $\theta^2=2$ the trace of $u+c/u$ for $u\ne0$ takes all values for each nonzero $c$ except $c=\pm\theta$, when only zero is missed. Thus $hw(y-z)(\pi(y)-\pi(z))=\pm\theta$. Translate and scale the $2$ coordinates of the $5$ points $(y,\pi(y))$ separately to put $2$ at $(0,0)$ and $(1,1)$. Products of corresponding differences must now be $\pm1$. The only further points compatible with these $2$ are
$$(2,2),(3,3),(4,4),(3+2\theta,3-2\theta),(3-2\theta,3+2\theta).$$
Only the first $3$ together pass the pairwise test. The $2$ lists are reproduced by \texttt{fibers.py}.

\begin{samepage}
\begin{theorem}\label{affinelabels}
Suppose a complete commuting system in odd characteristic contains $k$ bases equivalent together to a subset of the standard set over $\mathbb F_q$. If $k>1+\sqrt q$, no relative labeling between $2$ of these $k$ bases is affine over $\mathbb F_p$.
\end{theorem}
\end{samepage}
\begin{proof}
Suppose $2$ bases have affine relative labeling. Use the first as the initial basis and the other as $a$. Thus $\pi_a(y)=Ly+d$ with $L$ invertible and $\mathbb F_p$-linear. For each finite index present write
$$\sqrt q U_c(x,y)=u_c(y)\psi(cx^2+x\pi_c(y)).$$
Fix another finite index $b$ from the subset.

The advantage of the affine formula for $\pi_a$ is that the Fourier transform of a linear phase times a function is a translate of its Fourier transform. In the following calculation the translating vector runs through the whole field. Again put $t=b-a\ne0$. In $qU_aU_b^*=qU_b^*U_a$ remove $\psi(ax^2-by^2)$ and take the Fourier sum in $y$ with character $\psi(zy)$. On the left only the label $j=\pi_b^{-1}(z)$ survives. On the right complete the square as above. Writing $L^*$ for the adjoint for the field trace pairing gives
$$q u_a(j)\overline{u_b(j)}\psi(x\pi_a(j))
=G \overline{u_b(x)}\psi\left[-ax^2+\frac{(d-\pi_b(x))^2}{4t}\right]F(z+c_x),$$
where $G=\sum_y\psi(-ty^2)$ and
$$F(z)=\sum_y u_a(y)\psi\left[by^2+\frac{(Ly)^2}{4t}+zy\right],\qquad
c_x=L^*\left[\frac{d-\pi_b(x)}{2t}\right].$$
Here $L^*$ denotes the adjoint of the linear part of the labeling, independently of the eigenvalue matrix in Theorem~\ref{full}. The identity shows that $F$ is nowhere zero. Also $c_x$ ranges over the field since $\pi_b$ and $L^*$ are bijective. For now we only need ratios of translates of $F$ up to scalar.

Write
$$g_b(y)=u_a(y)\psi\left[by^2+\frac{(Ly)^2}{4t}\right],\qquad
R=\left\{\lambda:\frac{u_a(y+\lambda)}{u_a(y)}\text{ is a scalar times a character}\right\}.$$
This additive subspace is unchanged on replacing $u_a$ by $g_b$, since a quadratic phase has character differences up to scalars. We claim
$$R=\{\lambda:\operatorname{Tr}_{\mathbb F_q/\mathbb F_p}(\lambda\pi_b(y))
\text{ is affine over }\mathbb F_p\}\ne\{0\}.$$
To see the equality, the slopes $\lambda$ of all identities
$$\frac{F(z+h)}{F(z)}=\eta\psi(\lambda z)$$
are precisely the elements of $R$. Indeed Fourier inversion says exactly $g_b(y)\psi(hy)=\eta g_b(y-\lambda)$, and every additive character appears as $h$ varies. On the other hand take $x'$ such that $c_{x'}=0$. By the displayed formula for $F(z+c_x)$ the ratios for all shifts are, up to constants, precisely
$$\psi\left(v\pi_b^{-1}(z)\right),\qquad v\in\mathbb F_q,$$
by invertibility of the linear part of $\pi_a$. Comparing with $\psi(\lambda z)$ gives the asserted equality.

For nonvanishing, take the space over $\mathbb F_p$ of functions $z\to \operatorname{Tr}_{\mathbb F_q/\mathbb F_p}(v\pi_b^{-1}(z))$ modulo constants. It has dimension $r$ and is invariant under all translations of $z$. Indeed translating a ratio $F(z+h)/F(z)$ gives a quotient of $2$ such ratios. The additive group of the field is a $p$-group. Its nontrivial orbits on this vector space have cardinalities divisible by $p$, so the number of fixed vectors is divisible by $p$. Besides zero there is a nonzero fixed class, hence a nonconstant function whose differences are constant for every shift. Such a function is affine. This proves the claim.

Now take $a$ as the initial basis and the old coordinate basis as the affine partner. In the new coordinates $x'=\pi_a(x)$ the old coordinate basis has affine labeling $-\pi_a^{-1}(y')$. Each other finite $b$ has labeling
$$\pi'_b(y')=\frac{\pi_b(\pi_a^{-1}(y'))}{2(b-a)}$$
by completing the square. The same claim applied in the new coordinates gives a single subspace $R'$ for all these $b$. Since $\pi_a^{-1}$ is affine, the formula for $R$ shows that $R'=2(b-a)R$ for the $k-2$ available indices $b$. The set $D=\{c\in\mathbb F_q:cR\subset R\}$ is a subfield, by additivity and finiteness. Fixing one available $b_0$, the ratios $(b-a)/(b_0-a)$ give $k-2$ distinct nonzero elements of $D$. Thus $|D|\ge k-1>\sqrt q$. A proper subfield has size at most $\sqrt q$, so $D=\mathbb F_q$ and $R=\mathbb F_q$.

We can now recover the level of $u_a$. For each $\lambda$ write
$$\frac{u_a(y+\lambda)}{u_a(y)}=\eta_\lambda\chi_\lambda(y)$$
with $\chi_\lambda$ an additive character. Multiplying along the $p$ successive steps of the translation by $\lambda$ gives
$$1=\eta_\lambda^p\chi_\lambda\left[py+\binom p2\lambda\right]=\eta_\lambda^p,$$
since $p$ is odd. Taking $y=0$ shows that $u_a(\lambda)/u_a(0)$ is a $p$th root of unity.

Write $u_a(y)=u_a(0)w_p^{f(y)}$ with $f$ taking values in $\mathbb F_p$. Every first difference of $f$ is affine over $\mathbb F_p$. Thus $f$ has degree at most $2$. Indeed the linear parts of the differences define a symmetric bilinear form by commuting differences. Subtracting half its diagonal leaves an affine function.

The matrix $U_a$ is now a product of quadratic diagonals, a Fourier matrix and an affine permutation, up to scalar. These all normalize the finite group generated by translations, diagonal additive characters and $p$th root scalars. Quadratic differences are affine, and Fourier transformation interchanges characters with translations up to sign. A power of $U_a$ thus centralizes this group and must be scalar, by commuting first with the characters and then with translations. Its normalized diagonal has odd level up to scalar, contradicting Proposition~\ref{oddtrace}.
\end{proof}

Thus the restrictions on labelings can be used for partial standard sets even if the other bases are unspecified. For the related problem of cycling these bases by Clifford and more general transformations see \cite{cyclers}.

\section{Powers of a unitary and Fourier pairs}

For consecutive powers of one matrix the test for mutual unbiasedness has a particularly simple form. The relative product for exponents $s,t$ is just $U^{t-s}$. Suppose that $U$ is unitary and $U^k$ is scalar, with $k$ the least positive exponent having this property. The powers $I,U,\ldots,U^{k-1}$ form a system precisely when every nonscalar power is flat. Multiplying $U$ by a scalar we can arrange $U^k=I$. In particular the eigenvalues are $k$th roots of unity. For a cyclic construction on qubits see Seyfarth and Ranade \cite{seyf}.

\begin{samepage}
\begin{proposition}\label{cyclic}
Suppose that $I,U,\ldots,U^{k-1}$ form a system. If $k=N+1$, the spectrum of $U$ consists of all the $k$th roots of unity with one root omitted. If $N=m^2$, $k=m+1$ and there is a minimal common eigenvector $v$, normalize instead by $Uv=v$. The spectrum then consists of every $k$th root repeated $m-1$ times and one additional copy of $1$.
\end{proposition}
\end{samepage}

\begin{proof}
In the first case Lemma~\ref{multiplicities} gives simple spectrum, and there are $k-1$ eigenvalues. In the second case the scalar $U^k$ fixes $v$, hence is the identity. Let $B$ be the support of $v$ and $W=\mathbb C^B\ominus\mathbb Cv$. By Theorem~\ref{compression} we have the orthogonal direct sum
$$v^\perp=W\oplus UW\oplus\ldots\oplus U^{k-1}W$$
on which $U$ acts by cyclically shifting the $k$ copies of the $(m-1)$-dimensional space $W$. Apply the Fourier matrix in the shift coordinate and then add the fixed line.
\end{proof}

The argument extends to a finite group $G$ represented by commuting unitaries $U_g$, if $U_e=I$ and $U_g$ is flat for $g\ne e$. The representation is faithful, so $G$ is abelian. When $|G|=N+1$ every character occurs once except for one missing character. When $|G|=m+1$ in the second situation, divide by the character on $v$. The remaining representation on $v^\perp$ consists of $m-1$ copies of the regular representation, as follows by labeling the translates of $W$ by $G$. In either case
$$|\operatorname{Tr}(U_g)|=1\qquad(g\ne e),$$
since the regular character vanishes away from the identity.

\begin{samepage}
\begin{corollary}
A complete system which is a group of unitaries cannot have odd nonsquare dimension.
\end{corollary}
\end{samepage}

\begin{proof}
The group has even order and contains an involution. Its matrix is Hermitian and flat, so each diagonal entry is $\pm1/\sqrt N$. Since its absolute trace is one, $\sqrt N$ is an integer.
\end{proof}

Even without a group law the same obstruction applies to a complete system containing a relative product of projective order $2$. Multiply that product by a scalar to make its square the identity and apply Theorem~\ref{full}.

\begin{samepage}
\begin{theorem}\label{three}
In dimension $3$ the maximum number of bases with commuting representatives is $3$.
\end{theorem}
\end{samepage}

\begin{proof}
Theorem~\ref{fouriermax} supplies $3$. Suppose there are $4$. By Theorem~\ref{full} the eigenvalue lists extend to the rows of a complex Hadamard matrix of order $4$. We claim that $2$ rows of every such matrix have entrywise quotient equal, up to scalar, to a list of signs.

Multiply the columns by phases so the first row is constant one. The second row consists of $4$ phases summing to zero, hence of $2$ opposite pairs. Indeed the third elementary symmetric function is the product of the phases times the conjugate of their sum, so the monic polynomial with these $4$ roots is even. By a column permutation and a row phase change the second row has the form $(1,-1,z,-z)$. The claim holds if $z=\pm1$.

Otherwise the orthogonal complement of the first $2$ rows is spanned by
$$x=(1,1,-1,-1),\qquad y=(1,-1,-z,z).$$
If $ax+by$ has unimodular entries, equality of the first $2$ moduli gives $\operatorname{Re}\left(a\overline b\right)=0$. Equality of the last $2$ gives $\operatorname{Re}\left(a\overline b\overline z\right)=0$. Since $z$ is nonreal, $a\overline b=0$. Thus the third row is proportional to $x$ or $y$, and has the required quotient with the first or the second row.

Deleting the extra column leaves both signs present, since the $4$ original signs were balanced by row orthogonality. We have found a relative product of projective order $2$, which is impossible by the trace obstruction.
\end{proof}

\subsection*{A trace test and a support lemma}

For a unitary $W$ we say that its order is finite projectively if a positive power is scalar. We start with an obstruction in arbitrary dimension.

\begin{samepage}
\begin{proposition}\label{oddtrace}
In a complete commuting system no relative product $W$ of distinct representatives can have both finite projective order and all its normalized diagonal entries $\sqrt N W_{ii}$ in a common scalar multiple of a group of roots of unity of odd order.
\end{proposition}
\end{samepage}
\begin{proof}
For $X,Y$ diagonal in the common eigenbasis the first formula in Theorem~\ref{full} gives
$$(N+1)\sum_i X_{ii}Y_{ii}=\operatorname{Tr}(XY)+\operatorname{Tr}(X)\operatorname{Tr}(Y).$$
Indeed the $2$ diagonal vectors are the images under $P$ of the eigenvalue lists, and the product is bilinear. Rephase $W$ to have finite order. On setting $X=Y=W$ the right side is an algebraic integer. Write $\sqrt N W_{ii}=\eta z_i$ with $|\eta|=1$ and $z_i$ roots of unity of common odd order. The trace condition gives $|\sum_i z_i|^2=N$. The cyclotomic automorphism squaring these roots commutes with conjugation, so $|\sum_i z_i^2|^2=N$ as well. The squared absolute value of the left side is $(N+1)^2/N$. This rational number is not integral for $N>1$, a contradiction.
\end{proof}

A Fourier pair will mean $2$ bases whose transition matrix is obtained from the normalized Fourier matrix by row and column permutations and row and column phases. This definition concerns the bases as sets of lines. Why should $3$ such pairs forming a triangle be impossible in a complete commuting system? After taking one of the bases as coordinates, the $2$ remaining matrices are Fourier matrices with rows and columns permuted and rephased. Multiplying one by the adjoint of the other gives a Fourier sum over the graph of a permutation of $p$ points. Flatness of this product will force the graph to be a straight line. We first prove the support statement in a more general form.

\begin{samepage}
\begin{lemma}\label{supportline}
Let $p$ be an odd prime and $E$ a set of $p$ points of $G=\mathbb F_p^r$. If nonzero complex weights $b_s$ satisfy
$$\sum_{s,t\in E,\ s-t=h} \frac{b_s}{b_t}=0\qquad(0\ne h\in G),$$
then $E$ is an affine line. In particular this holds when the weights are unimodular and the Fourier transform of the weighted indicator has constant modulus.
\end{lemma}
\end{samepage}
\begin{proof}
The last implication follows from Fourier inversion of the squared modulus. For the first assertion we will use polynomial interpolation modulo $p$. We need only preserve the existence of weights on the given set $E$. In particular we may replace the weights by nonzero algebraic weights. Indeed the equations, with extra variables for inverses and the equations for being inverses, form a proper polynomial system over the algebraic numbers. A representation of one in its ideal would persist over the complex numbers. Apply the weak Nullstellensatz. No conjugation condition is needed after this step.

In a number field containing these weights take a valuation above $p$, with residue field $k$. We use translation matrices $[s]e_x=e_{x+s}$, so that multiplying linear combinations of them amounts to convolution. In this matrix realization of the group algebra the hypothesis reads
$$B=\sum_{s\in E}b_s[s],\qquad C=\sum_{s\in E}b_s^{-1}[-s],\qquad BC=p[0].$$
Divide each of $B,C$ separately by a coefficient of minimum valuation in it. The sum of the $2$ minima is nonpositive, so after reduction the $2$ nonzero elements have product zero. Using the standard generators $[e_j]=1+X_j$ identifies $k[G]$ with
$$k[X_1,\ldots,X_r]/(X_1^p,\ldots,X_r^p).$$
Indeed $X_j$ represents a coordinate shift minus the identity, and in characteristic $p$ its $p$th power is the shift by $pe_j$ minus the identity, hence zero. These differences generate all translations, and the $2$ spaces have dimension $p^r$. If $d,e$ are the least total degrees in the $2$ reductions, then $d+e\ge p$. Otherwise their initial forms multiply nontrivially in the ordinary polynomial ring and no term of that degree is truncated.

A nonzero element supported on $n\le p$ points has least degree at most $n-1$. In fact the coefficient at $X^\alpha$ is its weighted sum of the function $\prod_j \binom{s_j}{\alpha_j}$. In degrees less than $p$ these functions give a triangular basis for polynomials of bounded total degree. A product of at most $n-1$ affine linear forms can be made zero on all the support except at one chosen point, using one separating hyperplane per other point. Its weighted sum is nonzero. If the valuations vary, the $2$ reduced supports, after reflection of the second, are disjoint subsets of $E$, consisting of the minima and maxima. This would give $d+e\le p-2$. Thus both supports are full up to reflection.

Suppose $E$ is noncollinear. The previous interpolation used one factor for each point to be removed. We will save half the degree by removing the points in pairs. Put $h=(p-1)/2$. There is at most one line containing more than $h+1$ points of $E$, since different lines share at most one point. Choose $s$ outside it if it exists, or any $s\in E$ otherwise. Each line through $s$ contains at most $h$ other points. Group the other $2h$ points by their directions from $s$, list each group consecutively and pair positions $j,j+h$ for $1\le j\le h$. Each pair spans a line avoiding $s$ and hence lies in a hyperplane avoiding $s$. The product of these $h$ hyperplane equations isolates $s$. The same holds for the reflected set. Now $d+e\le 2h<p$, the final contradiction.
\end{proof}

\begin{samepage}
\begin{lemma}\label{chirpcirc}
Write $w=e^{2\pi i/p}$. If $p^{-1/2}(f(x-y))_{x,y\in\mathbb F_p}$ represents a Fourier pair, then $f(z)=\xi w^{Az^2+Bz}$ for a phase $\xi$ and $A\ne0$.
\end{lemma}
\end{samepage}
\begin{proof}
With row and column permutations $r,c$, the quotient of the diagonal by the off-diagonal product on a rectangle is
$$w^{(r(x)-r(x'))(c(y)-c(y'))}.$$
It is unchanged on translating rows and columns together by one. Fixing $2$ distinct columns shows that all row differences are multiplied by the same $\lambda$ on translation. Iterating gives $\lambda^p=1$ in $\mathbb F_p^\times$, hence $\lambda=1$. Thus $r$ is affine and so is $c$. With both increments one we obtain that $f(z)^2/(f(z-1)f(z+1))$ is a fixed nontrivial $p$th root of unity. Consecutive ratios form a geometric progression whose product is one. Its initial ratio is a $p$th root since $p$ is odd. Multiplication gives the formula.
\end{proof}

\begin{samepage}
\begin{theorem}\label{primegraph}
In any complete commuting system in odd prime dimension $p$ the graph joining Fourier pairs is triangle-free. In particular there are at most $\lfloor(p+1)^2/4\rfloor$ such pairs. The standard complete system and all its equivalents admit no commuting representatives.
\end{theorem}
\end{samepage}
\begin{proof}
Assume a triangle. Multiply all representatives on the left by the adjoint of its first member. The new system is commuting and complete and all transition matrices are unchanged. Its first $3$ representatives are now $I,U,W$ with $U,W,U^*W$ of Fourier type. Write
$$\sqrt p U_{xy}=a_x b_y w^{r(x)c(y)},\qquad \sqrt p W_{xy}=d_x e_y w^{s(x)h(y)},$$
where the $4$ lowercase functions in the exponents are permutations and the other factors are phases. The entries of $UW^*$ after removal of row and column phases are
$$p^{-1}\sum_j b_j\overline{e_j}w^{r(x)c(j)-s(y)h(j)}.$$
By commutation $UW^*=W^*U$ is flat. The displayed sum samples every Fourier frequency of the weighted set $(c(j),h(j))$. Lemma~\ref{supportline} makes $h$ affine in $c$. Applying the lemma to $W^*U$ in the other order of summation likewise makes $s$ affine in $r$.

A simultaneous permutation conjugation makes $r(x)=x$. Absorb the affine offsets in the phases and write the exponents as $ux\pi(y)$ and $vx\pi(y)$ with $uv\ne0$. The equality of the $2$ products is now
$$a_x\overline{d_y}f(ux-vy)=\overline{e_x} b_y g(u\pi(y)-v\pi(x)),$$
where
$$f(z)=\frac{1}{\sqrt p}\sum_j b_j\overline{e_j}w^{z\pi(j)},\qquad g(z)=\frac{1}{\sqrt p}\sum_j a_j\overline{d_j}w^{zj}.$$
Both sides represent Fourier type up to normalization because $U^*W$ does. Independent row and column permutations put each kernel in the form of Lemma~\ref{chirpcirc}. Thus $f,g$ are quadratic phases with nonzero quadratic terms. Taking rectangle quotients gives
$$(x-x')(y-y')=K(\pi(x)-\pi(x'))(\pi(y)-\pi(y'))$$
with $K\ne0$. Fix distinct $y,y'$ to see that $\pi$ is affine. Absorb its offset and slope and repeat the displayed equality with $\pi$ the identity and the adjusted phases and slopes.

Fourier inversion of $g$ gives $a_j\overline{d_j}$ equal to a scalar times a quadratic phase, by completing the square. Fixing $x$ in the equality gives the same conclusion for $d_y b_y$. Thus $a_y b_y$ is a scalar times a phase of degree at most $2$. Conjugating $U$ by the diagonal of the $a_x$ (with the adjoint on the left) gives
$$\frac{1}{\sqrt p}(w^{uxy})_{xy}\operatorname{diag}(a_y b_y).$$
Its normalized diagonal has odd level up to scalar. This matrix also has finite projective order. Indeed the scaled Fourier kernel interchanges the shift $X|j\rangle=|j+1\rangle$ and the clock $Z|j\rangle=w^j|j\rangle$ up to nonzero powers. A quadratic diagonal fixes the clock and sends the shift to the shift times a power of the clock and a $p$th root. Hence conjugation permutes the finite group of $w^c X^a Z^b$. Some power commutes with both generators and is scalar, since it must be diagonal and invariant under shift. Proposition~\ref{oddtrace} now gives a contradiction.

In a triangle-free graph on $n$ vertices the degree sum at the ends of each edge is at most $n$. Summing over the $m$ edges and using Cauchy-Schwarz gives $4m^2/n\le\sum_i d_i^2\le nm$. Finally the coordinate basis and the bases
$$\frac{1}{\sqrt p}(w^{s x^2+xy})_{x,y\in\mathbb F_p},\qquad s\in\mathbb F_p,$$
give only Fourier pairs, by completing the square for distinct parameters. Common unitary transformations, simultaneous conjugation of entries, basis permutations and rephasings of vectors preserve the Fourier-pair graph. This proves the last assertion.
\end{proof}

\begin{samepage}
\begin{corollary}\label{fiveexact}
The maximum numbers of bases with commuting representatives, counting the coordinate basis, are $5$ in dimension $5$ and $7$ in dimension $7$.
\end{corollary}
\end{samepage}
\begin{proof}
Use the classification of Brierley, Weigert and Bengtsson \cite{bwb} in dimension $5$ and the classification theorem of Yang, Liu, Li and Deng \cite{yangseven} in dimension $7$. In both cases every complete set is equivalent to the standard one. Theorem~\ref{primegraph} excludes it, and Theorem~\ref{fouriermax} supplies the lower bound.
\end{proof}

\subsection*{Comparison with a test using only supports}

For permutations the line conclusion improves a simpler test. Call a permutation $a$ admissible if for every $h\ne0$ no value of $a(x+h)-a(x)$ occurs exactly once. A single product cannot sum to zero, so admissibility is necessary for a weighted graph to have constant Fourier modulus. Normalize by affine changes of output so $a(0)=0,a(1)=1$. Make a graph on normalized admissible permutations other than the identity, joining $a,b$ when $b\circ a^{-1}$ is admissible. The condition is symmetric by interchanging the $2$ coordinates. For $p=3$ all permutations are affine. At $p=5$ the $5$ differences for shift one either coincide or have multiplicities $2$ and $3$. The latter is impossible since their sum vanishes. The following counts show that the weaker test starts admitting spurious candidates at $13$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$p$ & Normalized permutations & Vertices & Maximum degree if nonempty\\
\midrule
7 & 120 & 0 & -\\
11 & 362880 & 0 & -\\
13 & 39916800 & 104 & 4\\
\bottomrule
\end{tabular}
\end{center}
To reproduce the comparison, append each permutation of $2,\ldots,p-1$ to $0,1$. For each $1\le h\le(p-1)/2$ form the histogram of the $p$ differences and discard the permutation on encountering a singleton. Negative shifts give reflected histograms. Drop the identity. At $13$ form the relative permutation of every $2$ distinct survivors and repeat the test. There are $39$ vertices of degree zero and $65$ of degree $4$, although none of the vertices can support the weights of Lemma~\ref{supportline}. The listings \texttt{graph\_cpu.cpp} and \texttt{graph\_scan.cu} implement independent enumerations and \texttt{compatibility.py} checks the degrees.

\subsection*{Orders of the entries}

The order of a unitary and the orders of its entries after Hadamard normalization impose different conditions. For the finite order problem in the prime Fourier class, including the bistochastic case, see \cite{perm,bisto}. Recall that a Butson matrix of type $(N,h)$ is a complex Hadamard matrix of order $N$ with $h$th roots of unity as entries \cite{butson}. For a flat relative product $W$ one may ask whether $\sqrt N W$ is such a matrix, possibly after multiplication by one common scalar.

\begin{samepage}
\begin{proposition}
For the line construction with eigenvalues $f_s(t,u)=\psi(stu)$ over a field of characteristic $p$, all the normalized relative products $\sqrt N U_s^*U_t$ for $s\ne t$ have $p$th roots of unity as entries. The nonidentity representatives have order $p$. For the quadratic phases in the proof of Theorem~\ref{fouriermax} one can take $h=4p$ in odd characteristic and $h=8$ in characteristic $2$. In the latter construction the orders of the unitaries divide $p$ and $4$, respectively.
\end{proposition}
\end{samepage}

\begin{proof}
In the line construction the Fourier sum reduces to one additive character value. The eigenvalues are $p$th roots and a nonidentity member is nonscalar, which gives the order. For the quadratic construction the eigenvalues are $\psi(sx^2)$ in odd characteristic and powers of $i$ in characteristic $2$.

In odd characteristic write an arbitrary additive character as $\psi(bx)$. Completing the square gives, for $a\ne0$,
$$\frac1{\sqrt N}\sum_x\psi(ax^2+bx)=\psi\left(-\frac{b^2}{4a}\right)G_a,\qquad G_a=\frac1{\sqrt N}\sum_x\psi(ax^2).$$
We know $|G_a|=1$ from the correlation computation. Multiplication of $a$ by a nonzero square leaves $G_a$ unchanged, and multiplication by a nonsquare negates it, since the sums over the $2$ classes add to zero after including the terms at zero. Thus $\overline{G_a}=G_{-a}=\pm G_a$, giving $G_a^4=1$.

In characteristic $2$ the unnormalized Fourier sum is a Gaussian integer of squared modulus $2^n$. If $u^2+v^2$ is even then $u,v$ have the same parity, and $u+iv$ is divisible by $1+i$. Dividing $n$ times leaves a Gaussian unit. After normalization we obtain an $8$th root of unity.
\end{proof}

\begin{samepage}
\begin{proposition}
Suppose the system is a group of even order $k$, with either $k=N+1$ or $N=m^2$, $k=m+1$ and a common eigenvector of support $m$. Its nonidentity elements cannot all give Butson matrices with an odd number $h$ of allowed roots, even if each matrix is multiplied by its own scalar.
\end{proposition}
\end{samepage}

\begin{proof}
Take an involution. Its absolute trace is one, so both signs occur on its diagonal, since a constant diagonal would give absolute trace $\sqrt N>1$. Their ratio $-1$ is unchanged by a scalar multiplication.
\end{proof}

At the smallest support equality, $N=4$ and $k=3$, the group has odd order. The tensor example $U=A\otimes\overline A$ of Section 2 has $4$th roots of unity as entries after multiplication by $2$, although $U$ itself has order $3$.

\section{Further questions}

Let $b(N)$ be the largest size of a system with commuting representatives, and let $b_0(m)$ be the corresponding maximum at $N=m^2$ when one common eigenvector has support $m$. Counting the identity as before, the prime power results give
$$N\le b(N)\le N+1,\qquad b_0(m)=m+1$$
when $N$ and $m$, respectively, are prime powers. The first upper bound is attained for powers of $2$ by Gow's theorem. The second equality holds by Theorems~\ref{compression} and \ref{consecutive}. Section 10 gives $b(3)=3$, $b(5)=5$ and $b(7)=7$. In every odd prime dimension a complete example would have to avoid Fourier triangles. For odd prime powers $N>7$ the unrestricted problem still has $2$ candidates here. Theorem~\ref{fulllevel} shows that in any odd dimension a complete commuting system must have a transition which does not have odd level, even up to scalar. Corollary~\ref{spreads} excludes all standard and quadratic Fourier complete sets in odd characteristic. Theorem~\ref{allsigns} applies without Fourier coordinates under its level hypotheses. At $N=p$ the initial level $p^a$ alone suffices for exclusion. In higher dimension, graphs with cycles satisfying Proposition~\ref{exceptiondegree} remain to be treated in general. Theorem~\ref{masked} treats arbitrary row phases of level $p$ in dimension $p^2$, and Theorems~\ref{labeltest} and \ref{affinelabels} restrict partial standard sets.

Weiner's theorem \cite{weiner} also gives an upper bound. Whenever dimension $N>1$ admits no complete set of ordinary mutually unbiased bases, we have
$$b(N)\le N-1$$
since $N$ bases would admit a completion, irrespective of commutation. The existence of an ordinary complete set, on the other hand, says nothing by itself about the choice of commuting representatives.

In mixed dimensions one must take care with the count. From a family $I,D_1 V,\ldots,D_l V$ of mutually unbiased bases with $V$ flat, $D_j$ diagonal unitaries and $D_1=I$, we get $l$ commuting representatives $V^*D_jV$, including $I$, with a flat common eigenbasis. Conversely any such commuting system gives this family by left multiplication by the corresponding flat unitary and addition of the coordinate basis. Thus the phased unitary constructions of \cite{ctmore} give
$$\begin{array}{|c|rrrrrrr|}\hline
N&12&36&48&96&108&192&648\\ \hline
\text{Ordinary bases}&5&7&6&6&7&6&10\\
\text{Lower bound for } b(N)&4&6&5&5&6&5&9\\ \hline
\end{array}$$
where the extra coordinate basis is counted only in the ordinary unbiased set. The bounds for $b_0$ in Section 5 refer to a different dimension. For instance $b(36)\ge6$ concerns dimension $36$, while $b_0(36)\ge9$ concerns dimension $1296$.

\begin{samepage}
\begin{corollary}\label{unboundedgap}
The ratio of $b_0(m)$ to the maximum in Theorem~\ref{normalblocks} is unbounded. More precisely,
$$ b_0(m)\ge\max\{1+\lambda(m),b(m)\},\qquad b_0(q(q+1))\ge q$$
for every prime power $q\equiv3$ modulo $4$. In particular $b_0(12)\ge6$, $b_0(24)\ge8$, $b_0(36)\ge9$, $b_0(48)\ge9$, $b_0(108)\ge6$ and $b_0(648)\ge9$.
\end{corollary}
\end{samepage}
\begin{proof}
Apply Theorem~\ref{normalblocks} and Proposition~\ref{square}. The phased unitary construction with Paley's real Hadamard matrix in \cite{ctmore} gives $q+1$ ordinary bases including the coordinate basis in dimension $q(q+1)$. The preceding conversion retains $q$ commuting representatives, and tensoring each with its conjugate gives the claimed minimal vector. For $q=3^{2j+1}$ we have $q+1\equiv4$ modulo $8$, so $\lambda(q(q+1))\le4$. The ratio is at least $3^{2j+1}/5$. For $12,24,36,48$ use Proposition~\ref{mixedrows}. For $108,648$ apply the tensor construction to the preceding table.
\end{proof}

The ordinary constructions used in the last corollary are external. The difference between the unrestricted support problem and the affine maximum does not require an assumption about existence of projective planes at mixed orders.

In dimension $6$ the tensor products of $3$ corresponding representatives in dimensions $2$ and $3$ give $b(6)\ge3$, by Section 2 and Theorem~\ref{fouriermax}. Using the exclusion of $4$ unbiased bases in \cite{ctsix} gives $b(6)=3$. This upper bound relies on the external interval computation, which is not repeated here.

\begin{samepage}
\begin{question}
Can a system of $N+1$ commuting representatives exist at an odd prime power $N>7$? Can such a system have initial lifts at level $p^a$ and a cycle of exceptional transitions as in Lemma~\ref{forests}? What restrictions on the Hadamard matrix of order $N+1$ in Theorem~\ref{full} follow from the existence of the simultaneous eigenbasis?
\end{question}
\end{samepage}

The $2$ Gram identities of Theorem~\ref{full} give separate tests for $V$ and $L$. To put the matrices back together, take a pair of eigenvectors $w_a,w_b$ and apply the $2$nd moment identity to the matrix unit $w_aw_b^*$. Testing against another such matrix unit gives the following necessary and sufficient condition.

\begin{samepage}
\begin{proposition}
Let $V$ be unitary of order $N$ and let $L$ be obtained by deleting one column from a complex Hadamard matrix of order $N+1$ with initial row one. Set $U_s=V\operatorname{diag}(L_{sa})_aV^*$. These matrices represent a complete system if and only if the identity
$$\left(\sum_i\overline{V_{ic}}V_{ia}\overline{V_{ib}}V_{id}\right)\left(\sum_s \overline{L_{sa}}L_{sb}L_{sc}\overline{L_{sd}}\right)=\delta_{ac}\delta_{bd}+\delta_{ab}\delta_{cd}$$
holds for all $4$ indices $a,b,c,d$.
\end{proposition}
\end{samepage}

\begin{proof}
Apply the identity of Proposition~\ref{orthogonality} to $X=w_aw_b^*$ and compare the entry in position $(c,d)$ in the common eigenbasis. This gives exactly the displayed criterion. Conversely the matrices $w_aw_b^*$ span the full matrix algebra, so the criterion implies the identity. Restricted to the traceless matrices it says that the orthogonal projections onto the $N+1$ traceless diagonal spaces sum to the identity. A vector in one of these spaces contributes its entire squared norm to that summand. Hence all the other projections kill it. The spaces are pairwise orthogonal, so the column bases are mutually unbiased by applying orthogonality to centered rank-one projections.
\end{proof}

The new restrictions occur when both pairs of indices are off the diagonal and the pairs differ. A nonzero inner product of $2$ entrywise products of columns of $V$ then forces orthogonality of the corresponding entrywise quotients of columns of $L$.

\begin{samepage}
\begin{question}
For odd prime powers $m\ge5$ can the support bound $m+1$ be attained by a group modulo scalars, or even a cyclic group? For $m$ with several prime factors when does $b_0(m)=m+1$?
\end{question}
\end{samepage}

Proposition~\ref{ninegroup} settles the group question negatively for $m=3$. Corollary~\ref{rankblocks} excludes a common partition with rank-one blocks for every odd $m>1$. Theorem~\ref{framegroup} gives exact conditions on the columns on the minimal support. Corollary~\ref{crossalphabet} excludes certain ratios of these entries for all odd $m$, and Theorem~\ref{crossrough} excludes roots of any common order prime to $6$ up to a common factor per exterior row at $m=5$. The case of arbitrary phases remains open. At equality the system cannot have a flat eigenbasis, and every common unit eigenvector perpendicular to $v$ must have mass $1/(m+1)$ on the support of $v$. In the cyclic case the full multiplicity list is prescribed by Proposition~\ref{cyclic}. This gives a search in a fixed conjugacy class for each $m$. For composite $m$ with several prime factors the line construction leads to a different question.

\begin{samepage}
\begin{question}\label{linequestion}
For a given finite abelian group $A$, what is the largest size of a system diagonal in the Fourier basis of $A\times\widehat A$ with constant phases on one line? When can the maximum be attained by the maps in Theorem~\ref{maps}?
\end{question}
\end{samepage}

Corollary~\ref{additivelayers} settles the additive subclass. Theorem~\ref{cosettest} gives a converse to the construction by maps when every representative admits the stated variation, and Corollary~\ref{diffbound} gives larger nonlinear examples for infinitely many mixed orders. Corollary~\ref{evenline} separates the $2$ problems for every even cyclic order at least $8$, giving at least $4$ without the variation against exactly $2$ with it. Theorem~\ref{holelarge} gives larger examples for other mixed orders. The maximum without this variation is open in general. The free line phases of Section 5 survive because the relative Fourier sum has just one term. It would be useful to decide whether other equality systems in Proposition~\ref{lines} admit continuous variations of their line restrictions beyond such scalar changes.

\subsection*{The cyclic group of order 4}

Let us answer Question~\ref{linequestion} for $A=\mathbb Z_4$. For comparison, with $A=\mathbb Z_2^2$ the field construction gives $4$ bases. In both cases the matrices have order $16$. What matters here is which Fourier basis we prescribe.

\begin{samepage}
\begin{theorem}\label{fourlines}
For $A=\mathbb Z_4$ the maximum size of a system in the Fourier basis of $A\times\widehat A$ with constant phases on the initial line is
$$k_{\max}(\mathbb Z_4)=2$$
even when all the other phases are arbitrary.
\end{theorem}
\end{samepage}
\begin{proof}
A translation of the frequency variable brings the common constant line to $t=0$, since it only multiplies the relative Fourier sums by phases. The identity and $f(t,u)=i^{tu}$ give $2$ by Theorem~\ref{maps}. Suppose we have $3$, represented by $1,f,g$, and put $h=\bar f g$. We normalize $f,g$ to be one on the initial line. For each of $F=f,g,h$ take the Fourier transform along the lines,
$$A^F_{tj}=\frac14\sum_{u=0}^3 F(t,u)i^{ju}\qquad(t,j\in\mathbb Z_4)$$
where we have used the usual identification of $\widehat A$ with $A$. The initial row and column of $A^F$ are both $(1,0,0,0)$, by the normalization and Proposition~\ref{lines}. We can therefore work with the remaining $3$ by $3$ square.

Each row and each column $(a,b,c)$ of this square satisfies
$$|a|^2+|b|^2+|c|^2=1,\qquad
a\bar b+b\bar c=0,\qquad \operatorname{Re}(a\bar c)=0$$
because the Fourier sums of $(0,a,b,c)$ have modulus one. For the rows this is Fourier inversion, and for the columns it is the flatness of the full transform of $F$. The identities follow by taking the cyclic correlations at shifts $0,1,2$. In particular $b\ne0$ implies $|a|=|c|$.

\medskip
\noindent\textit{The middle coefficients.} Put the $3$ middle columns side by side and take their squared moduli. Thus
$$B_{tF}=|A^F_{t2}|^2\qquad(1\le t\le3,\ F=f,g,h)$$
and each column sums to one. We claim that every row also sums to one and has a zero.

Indeed, at a fixed $t\ne0$ we have $3$ orthogonal unimodular rows $1,f(t,\mathord\cdot),g(t,\mathord\cdot)$ by Proposition~\ref{lines}. The sign argument in the proof of Theorem~\ref{three} uses just $3$ such rows. Thus one of $f,g,h$ on this line is a sign vector up to scalar. Dividing the original $3$ rows by one of them and reordering permutes the $3$ quotients up to conjugation. This leaves their middle moduli unchanged up to permutation, so on this line we can take $f$ to be the sign vector after scaling by a phase.

The balanced signs, up to minus signs, are
$$p=(1,-1,1,-1),\qquad r=(1,1,-1,-1),\qquad s=(1,-1,-1,1)$$
and taking the middle coefficient amounts to taking the component along $p$. If $f=p$, the other $2$ coefficients vanish. If $f=r$, write $g=\alpha p+\beta s$. Then $|\alpha|^2+|\beta|^2=1$ and $h=\alpha s+\beta p$. This gives the row $(0,|\alpha|^2,|\beta|^2)$ of $B$. The same argument works for $f=s$.

A column of $B$ with a zero is either a coordinate vector or of the form $(x,0,1-x)^t$ with $0<x<1$, by the identities for $(a,b,c)$. There cannot be a column with all entries positive. Otherwise the other $2$ columns have disjoint supports, since each row has a zero. Neither could be a coordinate vector, as the row sums are one. This would require at least $4$ positions in $3$ rows.

In a column $(x,0,1-x)^t$ we must have $x=1/2$. In fact the corresponding matrix of squared moduli is
$$\left(|A^F_{tj}|^2\right)_{t,j=1}^3=
\begin{pmatrix}
\frac{1-x}{2}&x&\frac{1-x}{2}\\[4pt]
\frac12&0&\frac12\\[4pt]
\frac x2&1-x&\frac x2
\end{pmatrix}$$
by the row identities and the column sums. The first column has nonzero middle entry, so its extreme entries are equal.

\medskip
\noindent\textit{The 2 possibilities.} If $B$ is a permutation matrix, consider the $2$ functions whose column in $B$ is $e_1$ or $e_3$. In the corresponding square of $A^F$ one extreme row has only its middle coefficient. Each remaining column then has a zero at one end. The identities above force it to have only one nonzero entry. Thus on each line these $2$ functions are characters up to phase, and the same holds for the third by $g=fh$. Theorem~\ref{maps} would give $2$ permutations of $\mathbb Z_4$ whose difference is a permutation. This is impossible by summing their values modulo $4$.

Otherwise the columns of $B$ are $e_2$ and $2$ copies of $(1/2,0,1/2)^t$. Divide the entire system by one of its members and reorder if necessary, so the column for $h$ is $e_2$. This time we make the same choice on all the lines. For $F=f,g$ the extreme rows of the square of $A^F$ have the same moduli, all nonzero. The column identities give
$$A^F_{3j}=i\varepsilon_j A^F_{1j},\qquad \varepsilon_j\in\{1,-1\}$$
for $j=1,2,3$. Substitution in $a\bar b+b\bar c=0$ for the $2$ rows gives $\varepsilon_1=\varepsilon_3$, since neither summand vanishes. By Fourier inversion
$$F(3,u)=\eta_F F(1,u+s_F),\qquad \eta_F\in\{i,-i\},\quad s_F\in\{0,2\}$$
as translation by $2$ reverses the odd coefficients.

The shifts for $f$ and $g$ must agree. Indeed the scalar product of the first rows of $A^f,A^g$ is zero by Proposition~\ref{lines} and Parseval. Changing the signs of the odd coefficients in just one of these rows leaves twice the nonzero middle term in the scalar product. This contradicts orthogonality on line $3$. With a common shift $s$ we get
$$h(3,u)=\pm h(1,u+s),\qquad A^h_{31}=\pm A^h_{11}$$
since the quotient of the $2$ factors $\eta_F$ is real. But $A^h_{21}=0$ as $|A^h_{22}|=1$. The first column therefore has $|A^h_{11}|^2+|A^h_{31}|^2=1$ and $\operatorname{Re}(A^h_{11}\overline{A^h_{31}})=0$, a contradiction.
\end{proof}

The cyclic case $m=6$ remains open here. Already in length $6$ the sign argument for $3$ orthogonal rows fails, as one sees by taking the first, third and fifth rows of the Fourier matrix.

\section{Computational checks}

For Proposition~\ref{crossfive} build \texttt{cross5.cpp} with a C++17 compiler at optimization level $3$ and compare its output with \texttt{cross5.txt}. The program tabulates the differences of pairs of permutations, first applies the diagonal test at $g=3$ since it is independent of the third permutation, and then checks all the pairs described in the proof using integer counts.

The program \texttt{fibers.py} illustrates the test in Theorem~\ref{labeltest} using pairs of residues modulo $5$. It verifies all trace images for nonzero parameters and enumerates the triples of compatible neighbors of the $2$ anchors. The exclusions in Corollary~\ref{spreads} are independent of this check.

The Fourier triangle theorem requires no enumeration. The check in Section 10 illustrates the limitations of a test without weights. The programs and reference outputs are available on the authors' GitHub pages and on Zenodo. From \texttt{code8-5-6} run \texttt{python3 check.py} with Python 3.10 or later and assertions enabled. The program uses only the standard library.

The file \texttt{tensor.py} treats the $2$-dimensional generator and its tensor product with its conjugate. It checks flatness of the relative products, the fixed vector, the orthogonal decomposition and the spectral identities. The file \texttt{lines.py} computes the relative Fourier sums for the line construction over small prime fields and cyclic groups, with and without extra phases. The file \texttt{quadratic.py} checks the quadratic correlations and joint multiplicities for prime fields and binary fields. The file \texttt{transverse.py} searches for a primitive multiplier $(x,y)\to (cy,x+dy)$ over each of $8$ finite fields. It verifies the orbit on nonzero labels and bijectivity of the pair of initial and final first coordinates for every power from $1$ through $m$.
For Proposition~\ref{mixedrows} the program \texttt{twelve.py} checks the $6$ rows over $\mathbb Z_2\times\mathbb Z_6$ and evaluates all $2160$ relative Fourier sums in $\mathbb Z[e^{2\pi i/6}]$. The programs \texttt{handbook.py} and \texttt{rosin.py} check the remaining $16$ arrays by subtraction in the indicated groups, using the data included in the programs. The program \texttt{check.py} compares all $8$ outputs with the supplied text files.

To reproduce the comparison in Section 10, build \texttt{graph\_cpu.cpp} with a C++17 compiler at optimization level $3$. Its standard output gives \texttt{graph\_cpu.txt} and its diagnostic stream gives \texttt{other13.txt}. Run \texttt{python3 compatibility.py} to check the list, the degree counts and the histogram comparison. An independent factorial enumeration with \texttt{graph\_scan.cu} on an NVIDIA GeForce RTX 3050 Laptop GPU used CUDA runtime 12.9 and 128 threads per block. Its output \texttt{graph\_scan.txt} agrees in each bin with the CPU run. The CPU route suffices to reproduce the counts.

\medskip
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{document}